\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=26mm,vmargin=25mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,xcolor}
\definecolor{ink}{RGB}{20,54,75}
\definecolor{jade}{RGB}{0,95,95}
\definecolor{quiet}{RGB}{66,88,102}
\usepackage{hyperref}
\hypersetup{pdftitle={Two independent-set spectra of hypergraphs: ordinal structure and sharp bounds},
 pdfauthor={Chen Zha},pdfsubject={Combinatorics},colorlinks=true,linkcolor=jade,citecolor=jade,urlcolor=ink,
 bookmarksnumbered=true,bookmarksopen=false}
\makeatletter
\def\ps@spec{\def\@oddhead{\vbox to 15pt{\hbox to\textwidth{\color{quiet}%
  \footnotesize\sffamily Independent-set spectra in hypergraphs\hfil\thepage}\vfil\color{quiet}\hrule height .35pt}}%
  \let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand{\maketitle}{\thispagestyle{empty}
  \noindent{\sffamily\footnotesize\color{quiet} COMBINATORICS\hfill RESEARCH DRAFT}\par
  \vspace{4pt}\hrule height .45pt
  \begin{center}\vspace{3pt}{\color{ink}\LARGE\bfseries\@title\par}
    \ifx\@author\@empty\else\vspace{4pt}{\large\@author\par}\fi
  \end{center}\vspace{-4pt}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\ord}{\operatorname{otp}_{\downarrow}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cH}{\mathcal H}

\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\cL}{\mathcal L}
\newcommand{\vect}[1]{\boldsymbol{#1}}

\newcommand{\dd}{\mathfrak d}

\newcommand{\up}{\operatorname{cwmax}}
\newcommand{\secname}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\subhead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{ink}#1}\par\nobreak\smallskip\noindent}
\newcommand{\partmark}[2]{\par\bigskip\noindent{\sffamily\small\color{jade}#1\quad\textbf{#2}}\par\vspace{3pt}\hrule height .4pt\par}
\newcommand{\dotpt}[2]{\put(#1,#2){\color{ink}\circle*{3.4}}}
\newcommand{\edgept}[2]{\put(#1,#2){\makebox(0,0){\color{jade}\rule{4.7\unitlength}{4.7\unitlength}}}}
\newcommand{\markpt}[2]{\put(#1,#2){\color{white}\circle*{6}}\put(#1,#2){\color{ink}\circle{6}}\dotpt{#1}{#2}}
\newcommand{\seg}[4]{\qbezier(#1,#2)(#1,#2)(#3,#4)}
\newcommand{\ptxt}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\title{Two independent-set spectra of hypergraphs:\\ordinal structure and sharp bounds}
\author{Chen Zha}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We compare the probability that a random set is independent with
the number of maximal independent sets normalized by its sharp
exponential scale in the number of edges. On connected $r$-uniform
hypergraphs with bounded $a$-codegrees, $2\le a\le r$, the decreasing
orders of the two spectra have types $\omega^{\omega^{a-1}}$ and
$\omega^\omega$. We give the simultaneous refinement by incidence
treewidth and pathwidth. At algebraic arguments we compute ordinal
positions for bounded-rank independence probabilities at rational
bias and for normalized maximal-set counts on connected systems
of bounded rank.
For each spectrum we determine the largest values surviving iterated
accumulation. The probability result answers
an order-type question of Balister, Bollob\'as and Gunderson.
At fair bias we also prove finite $r$-uniform realization for
every countable $r$-uniform density at least $1-2^{2-r}$, $r\ge3$.
For signed clauses, two derivatives of the probability spectrum
distinguish the cases of Tantau's threshold trichotomy. We extend
this description to finitely many biases and disprove a conjecture
on equivalent irredundant formulas. For maximal sets a two-sided
structural estimate also gives eventual formulas for every fixed
position at a given size, even with prescribed cycle rank.
We obtain sharp counts and equality cases, including the largest
count subject to an incidence cycle.
\end{abstract}

\section{Two spectra on the same hypergraphs}\label{sec:intro}

An independent set in a hypergraph contains no entire edge. How complicated
can the set of possible independent-set counts be, once the main dependence
on size is divided out? We ask this both for all independent sets and for
those maximal under inclusion. On incidence trees the two answers agree.
For triples, allowing incidence treewidth up to two makes them different,
but imposing pathwidth at most two as well restores agreement.

Write $i_p(H)$ for the probability that a set obtained by taking the
points of $H$ independently with probability $p$ is independent,
where $0<p<1$ is fixed. At $p=1/2$ this is the number of independent sets
divided by $2^{|V(H)|}$. Write $T(H)$ for the number of maximal independent
sets. Complementation identifies them with the inclusion-minimal
\emph{transversals}, the minimal sets meeting every edge. For a connected
hypergraph with $m$ edges and rank (maximum edge size) at most $r$, use
\begin{equation}\label{eq:bases}
 \tau_r(H)=T(H)/\rho_r^m,\qquad
 \rho_2=\sqrt2,\quad \rho_3=\sqrt[3]{9},\quad
 \rho_r=r-1\quad(r\ge4).
\end{equation}
These are different normalizations: $\tau_r$ is not a probability.
Theorem~\ref{th:inverse} will explain why the exponential scales in
\eqref{eq:bases} are the right ones.

We use distinct nonempty edges and, unless specified otherwise, finite
systems with $m\ge1$. One edge may contain another. The \emph{incidence
graph} has a node for each ground point and each edge, with links
for membership. Connectivity, cycles, treewidth and pathwidth refer to
this graph. In particular two edges meeting in two points give a cycle.
An $a$-codegree is the number of edges containing a specified set of
$a$ points. An $r$-uniform system has all edges of size $r$. A connected system
with incidence cycle rank one is called unicyclic. For a connected
graph this rank is the number of links minus the number of nodes
plus one. We sometimes call edges of a set system rows.
Write $\ord X$ for the order type of a set of real numbers read from
largest to smallest. Multiplicities are ignored. Put
\[
 \Omega_j=\omega^{\omega^{j-1}}\quad(j\ge1);
 \qquad \Omega_1=\omega,\quad \Omega_2=\omega^\omega,\quad
 \Omega_3=\omega^{\omega^2}.
\]

\begin{theorem}[Comparison]\label{th:compare}
Let $r\ge2$. On the class $\cH$ of connected $r$-uniform hypergraphs
impose any combination of the following upper bounds:
\[
 \text{$a$-codegrees}\le D,\qquad \text{treewidth}\le w,\qquad
 \text{pathwidth}\le v,
\]
where the bounds are positive integers and $1\le a\le r$.
Set $b=\min(r,a,w+1,v)$, omitting terms for absent bounds. Then
\[
 \left(\ord\{i_p(H):H\in\cH\},\
       \ord\{\tau_r(H):H\in\cH\}\right)
       =(\Omega_b,\Omega_{\min(b,2)}).
\]
The only exception is an imposed $a=D=1$, when both orders have one
element.
\end{theorem}

For example, among connected triples the pairs in this theorem are
\[
\begin{array}{lcc}
\toprule
 \text{Restriction}& i_p&\tau_3\\
\midrule
 \text{point degrees at most two}&\omega&\omega\\
 \text{incidence tree}&\omega^\omega&\omega^\omega\\
 \text{pathwidth at most two}&\omega^\omega&\omega^\omega\\
 \text{treewidth at most two}&\omega^{\omega^2}&\omega^\omega\\
\bottomrule
\end{array}
\]
The orders describe all sizes together. In particular there is no
infinite strictly increasing sequence of numerical values in either
spectrum. Equality of order types does not mean equality of sets of
real numbers.

\secname{Why the orders diverge}
High independence probability bounds the size of a matching.
Projecting edges onto a bounded set of points turns some of them
into shorter constraints. The counts of short constraints, read from
the shortest first, form an ordinal. Maximizing it over presentations
of the same probability gives the exact height of that value in the
bounded-rank spectrum. This answers the question
of Balister, Bollob\'as and Gunderson \cite[Question~13]{BBG}.
In contrast, a large normalized count of maximal sets forces
all but boundedly many edges to occur in repeatable blocks.
The remaining core gives a polynomial in finitely many geometric
sequences. Arbitrarily large finite depths of accumulation are
possible, but an infinite depth at a positive value is not.

\secname{What survives}
Even on incidence trees, equality of order types hides different
extrema. With triples and $p=1/2$, the greatest first accumulation
values are $1/2$ for all sets and $15/\rho_3^4$ for maximal sets;
at the second step they are $1/4$ and $(15/\rho_3^4)(\rho_3/3)$.
At rank four the latter sequence of extrema has several transitions
before settling into a three-step recurrence.
The probability analysis extends to signed clauses. At any positive
threshold the $\omega$th and $\omega^2$th derivatives distinguish
the three cases in Tantau's theorem \cite{Tantau,TantauV}.
The proof does not require the conjecture on irredundancy
in \cite[Conjecture~5.1]{TantauV}, for which we give counterexamples.

\secname{From spectra to rankings}
Now fix $m$ and allow short edges. At every fixed position $j$ in
the descending list of distinct counts, we obtain eventual formulas
with two terms. For instance, if $r=3$ and $m=3d+2$, the first two
counts for $d\ge3$ are
\[
 3\cdot9^d+2\cdot5^d,\qquad 3\cdot9^d+4\cdot5^{d-1}.
\]
Only trees attain the first, but a cyclic system attains the second.
In this residue the numbers of types at positions $1,2,4$ grow without
bound; the number at every other fixed position is eventually constant.

\secname{Reading guide}
Section~\ref{sec:orders} gives two order lemmas used on both sides.
Sections~\ref{sec:prob} and \ref{sec:logic} treat probabilities and
thresholds. Sections~\ref{sec:inverse}--\ref{sec:cores} prove the
structural estimate and finish Theorem~\ref{th:compare}.
Neither order calculation uses the sharp extremal tables.
Section~\ref{sec:rank} gives the general fixed-size ranking theorem.
Part II begins with the tables in Section~\ref{sec:results} and
ends with the multiplicity exceptions in Section~\ref{sec:sharp}.
Part III returns to accumulation points. Its higher-rank bounds
can be read after Section~\ref{sec:cores}; the smaller ranks use
the maxima of Part II. Appendices~\ref{app:cycle} and \ref{app:res}
give finite calculations for short cycles and the rank-four limit
problem, respectively. Appendix~\ref{app:uniform} needs only
the probability results of Section~\ref{sec:prob}.

\partmark{I}{ORDER TYPES AND STRUCTURE}
\section{Reading an order from its limits}\label{sec:orders}

Read a bounded set $S\subset(0,\infty)$ in decreasing order. Throughout,
limits and closures are taken \emph{inside} $(0,\infty)$. In particular
zero plays no part in the following Cantor--Bendixson derivatives:
\[
 D^0 S=\overline S,\quad
 D^{\xi+1} S=(D^\xi S)',\qquad
 D^\lambda S=\bigcap_{\xi<\lambda} D^\xi S
 \quad(\lambda\text{ a nonzero limit}).
\]
The prime takes accumulation points of \emph{distinct values}.
These closed sets are nested. A point has height $\xi$ if it lies in
$D^\xi S\setminus D^{\xi+1}S$. We use countable ordinals and ordinary
ordinal addition and multiplication; $\alpha\beta$ consists of $\beta$
successive copies of $\alpha$.

\begin{lemma}[Local order]\label{lem:order}
Suppose $S$ admits no strictly increasing sequence of numbers.
Its decreasing order is a well-order. Every open neighbourhood
of a point of $D^\xi S$ contains a subset of $S$ of type $\omega^\xi$.
Conversely, if $S$ contains a subset of this type in a compact
interval of positive numbers, $D^\xi S$ meets the interval.
Thus, if the first empty derivative is at a nonzero limit $\lambda$,
then $\ord S=\omega^\lambda$.
\end{lemma}
\begin{proof}
A subset without a largest number would give an increasing sequence.
Nor can the closure contain such a sequence, by approximation in
disjoint intervals. Every accumulation is therefore from above.
Prove the two assertions by induction, the case $\xi=0$ being immediate.
At a successor $\xi=\eta+1$, take distinct points of $D^\eta S$
decreasing to the given point and use disjoint open intervals about
them inside the neighbourhood. Induction gives consecutive blocks
of type $\omega^\eta$. Conversely split a copy of $\omega^\xi$
into such blocks and apply induction separately to each block in its
closed convex hull. Retaining every third block gives distinct points
of $D^\eta S$; compactness gives an accumulation point. At a limit
take the supremum of the earlier order bounds in the first direction,
and intersect nested nonempty compact sets in the other.
Finally, the earlier derivatives force type at least $\omega^\lambda$;
a larger type would put a copy of $\omega^\lambda$ before a positive
member, a contradiction.
\end{proof}

We will compute not just the type but also the position of individual
values. The following device is useful when an initial segment is
infinite. As in Lemma~\ref{lem:order}, assume that $S$ admits no
strictly increasing sequence of numbers. Assume also that all
points of $X=D^0S$ have heights $h$. For a cutoff
$c>0$ take finitely many representatives $x\in X$, $x\ge c$, with labels
$w(x)\le h(x)$, keeping the greatest label in case of repetitions.
Require that
\begin{equation}\label{eq:records}
 \text{for each }y\in X,\ y\ge c,\quad
 \exists\, x\le y:\quad w(x)\ge h(y),\quad
 \text{strictly if } x<y .
\end{equation}

\begin{lemma}[Finite records]\label{lem:records}
Retain each representative whose label is at least all labels at
strictly smaller numbers. In descending numerical order, add the
following ordinals for the retained points $z$:
\[
 \begin{cases}\omega^{w(z)},&w(z)>0,\\0,&w(z)=0\end{cases}
 \qquad\text{then}\qquad \mathbf1_{z\in S}.
\]
The sum is $\ord(S\cap[c,\infty))$. If $c\in X$, it is listed at
its true height. For the strict prefix omit just the indicator at $c$.
\end{lemma}
\begin{proof}
By \eqref{eq:records}, the retained points are exactly those of
$X\cap[c,\infty)$ whose height is at least every height at smaller
points of this set. Their labels are exact. Indeed a strict underestimate
at a retained point would require a strictly better label farther
down. The last retained point, if any, is the minimum by compactness.
In the open interval immediately preceding $z$ back to the previous
retained point (or with no upper endpoint), all heights are below
$w(z)$: every skipped point has a smaller retained witness of strictly
greater height, and $z$ dominates all later labels.
If $w(z)=0$ the interval is empty of points of $X$. Otherwise its
part of $S$ has type at least $\omega^{w(z)}$ by Lemma~\ref{lem:order}:
there is no approach to $z$ from below and deleting a final point
cannot destroy this limit lower bound. A larger type gives a copy
of $\omega^{w(z)}$ above an interior cutoff. This copy is bounded
away from any previous endpoint, since it has a largest number.
Lemma~\ref{lem:order} then gives a forbidden height inside the interval.
Counting $z$ itself finishes the proof.
\end{proof}

\section{Probabilities: a pointwise formula}\label{sec:prob}

\subsection{Forbidden patterns}

For a hypergraph, edge $e$ forbids the assignment setting its points
to one. A clause of a Boolean CNF similarly forbids its unique
falsifying assignment on its variables. Remove tautologies, repetitions
within clauses and duplicate clauses. More generally take a finite
alphabet $\Sigma$ of size $d\ge2$ and a nonempty finite list of laws on
$\Sigma$, all atoms positive. Each variable independently receives a
symbol according to its specified law from the list. A \emph{pattern}
is a partial assignment, identified with its set of variable--symbol
pairs. We require that no forbidden pattern occur. Call this event
satisfaction, and its probability the value. A formula is a family of
distinct patterns, each of length at most $r$. There is no restriction
on the number of variables of each type. The empty family has value
one; the empty pattern gives zero.

We consider either all patterns or just the unsigned case of binary
variables with one allowed forbidden symbol, $1$ (independence).
Write $u$ for the least probability of an allowed forbidden symbol over
the list of laws. Thus $u=p$ for $i_p$ and $u=\min(p,1-p)$ for signed
Boolean clauses at bias $p$. Impose a bound $D\ge1$ on $a$-codegrees,
$1\le a\le r$: count patterns containing the specified variables,
irrespective of symbols. With $a=r$ one can use $D=d^r$ to impose no
restriction.

\subhead{The short part of a formula}
A pattern of length $<a$ is short; the rest are long.
Use the following presentations at positive values:
\begin{itemize}
\item Each long pattern is indispensable: some assignment realizes
it but none of the other patterns.
\item List the short patterns in nondecreasing order of length.
Each must remove at least one assignment still allowed by the
\emph{long part and the preceding short patterns}.
\end{itemize}
Such a presentation exists. Scan the short list, skipping ineffective
entries, then delete redundant long entries one by one. Deletion
preserves the earlier witnesses. The resulting patterns are incomparable
under inclusion. In the unsigned case these are exactly clutters
(families of incomparable edges), since selecting just one edge witnesses
it. With signs, simultaneous indispensability of the short patterns
is not required.

For $n_j$ short patterns of length $j$, the \emph{profile} is the ordinal
\begin{equation}\label{eq:weight}
 W=\sum_{j=1}^{a-1}\omega^{a-1-j} n_j
   <\omega^{a-1}
\end{equation}
in the displayed order; $W=0$ for $a=1$. Comparison of profiles is
lexicographic from the shortest length.

\begin{theorem}[Pointwise heights]\label{th:all}
Let $S$ be the positive values on finite formulas as above. The same
statements hold if the permitted lengths are restricted to $r$ and
lengths below $a$; we call this the mixed case.
\begin{enumerate}
\item $S$ is relatively closed and has decreasing order type $\Omega_a$.
The height of $x\in S$ is the \emph{maximum} of \eqref{eq:weight} over
its presentations, varying the formula and its variables.
\item The mixed case is the positive closure of the spectrum on
finite formulas of length exactly $r$ in every row.
\item For rational laws, membership, height and ordinal position in
$S$ are computable at real algebraic arguments. The inverse map from
positions in Cantor normal form to values is computable as well.
Membership and indexing in both directions hold also for the
unclosed, unsigned uniform spectrum.
\end{enumerate}
\end{theorem}

For instance, with $a=3$ a singleton and two pairs in a clutter give a
height of at least $\omega+2$. At $p=1/2$ even the triangle has
probability $1/2$, equal to that of a singleton. One must maximize
over representations of the \emph{number}, not just inspect a given
hypergraph.

\subsection{A bounded projection}

Matching arguments occur in \cite{Bon,BBG} and in the analysis of
threshold satisfiability \cite{AW,Tantau,TantauV}. In particular
\cite[Proposition~10]{BBG} extracts a fixed core and traces with
diverging neighbourhood matchings. We need a finite version that
controls both a cutoff and the change in the profile.

For a set $V$ of variables project every pattern onto $V$, retaining
the inclusion-minimal traces, possibly the empty trace.
A trace is internal if it is already a pattern on $V$ in the input.
Forbidding the traces implies the original formula.

\begin{lemma}[Projection at a cutoff]\label{lem:project}
For $0<c\le1$ there are $N,M<\infty$ and $\epsilon>0$, independent of
the formula, with the following property. Every finite formula of
value $z$ admits a projection on at most $N$ variables of value $y\le z$.
Every retained noninternal trace is short. Moreover
\[
 y<c\ \Longrightarrow\ z\le c-\epsilon,\qquad
 y>c\ \Longrightarrow\ z\ge c+\epsilon .
\]
If $y<c$, some subfamily of at most $M$ patterns has value $<c$.
The bounds are effective for rational laws and real algebraic $c$.
\end{lemma}
\begin{proof}
Start with $V=\varnothing$. For $v=|V|$ there are at most
$K_v=(d+1)^v$ possible traces. Let $g_v$ be the least positive
difference $c-b$ for values $b<c$ of formulas on $v$ variables of
any available types, including the value zero. Here take all lengths
up to $r$ and ignore codegree restrictions. This is a finite minimum.
Choose an integer $L_v>D$ with
\[
 K_v(1-u^r)^{L_v}<g_v/2 .
\]
For each retained noninternal trace, consider all rows with
\emph{exactly} this projection, looking only at their nonempty sets
of variables outside $V$. If one such family has matching number
less than $L_v$, enlarge $V$ by the union of a maximum matching
of that family and repeat.

This step eliminates the chosen trace: all its occurrences gain a
variable by maximality. Every new minimal trace contains an old
minimal trace, and in case of proper containment that old trace
cannot have survived. Thus the vector of counts of minimal traces
of lengths $0,\ldots,r$ strictly decreases lexicographically.
There is a uniform bound on the recursion, not merely termination on
each instance. Indeed $v$ grows by at most $rL_v$ in one step, and
the next vector is bounded by the new number of possible traces.
The tree of all such pairs of sizes and vectors, starting at $v=0$
and allowing every strict decrease, is finitely branching with no
infinite path. It is finite, since an infinite tree of this kind would
have a child with infinitely many descendants at each step. This
also gives an algorithm by exhaustive recursion in the effective case.

At termination each retained noninternal trace has $L_v$ extensions
with disjoint outside supports; hence it has length $<a$ by the
codegree bound. Take those extensions and one row for each internal
trace. The subformula so obtained has value at most
$y+K_v(1-u^r)^{L_v}$. Indeed, conditional on the variables of $V$,
if a given noninternal trace occurs, the chance of avoiding all its
selected extensions is at most $(1-u^r)^{L_v}$ by independence.
Sum over traces. This proves the claims for $y<c$ by taking bounds
over the finitely many possible $v$. For $y>c$ use the finite set of
possible projection values and $z\ge y$.
\end{proof}

\subsection{How the profile changes}

\begin{proof}[Proof of Theorem~\ref{th:all}]
Every positive limit $c$ of distinct values is the projection value of
all sufficiently close terms, in the sense of Lemma~\ref{lem:project}.
Retained internal traces preserve the original length restrictions
and codegrees; all other retained traces are short. Thus $c\in S$.
The gap below each $c$ also rules out any strictly increasing sequence.

\subhead{Projection increases the profile}
Use a presentation as above and a terminal projection of positive
value. Suppose some row uses an outside variable. Every such row
strictly contains a retained noninternal trace: an internal one is
impossible by incomparability. Let $j$ be the least length of the
new retained traces. All old short patterns through length $j$ are
internal and survive, since none contains a smaller trace. Keep their
order; their witnesses still work against the remaining long part
and this prefix. Append one new retained trace $C$ of length $j$.
An original outside extension of $C$ has a witness against all the
constraints used so far: either it was long and indispensable, or
it was short but strictly later than the retained prefix.
Restrict this witness to the projection variables. Complete the list
in order, skipping ineffective short entries, and thin the long part
as before. No smaller count has dropped and the length-$j$ count has
increased.

At a value $z=c$, the projection has value $c$. Thus every presentation
using more than $N(c)$ variables improves to one on boundedly many
variables. A maximum $h_*(c)$ exists. By induction, $c\in D^\xi S$
implies $h_*(c)\ge\xi$. At a successor take distinct converging values
in the preceding derivative with maximizing presentations. Eventually
they use more than $N(c)$ variables since there are only finitely
many values on bounded supports. Projection gives $c$ with strictly
greater profile. The limit step is immediate.

\subhead{Expansion reverses the step}
We show by induction that a presentation of profile $W$ gives a point
of $D^W S$. At $W>0$ replace the last short pattern of length $j$
by $n$ copies extended on disjoint fresh variables to length $j+1$
if $j<a-1$, and to length $r$ otherwise. Give the fresh variables
fixed types and requirements. Each new row of length at least $a$
has a private variable in every $a$-subset. Each extension is
indispensable by the old last witness and independent choices to
block the other extensions. The other witnesses persist, since the
fresh parts can all be blocked. The new values strictly decrease
to the old one: the positive mass lost to the last pattern is now
allowed back in proportion $(1-\pi)^n$, where $0<\pi<1$ is the
probability of a fresh part. At a successor $W$ the new profiles are
$W-1$; at a limit they are cofinal below $W$. Induction and closedness
of all the derivatives prove the assertion.

This also proves the assertion about uniform closure: in the mixed
case one can alternatively approximate the value by extending every
short row directly to length $r$, using $n$ disjoint fresh parts per
row. The error tends to zero by a finite union bound. The mixed
spectrum is closed and contains all uniform values.

\subhead{Orders and computation}
Every profile occurs, for example on disjoint short rows. If $a\ge2$,
the first empty derivative is at $\omega^{a-1}$, so apply
Lemma~\ref{lem:order}. If $a=1$, the first derivative is empty and
the set is infinite by disjoint full rows, giving type $\omega$.
The uniform spectrum before closure has the same type by the same
lemma and examples.

At cutoff $c$ enumerate all presentations on at most $N(c)$ variables
and keep the values at least $c$, labelled by their profiles. Apply
projection to a maximizing presentation at each $z\ge c$. Either
it was enumerated or it projects to a value in $[c,z]$ with a strictly
greater profile. This proves \eqref{eq:records}, so Lemma~\ref{lem:records}
computes the strict prefix and detects membership and height at $c$.
For raw unsigned uniform membership at $z=c$, the projected event
is contained in and has the same mass as the input event, hence
coincides with it on the finite product of full support. Each
nonisolated variable is essential: select the rest of one incident
edge and toggle it. Thus all such variables lie in the projection,
giving a finite test also for the indicators in Lemma~\ref{lem:records}.
To invert any of the stated position maps, enumerate finite
representations and compute their zero-based positions until the
prescribed ordinal below $\Omega_a$ occurs. The search terminates
by the order-type calculation.
\end{proof}

\begin{corollary}\label{cor:bbg}
For countable hypergraphs of rank at most $r$ including zero,
the order asked for in \cite[Question~13, arXiv v2]{BBG} is
$\omega^{\omega^{r-1}}+1$. The same formula holds for finite signed
CNFs of width at most $r$, confirming at $p=1/2$, $r=2$ the value
suggested in \cite[p.~2:12]{Tantau}.
\end{corollary}
\begin{proof}
On a countable vertex set, independence events on finite induced
exhaustions decrease to the independence event, since each edge is
finite. By continuity from above and closedness every positive limit
is already realized by a finite system of rank at most $r$. Conversely add
isolated vertices as needed. An infinite matching gives zero; in
the signed setting use contradictory unit clauses.
\end{proof}
Theorems~1 and 12 of \cite{BBG} already give the positive finite
realization and reverse well-ordering for independence probabilities.
For the fair Boolean case see \cite[Theorem~1.1]{Tantau} and
\cite[Corollary~3.10]{TantauV}. A membership test at a given
rational value does not settle the universal finite uniform
realization question \cite[Question~14]{BBG}.

\subsection{The largest value at every layer}

Write $0<\xi<\omega^{a-1}$ as in \eqref{eq:weight}, and form the
nondecreasing list $\ell_1,\ldots,\ell_N$ with $n_j$ copies of $j$.
Define
\begin{equation}\label{eq:pmax}
 B_a(\xi,u)=1-\sum_{i=1}^N u^{\ell_i}(1-u)^{i-1}.
\end{equation}
For example $B_3(\omega+2,1/2)=5/16$.

\begin{theorem}[Largest surviving probability]\label{th:pmax}
For each spectrum in Theorem~\ref{th:all}, including the uniform
one, $\max D^\xi S=B_a(\xi,u)$. A maximizing presentation at this
height in the closed spectrum has no long patterns. Up to relabelling,
its patterns specify compatible symbols of probability $u$ on
\begin{equation}\label{eq:pref}
 \{z_1,\ldots,z_{\ell_i-1},y_i\}\qquad(1\le i\le N),
\end{equation}
with all the displayed variable names distinct. Conversely these
presentations attain the maximum.
\end{theorem}

There are classical shadow bounds behind the finite problem here.
For unsigned rows of a single length see the Kruskal--Katona argument
of Cutler and Radcliffe \cite[Theorem~1]{CR}. For a mixed profile one
can similarly minimize the forbidden sets level by level: take the
upper shadow from the preceding level and add the prescribed number
of new sets outside it, using lexicographic initial segments and
padding with isolated points. For signed Boolean patterns compare
the cubical shadow problem in \cite[\S\S1--2]{Leck}. We give a
direct probability argument that also handles different laws.

\begin{proof}
The loss $1-B_a$ strictly increases with the ordinal. At the first
difference after $h$ common terms, one more length-$j$ term
$u^j(1-u)^h$ outweighs any finite tail of lengths at least $j+1$,
by a geometric sum. This covers a proper prefix as well.

Use a presentation of maximum profile at a point of $D^\xi S$.
First drop the long patterns. If any are present this strictly
increases the value. View each remaining pattern as a set of
labels $(v,b)$ whose indicators must not all be one. Replace the
indicators for each variable in turn by independent Bernoulli bits
with their original marginals. This cannot increase the probability
of a forbidden hit. Indeed, conditional on the other variables
(including those already split), either some hit is automatic or a
hit requires one of a specified collection of symbols at $v$.
Their total mass dominates the probability of the corresponding
union for independent bits. Now lower all used marginals to $u$.
A genuine lowering strictly decreases hit probability: setting
precisely the other labels of a row containing this label to one
makes it pivotal by incomparability.

In increasing order of length, a row of length $l$ at position $i$
adds at least $u^l(1-u)^{i-1}$ to the union. Set its own bits to one,
and for each earlier row block it at one label outside the present
row. At most $i-1$ zero bits are needed. This proves the bound by
Theorem~\ref{th:all} and the strict comparison of profiles.

For equality, write $e_i$ for the label sets. For each $i$ the
differences $e_h\setminus e_i$, $h<i$, must be disjoint singletons.
An intersection permits fewer blockers; for disjoint differences
the exact conditional factor is
$\prod_{h<i}(1-u^{|e_h\setminus e_i|})$.
At $i=N$ the outside labels are thus distinct and private to their
rows. The remaining parts are nested subsets of $e_N$, since for
$h<i<N$ the unique label in $e_h\setminus e_i$ is already accounted
for. Choose the final private label in $e_N$ outside those parts.
This gives \eqref{eq:pref} at the label level, also for one row.

No variable can occur with conflicting symbols at equality. Otherwise
split it last and set the other independent indicators to one precisely
on the union of two conflicting rows with that variable removed.
No third row not using this variable can occur, by its private label.
Two different symbols now trigger a hit, so splitting gives strict
loss on an event of positive probability. Thus the label description
is the asserted variable description. Conversely \eqref{eq:pref}
has the required profile, no codegree of order $a$ to count, and the
conditional factors above are exact.
\end{proof}

\subsection{Indexing the layers}\label{sec:pos}

Write $x_\gamma$ for the point at zero-based position $\gamma$ in
the \emph{closed} spectrum of Theorem~\ref{th:all}. For $\gamma>0$
the height of $x_\gamma$ is exactly the last exponent in the Cantor
normal form of $\gamma$. Indeed, apply Lemma~\ref{lem:records} to
the strict prefix at that point; the finite list exists even for
noneffective laws. A positive height $h$ contributes the final
summand $\omega^h$. At height zero a nonempty strict prefix ends in
the indicator of its last record. The top point has height zero.
Consequently, for $\xi>0$,
\begin{equation}\label{eq:ordinal}
 D^\xi S=\{x_{\omega^\xi\gamma}:0<\gamma,\ \omega^\xi\gamma<\Omega_a\}.
\end{equation}
Indeed all exponents at least $\xi$ have the form $\xi+\eta$.
In particular $x_{\omega^\xi}=B_a(\xi,u)$ for $0<\xi<\omega^{a-1}$.
The indexing is of the closure, not necessarily of the finite
uniform values.

There is also a scaling identity. Compare the derivative scaling
in integer complexity \cite[Theorem~1.3]{AA} and the compact sets
of \cite[Definition~2]{AR}. Take either Boolean
language with all lengths up to $r$, $a\ge2$, and let $L$ be the
set of success probabilities of a single unit constraint. Then
for positive integers $n$ and ordinals $\eta$,
\[
 D^{\omega^{a-2}n+\eta} S
 =\bigcup_{b_1,\ldots,b_n\in L} b_1\cdots b_n\,D^\eta S.
\]
For $n=1,\eta=0$ the derivative requires a presentation with a
unit. Fix its variable to the successful bit; restricting the
remaining patterns cannot increase codegrees on the other variables.
Conversely use a fresh unit. Scaling by a positive number commutes
with taking derivatives, as do finite unions: at a limit use
nestedness for each component. This proves the identity. When
$L=\{b\}$, the strictly positive indices are enumerated by $1+\gamma$,
so \eqref{eq:ordinal} gives
\[
 x_{\Omega_{a-1}^{\,n}(1+\gamma)}=b^n x_\gamma
 \qquad(\gamma<\Omega_a).
\]

\subsection{The initial segment of each derivative}\label{sec:strip}

Now take fair bits and $a=r\ge2$. Set $B_\xi=B_r(\xi,1/2)$ and
$B_0=1$. The next theorem applies to the unsigned and signed
spectra, with or without an $r$-codegree bound. In the first layer
at width two compare \cite[p.~235]{EE} by complementation and
\cite[eq.~(3)]{TantauV}. The first gap in nonzero loss, from
$2^{-r}$ to $3\cdot2^{-r-1}$, also follows from
\cite[Theorem~3]{AV}: each failing assignment on $n\ge r$ bits
lies in a failing subcube of dimension at least $n-r$, giving
at least that minimum degree in the failure set.

\begin{theorem}\label{th:strip}
For $0\le\xi<\omega^{r-1}$,
\[
 D^\xi S\cap(B_{\xi+1},B_\xi]
 =\{B_{\xi+1}+(B_\xi-B_{\xi+1})2^{-h}:h=0,1,\ldots\}.
\]
These are precisely the closed-spectrum values at positions $h$
if $\xi=0$, and $\omega^\xi(h+1)$ otherwise. They all have
finite unsigned $r$-uniform realizations.
\end{theorem}
\begin{proof}
At a value in the indicated interval take a presentation of maximum
profile. Its profile is exactly $\xi$. List the $N$ short rows in
order, followed by the $m$ full rows. For the following estimates
write $\ell_i=r$ beyond $N$, even beyond the last row. Put
\[
 t_i=2^{-\ell_i-i+1},\qquad A=2^{-r-N}.
\]
The loss allowed at the lower endpoint is
$1-B_{\xi+1}=\sum_{i\ge1}t_i=1-B_\xi+2A$.

At the first row $i$ conflicting in sign with an earlier one, the
increment of the union of forbidden events is at least $2t_i$:
require row $i$ and block at most $i-2$ earlier rows at outside
variables. These blocks are compatible because all predecessors
agree with one another. The predecessors have already contributed
at least their $t_j$'s. Since $\sum_{j>i}t_j\le t_i$, this is
impossible. Thus there are no conflicts. Likewise if any two earlier
differences $e_j\setminus e_i$ overlap, one blocker can do double
duty, again impossible. For disjoint differences the exact increment
is
\[
 t_i\prod_{j<i}(2-2^{1-|e_j\setminus e_i|}).
\]
Each nonsingleton difference gives a factor at least $3/2$.

The slack over the sum through $N+m$ is $2A\,2^{-m}$.
If $m=0$, even half of any short term uses up this much; hence
the value is $B_\xi$. Otherwise the slack equals $t_{N+m}$.
Only the final row can have a nonsingleton difference, and only
one such difference is possible there. Let its size be $d$, taking
$d=1$ if there is none. The unused slack is $t_{N+m}2^{1-d}$,
which gives $h=m+d-1$.

Conversely append $h$ full rows to \eqref{eq:pref}, using the
same prefix convention and distinct private points. This gives the
stated value and profile. The assertion about positions follows
from \eqref{eq:ordinal} (or direct enumeration for $\xi=0$).

For the finite uniform assertion use the following construction
throughout the paper. If positive integral weights $w_v$ have sum
$r$ on every edge, replace $v$ by $2w_v-1$ points and its selection
by selection of at least $w_v$ of them. These independent majority
events are fair. For each original edge take all unions of
$w_v$-subsets of its blocks. The new edges have size $r$ and the
same avoidance probability. Here give the private point in each
row weight $r-\ell_i+1$ and all other points weight one.
\end{proof}

\subhead{Finite uniform realization}
In \cite[Question~14, arXiv v2]{BBG} the issue is whether a positive
density of a countable $r$-uniform system always occurs on a finite
$r$-uniform system at $p=1/2$. Proposition~11 there proves this
for graphs. For higher ranks we can cover a full initial segment,
including the intervals \emph{between} the layers just computed.

\begin{theorem}\label{th:realize}
Let $r\ge3$. Every fair independence density of a countable
$r$-uniform hypergraph satisfying
\[
 x\ge 1-2^{2-r}
\]
occurs on a finite $r$-uniform hypergraph. Equivalently the closed
and finite unsigned uniform spectra agree through position
$\omega^\omega$, inclusive, with no codegree restriction.
\end{theorem}

Indeed the endpoint is $B_\omega$ by \eqref{eq:pmax}.
The positive countable spectrum here is the closed spectrum:
use finite exhaustions in one direction and countably many disjoint
fresh extensions of every short row in the other. For $r=3$ the
endpoint is $1/2$. The proof in Appendix~\ref{app:uniform} first
uses majority on private points. In the difficult case of one
short edge without a private point, a bound on the number of ones
in a dyadic expansion permits a completely different realization,
by putting a common prefix on the edges of an ordinary graph.

For instance, take $ab$, $acd$ and $be_if_i$ for $1\le i\le3$,
with different letters and indices denoting distinct points. The
value is $(1+3/4+27/64)/4=139/256$. Both ends of the pair are
in triples, so neither can take weight two. The value lies between
$B_4=136/256$ and $B_3=144/256$ and is not in the geometric list
there. Yet it is the value of the triples formed by adjoining one
point to every edge of a graph of probability $11/128$:
the construction in the appendix gives such a graph.

\subsection{Keeping connectivity and both widths}\label{sec:width}

A tree decomposition covers the graph nodes by bags indexed by a tree.
Each link lies in a bag and the bags containing any one node form a
connected subtree. The width is the maximum bag size minus one.
Minimizing gives treewidth; using an indexing path gives pathwidth.

\begin{lemma}\label{lem:cones}
For the class $\cH$ and $b\ge2$ in Theorem~\ref{th:compare}, one has
\[
 \max D^\xi\{i_p(H):H\in\cH\}=B_b(\xi,p)
 \quad(0<\xi<\omega^{b-1}).
\]
The derivative at $\omega^{b-1}$ is empty.
\end{lemma}
\begin{proof}
A graph of treewidth at most $w$ has no $K_{w+1,w+1}$ subgraph.
Restrict the bags to any nonempty subgraph and repeatedly remove
a leaf bag contained in its neighbour. In the last bag, or by using
a vertex in a leaf bag but not its neighbour, one finds a vertex of
degree at most $w$. Thus $(w+1)$-codegrees are at most $w$.

For pathwidth at most $v$, consider the bag intervals of $v$ points.
If two intervals are disjoint, every common edge node spans the last
bag of the earlier interval, so there are at most $v+1$ such nodes.
Otherwise the $v$ intervals have a common interval $J$. Each common
edge interval meets $J$ by pairwise intersection. Those intervals are
disjoint on $J$ by bag size. Only the first and last can extend
outside $J$; one lying wholly in $J$ represents an edge consisting
of the specified points alone. Hence $v$-codegrees are bounded.
Theorems~\ref{th:all} and \ref{th:pmax} give the upper bounds.

Use \eqref{eq:pref} at $a=b$, with symbol one. Regard the singletons
as separate rooted pieces and the longer rows, if present, as one
piece rooted at $z_1$. Order the singletons first and the last piece
after them. Join successive roots by full rows on their two endpoints
and $r-2$ private points. Each bridge is initially redundant because it
contains a singleton. Keep all bridges while applying the last-short-row
expansion from Theorem~\ref{th:all} with $a=b$. Each remaining short
row can still be witnessed by selecting just its points. Thus each
step gives the same strict convergence and profile change, counting
only the unexpanded short rows and their short descendants.

At any terminal stage there are only full rows. Each nonbridge row
consists of a root-to-node path of $b-1$ points in a tree of prefixes,
and $r-b+1$ private points. Indeed an expansion either adds a new
last point to each path or completes it with private points.
Different rows share at most $b-1$ points, including comparisons
with bridges. Connectivity holds. Use a bag of path points at each
prefix, attach a bag of those points and the edge node for each
terminal row there, and hang two-node link bags for its private
points. This gives treewidth at most $b-1$. For pathwidth visit
terminal rows in depth-first order, keeping the prefix and edge node
with one private point at a time. Each prefix point occurs on an
interval and the root throughout. The width is at most $b$.
For either decomposition join consecutive pieces with a path of
two-node bags for the links of the bridge star, taking its endpoints
first and last. Figure~\ref{fig:chain}(a) illustrates $b=2$.

Consequently every terminal value is in the required class.
Induction on the remaining profile now proves membership of each
intermediate value in the corresponding derivative of that class,
without requiring intermediate systems to be uniform. At the initial
stage the value is \eqref{eq:pmax}, as desired.
\end{proof}

This proves the first coordinate of Theorem~\ref{th:compare} for
$b\ge2$ by Lemma~\ref{lem:order}. For $b=1$, point degrees are bounded,
so each positive cutoff leaves finitely many values. Outside the
exception use loose paths, with consecutive edges meeting in one
point and all other pairs disjoint. Their incidence graphs are paths
with leaves, of pathwidth one by inserting the leaf links at their
attachment. Matchings of size at least $m/2$ make the probabilities
tend to zero.

\section{Two applications to satisfaction probabilities}\label{sec:logic}

\subsection{Infinite inputs and gaps}

For arbitrary index sets use the completed product probability space.
The following finite-infimum fact is a special case of the product
argument of Fremlin \cite[415E(c)]{Fremlin}. Take a countable subfamily
whose satisfaction event $A$ realizes the infimum of the finite
subfamily probabilities; use a sequence approaching the infimum,
successive finite unions of the families, and continuity from above.
Let $Y$ be its countable set of variables. On $A$ the occurrence
of each additional forbidden pattern is null, by the infimum.
The occurrence on $A$ of its trace on $Y$ is then null too: the
remaining requirements have positive probability independently of
$Y$. There are only countably many distinct traces. Thus the full
satisfaction event differs from $A$ by a subset of a null set.
This proves measurability and the infimum formula.

It follows from Theorem~\ref{th:all} that the positive spectrum does
not change on allowing infinite inputs of bounded width and bounded
$a$-codegrees. For uniform inputs the positive spectrum allowing
infinite systems is precisely the mixed spectrum: the reverse inclusion
uses countably many disjoint fresh extensions of each short row, which
enforce it almost surely. At unrestricted Boolean width $r\ge1$
the finite and infinite spectra agree even at zero.
By Lemma~\ref{lem:project}, a value below a fixed positive threshold
is witnessed by a bounded finite subfamily, even on infinite inputs.
These conclusions address the infinite version in
\cite[p.~45]{TantauV}; in the fair case compare already Theorem~1.5
and Corollary~3.10 there. They concern values, not logical equivalence.

With rational laws, even the largest value strictly below a given
real algebraic cutoff, if any, can be computed. Search subfamilies
up to the bound $M$ (and thus on at most $rM$ variables); every
value below the cutoff is dominated by one such value still below
it. For quantitative questions about the gaps see
\cite[Open Problems~4 and 5]{Ak}.

\subsection{The strict threshold is controlled by two derivatives}

Here take all forbidden patterns of lengths at most $r$, with no
codegree condition. Use the palette of laws of Section~\ref{sec:prob}.
Write $S$ for its finite positive spectrum. The Boolean case at a
single fair law has a known trichotomy due to Tantau
\cite[Theorem~1.11]{Tantau}; see also the different formulation in
\cite[Theorem~1.15]{TantauV}. We describe the dividing sets directly
in terms of the topology of $S$.

\begin{theorem}[Thresholds]\label{th:strict}
Fix $r$, the domain, the list of laws and $0<x\le1$. On input of
a finite formula with its variable types, deciding whether the
value is at least $x$ is in $\mathrm{AC}^0$. For the strict comparison
$>x$ one has
\[
\begin{array}{lcc}
 \toprule
 & d=2 & d\ge3\\
 \midrule
 x\in D^{\omega^2}S &\mathrm{NP}\text{-complete}&\mathrm{NP}\text{-complete}\\
 x\in D^\omega S\setminus D^{\omega^2} S
     &\mathrm{NL}\text{-complete}&\mathrm{NP}\text{-complete}\\
 x\notin D^\omega S &\mathrm{AC}^0&\mathrm{AC}^0\\
 \bottomrule
\end{array}
\]
The completeness conventions are polynomial-time many-one reductions
for $\mathrm{NP}$ and logspace many-one reductions for $\mathrm{NL}$.
The rows classify thresholds, not assumed separations of classes.
For rational laws and threshold the applicable row is decidable.
\end{theorem}

For $x\in S$ with nonzero index, \eqref{eq:ordinal} makes the
two boundaries left divisibility of that index by
$\omega^\omega$ and $\omega^{\omega^2}$, respectively.
For $x=1$ both derivative tests fail.

We use a relational encoding, with unary type labels and a relation
on variable tuples for each sequence of forbidden symbols. Equivalently
one can give lists of patterns with variable names. The tests below
of bounded tuples and their types use only first-order quantification
and equality, hence constant-depth, polynomial-size circuits with
unbounded fan-in. All comparisons on bounded sets of variables are
finite lookup tables for the fixed parameters.

\begin{proof}
For $t\ge1$, say there is \emph{room for $t$} at $x$ if some
irredundant formula of value $x$ has a pattern of length at most
$r-t$. Here irredundant means that every pattern is indispensable.
For Boolean inputs this is \cite[Definitions~1.12--1.14]{TantauV}.
We claim
\begin{equation}\label{eq:room}
 x\in D^{\omega^{t-1}}S
 \quad\Longleftrightarrow\quad\text{there is room for $t$ at $x$}.
\end{equation}
The right side gives a presentation of that much profile at $a=r$.
In the other direction the first short pattern $C$ of a maximizing
presentation has length at most $r-t$. It can occur while all
length-$r$ patterns are avoided. In fact this condition alone
suffices, even for a formula not in presentation order.
Keep $C$ and all full patterns. For each other short pattern $B$,
replace it by
\[
 B\cup\{(v,b)\}\quad\big((v,c)\in C,\ b\in\Sigma\setminus\{c\}\big),
\]
discarding inconsistent patterns and duplicates. This forbids $B$
exactly when $C$ does not occur. The formula is equivalent, stays
within width $r$, and the witness for $C$ against the full part
now witnesses it against everything else. Delete redundant patterns.
This proves \eqref{eq:room}. It also shows equivalence to the
target condition in \cite[Definition~4.2]{Tantau}: failing a short
clause while satisfying all clauses longer than $r-t$ suffices, and
an irredundant witness has this property.

\subhead{Upper bounds}
For each set $V$ of at most $N(x)$ variables, project all patterns
onto $V$ and compute the projected value $y$. Minimizing by inclusion
is immaterial. The weak test is equivalent to $y\ge x$ for some $V$,
by Lemma~\ref{lem:project}. For the strict test accept if $y>x$,
or if $y=x$ and some assignment on $V$ failing the projection
extends to a satisfying assignment of the input. This is exact by
containment and full support on the finite product. It gives
$\mathrm{NP}$ membership.

Suppose $x\notin D^{\omega^{t-1}}S$ and $y=x$. Every trace of length
at most $r-t$ is automatically avoided when all full traces are
avoided, by the witness construction just proved. Full traces are
internal. Thus for an assignment on $V$ satisfying the internal
patterns, any row still active (its trace occurs) leaves fewer than
$t$ outside variables. For $t=2$ this leaves only unary constraints,
tested by checking that each variable has an available symbol. For
$t=3$ on the Boolean domain it leaves a 2-SAT instance. A logspace
machine can guess the bounded tuple and assignment, check the
finite table, and supply the residual instance in logspace.
This proves the two sharper upper bounds.

\subhead{Lower bounds}
Use the reduction in \cite[\S4.2]{Tantau} or
\cite[Lemma~4.3]{TantauV} with an indispensable pattern $C$:
replace it by $C\cup B$ for each forbidden pattern $B$ of a fresh
width-$t$ instance. The new value exceeds $x$ exactly when that
instance is satisfiable, by extending a witness for $C$. Any allowed
types on the fresh variables work. The transformation uses logspace.
We use the standard completeness of 2-SAT for $\mathrm{NL}$ and
3-SAT for $\mathrm{NP}$ (also the threshold-zero cases of
\cite[Theorem~1.11]{Tantau}). On $d\ge3$ symbols even width two
can express 3-SAT: restrict truth variables to two symbols, add for
each clause a variable choosing a literal position among at most
three, and forbid each choice with the corresponding falsifying
truth value. This proves the table, with effective case selection by
Theorem~\ref{th:all}.
\end{proof}

At threshold zero the strict test is satisfiability itself. At positive
thresholds, for example, the largest member of $D^{\omega^2}S$ for
$r\ge4$ is $1-u^{r-3}$, whereas for $r\le3$ that derivative is empty.
The conference abstract \cite{Tantau} already announces decidability
of the fair case selection; the later preprint
\cite[pp.~11, 42--43]{TantauV} poses it as a problem. Our finite
search does not use the conjecture there.

For \emph{any} fixed finite constraint language on a finite domain,
expand a relation into its forbidden tuples, identifying repeated
variables and rejecting inconsistent tuples from the expansion.
This gives reverse well-ordering and the weak $\mathrm{AC}^0$ test,
not necessarily the hardness assertions for a restricted language.
If each variable has a symbol not used in forbidden requirements at
that variable, the strict test also becomes first-order: every
assignment satisfying internal constraints extends by these safe
symbols. This includes fixed-rank hitting sets, so at a fixed
threshold all three comparisons for their fraction of subsets are
in $\mathrm{AC}^0$. Compare \cite[pp.~43--45]{TantauV}.

\begin{proposition}\label{prop:selector}
The assertion of \cite[Conjecture~5.1]{TantauV}, that a Boolean
formula of width at most $r$ admits an equivalent irredundant one
of that width without increasing its shortest clause length, fails
for every $r\ge3$.
\end{proposition}
\begin{proof}
Use bits $a,b$ and $r-1$ selector bits. Output $a$ on even selector
parity and $b$ on odd parity. For each selector string forbid that
string together with zero on its governing bit. These width-$r$
clauses express the function; adjoin the implied clause $a\vee b$.

Fix a string, set the governing bit to zero and the other to one.
Any clause of an equivalent formula failing here must mention the
governing bit and every selector, since flipping any one of those
bits makes the output true. This forces precisely the original full
clause, even if other variables are available. All the full clauses
are thus forced and together suffice. No further clause can occur
irredundantly.

In widths at most two the assertion for nonempty formulas holds:
use the empty clause for false, and if a unit clause occurs, set
its variable accordingly, thin the residual formula and restore
the unit. With only binary clauses simply thin.
\end{proof}
The example concerns logical equivalence. Its probability under fair
bits is $1/2$, which by itself has a unit-clause representation.

\section{A structural criterion for large maximal-set counts}\label{sec:inverse}

We now allow any connected system $H$ of rank at most a fixed $r\ge2$.
Call an edge \emph{full} if its size is $r$, and a point a \emph{leaf}
if it belongs to just one edge. An attachment always uses fresh points
except for its stated interface. A full pendant at $v$ is a full edge
through $v$ with $r-1$ new leaves.

For $r=2,3$ a \emph{fork} at $v$ consists of a full edge through $v$
and a full pendant at each of its other $r-1$ points. These points
have degree two, and no point of the fork except $v$ has any incidence
outside it. At $r=2$ this is just a two-edge arm. Several forks at
one point form a \emph{bouquet}. We include the bare point as
the empty bouquet. A packing uses disjoint sets of edges;
intersections are allowed only at common attachment points.

\begin{definition}\label{def:defect}
For $m\ge2$ the defect $\dd_r(H)$ is defined as follows.
\begin{itemize}
\item At $r=2,3$, let $\nu$ be the maximum number of forks in a
packing and put $\dd_r=m-r\nu$.
\item At $r\ge4$, call a full edge with $r-1$ leaves a \emph{petal}.
Write $B$ for the number of nonpetals, $C$ for the set of petal centres
and $n_x$ for the number of petals at $x\in C$. Put
\[
 W=\min\left\{\sum_{x\in S}n_x:S\subseteq C,\
             S\cap e\ne\varnothing\ \text{for every } e\subseteq C
             \text{ in }H\right\},\qquad
 \dd_r=B+W .
\]
Thus $W=0$ if no edge lies wholly in $C$.
\end{itemize}
\end{definition}

\begin{theorem}[Inverse estimate]\label{th:inverse}
There are effective constants $K_r\ge1$ and $c_r,C_r>0$ such that
every connected $H$ of rank at most $r$ with $m\ge2$ edges satisfies
\begin{equation}\label{eq:inverse}
 K_r^{-1}\exp(-C_r\dd_r(H))
 \ \le\ \tau_r(H)\ \le\
 K_r\exp(-c_r\dd_r(H)).
\end{equation}
\end{theorem}

For $m\to\infty$, $T(H)^{1/m}\to\rho_r$ is therefore equivalent to
$\dd_r(H)=o(m)$. Staying within a fixed positive factor of the maximum
is equivalent to $\dd_r(H)=O(1)$: systems of bounded defect exist at
every large size, by using a bouquet with fewer than $r$ extra pendants
or, at higher ranks, a full star. The term $W$ is essential. A full
edge with $n$ petals on each point has $B=1$, $W=n$ and
\[
 T=\big((r-1)^n+1\big)^r-(r-1)^{nr}.
\]
The constraint on the central edge alone gives an exponential loss
even on an incidence tree.

Induced matchings or induced triangle matchings control graph stability
at fixed vertex count \cite{KP,PP}. Compare also the defect estimate
for maximal induced matchings in an outerplanar class \cite{Park} and
finite optimization for graph maximal independent sets with a minimum
degree condition \cite{GZZ}. Here a tree estimate is only the first step.
A completion can create many new blocks, so a bound in terms of its
defect does not immediately give \eqref{eq:inverse} for $H$.

\subsection{Witnesses, restrictions and completion}\label{sec:completion}

A point of a transversal is \emph{witnessed} if it is the unique chosen
point of some edge. Minimality is equivalent to every chosen point
being witnessed, by testing single deletions. An empty family has one
minimal transversal; a family containing the empty edge has none.
Isolated points do not affect $T$. Counts multiply on disjoint
components. More generally
\begin{equation}\label{eq:subproduct}
 T\Big(\bigcup_i H_i\Big)\le\prod_i T(H_i):
\end{equation}
choose within a minimal transversal a minimal hitting subset for each
part. Their union recovers the original set by minimality.
In particular $T(H)\le r^m$.

Prescribe which of some \emph{anchor} points are selected. Delete edges
hit by selected anchors and remove all anchors from the remaining edges.
The nonanchors of a compatible minimal transversal form a minimal
transversal of the residual family, since their witnesses survive.
Ignoring witnesses at the anchors thus gives an upper bound.

\begin{lemma}[Completion]\label{lem:split}
One can complete $H$ to a full incidence tree $J$ with the same number
of edges without decreasing $T$. If $H$ has a cycle, one can instead
stop at a full unicyclic system. Nonleaves of the result project
injectively to original points.
\end{lemma}
\begin{proof}
Pad short edges with new private leaves. Old solutions still work.
On a cycle detach one incidence of a point $z$ onto a new leaf $x$ in
the same edge. The removed link is not a bridge, so connectivity
persists. The cycle rank (links minus nodes plus one) drops by one.
Both operations preserve distinctness of edges. For a split, if $z$
was selected, keep just those of $z,x$ inheriting an old witness
for $z$; at least one remains. Old edges hit also by another point
stay covered, and that point's witnesses persist. If $z$ was absent,
keep both copies absent. Identifying the copies recovers the input,
so the map is injective. All padding and all detached copies are
leaves forever. This gives the last assertion, with the unpadded
incidences of each edge projecting bijectively to that original edge.
\end{proof}

\subsection{Three counts at a point}\label{sec:messages}

At a point $v$ count transversals in which every selected point other
than $v$ is witnessed. Use the vector $(a,u,b)$: root absent, root
present, and root present and witnessed, respectively. Write
$c=u-b$, so $T=a+b$. A bare root has $I=(1,1,0)$.
In any system $u$ equals $T$ of the rows missing $v$, since rows
through a selected root cannot witness other points. Also $a$ equals
$T$ after erasing $v$ from every row. We always have $T\ge u$:
from each minimal solution of the rows missing $v$, add $v$ exactly
if needed. Its old witnesses are preserved, and erasing $v$ recovers it.

Identifying the roots of otherwise disjoint systems gives
\begin{equation}\label{eq:join}
 J\big((a,u,b),(a',u',b')\big)=(aa',uu',uu'-cc').
\end{equation}
For a list of vectors, raw or normalized, use capitals and put
\begin{equation}\label{eq:local}
 C_i=U_i-B_i,\quad P=\prod_i A_i,\quad E=\prod_i(A_i+B_i),\quad
 F=E-P+\sum_i C_i\prod_{j\ne i} A_j.
\end{equation}
An edge on the listed roots and a new parent gives the branch vector
$R=(F,E,P)$ at that parent. Indeed, with parent absent, either all
chosen children already have witnesses and at least one is chosen, or a
single child needs this edge. With parent present, only the parent can
use the edge, and only when all children are absent. With no parent,
the count on a system joined at the edge is $F$. The components need
not be trees if they are otherwise disjoint.

Both operations are multilinear and coordinatewise nondecreasing on
valid inputs $A\ge0$, $0\le B\le U$. For $F$, single hits use $U_i$
and multiple hits use $B_i$; for the last coordinate of $J$ the
coefficient of $B$ is $U'-B'$. Thus a coordinatewise upper bound by
a convex combination can be substituted one input at a time.
This use of invariant convex sets has precedents in tree counting
\cite[\S\S6.2--6.3]{Rote}, \cite[Lemma~10]{Rosenfeld}.

For $r=2,3$ a fork has vector $(\beta,\alpha,\alpha-\beta)$, with
$(\alpha,\beta)=(2,1),(9,5)$ respectively. For instance, in triples
a pendant gives $(2,1,1)$ and the two pendant children give $(5,9,4)$.
A bouquet of $n$ forks gives $(\beta^n,\alpha^n,\alpha^n-\beta^n)$.
Hence attaching it to $G$ at $v$ gives
\begin{equation}\label{eq:fork}
 T_{\rm new}=\beta^n T(G)+(\alpha^n-\beta^n)u(G,v).
\end{equation}
For $r\ge4$ put $k=r-1$. Attaching $n\ge1$ petals gives instead
\begin{equation}\label{eq:petal}
 T_{\rm new}=k^n a(G,v)+u(G,v)
\end{equation}
because a selected centre is then witnessed.

\subsection{Quantitative tree estimates}\label{sec:treebound}

\begin{lemma}\label{lem:treequant}
In a full incidence tree the following estimates hold.
\begin{enumerate}
\item At $r=2,3$ and $m\ge5$ there is a packing of $\nu'$ forks,
leaving $b=m-r\nu'$ edges, such that
\[
 T\le
 \begin{cases}
  2^{(m+1)/2}(19/20)^{b/3},&r=2,\\
  (69/64)\,2^b9^{\nu'},&r=3.
 \end{cases}
\]
\item At $r=k+1\ge4$ and $m\ge2$, let $b$ count the \emph{branching}
edges, those with at least two nonleaf points. Then
\[
 T\le (1+1/k)k^m\sigma_k^b,\qquad \sigma_k=1-1/(100k).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For graphs an elementary forest estimate suffices; compare
\cite[Theorem~4]{KP}. In a forest on $n$ points with largest induced
matching of size $s$, the number of maximal independent sets is at most
$2^{n/2}q^{n-2s}$ for $q=19/20$. Induct on $n$. Isolates can be removed
since $\sqrt2 q>1$, and isolated edges contribute two on both sides.
Otherwise take a leaf and its neighbour $y$ of degree at least two.
Sets containing $y$ restrict to maximal independent sets outside its
closed neighbourhood. Those omitting $y$ contain the leaf and restrict
to maximal sets after just this pair is deleted. Both restrictions are
injective in their respective cases, and neither induced matching number
increases. The ratios to the bound sum to at most
$(\sqrt2 q)^{-3}+(\sqrt2 q)^{-2}<1$.

In our tree put $t=m+1-2s$. Each matched pair has a link to the
remaining $t$ points and there are only $s+t-1$ edges outside the
matching. All but at most $t-1$ pairs have just one such link, giving
disjoint arms with $b\le3t$. This proves the first graph bound.

For triples the finite convex bound in Lemma~\ref{lem:hull3} below
counts downward forks at a splitting point. It gives the stated
packing, including the case of none. For $k\ge3$ root at any point
of degree at least two. An outward edge is branching exactly when a
child component is nonempty. Normalize by $k^s\sigma^{b'}$ in a rooted
subtree of $s$ edges, where $b'$ counts these branching steps.
Joins are unchanged, and one divides $R$ by $k$ at an empty list of
descendants (all children bare) and by $k\sigma$ otherwise.
For $k=3$ the substitutions in Lemma~\ref{lem:hull4} below give
$A+B\le4/3$ even for $\sigma=99/100\le\sigma_3$.

Here is the proof for $k\ge4$, using $\sigma=\sigma_k$. We maintain
$A,U\le1$, $A+U\le q=1+1/k$ at every nonempty subtree. In a list
of length $n$ with $t$ nonempty components, expansion gives
\begin{equation}\label{eq:estimate}
 E\le q^t,\qquad F\le (n-t-1)P+\prod_{i:\,s_i>0}(A_i+U_i)
 \le\begin{cases} n-t-1+q^t,&t<n,\\q^n,&t=n.\end{cases}
\end{equation}
Indeed each bare child contributes $P$ in the sum in
\eqref{eq:local}, and the product includes all remaining terms with
nonnegative extras. At $t=n$ we drop $-P$.

Set $n=k$. At $t=0$ we have $(F,E)=(k,1)$. For $1\le t<k$ the first
bound for $F$ decreases with $t$ since $q^t/k<1$; here
$q^k<\sum_{j\ge0}1/j!<3$. Thus at every $t\ge1$,
$F\le k-1+1/k$ and $E<3$. For $1\le t<k$, convexity gives
\[
 F+E\le k+1-t\big(1-2(q^k-1)/k\big)\le k+1-1/5
\]
by substitution at $k=4$ and $q^k<3$ thereafter. At $t=k$,
$2q^k\le k+1-1/10$ by substitution at $4,5$ and $q^k<3$ for $k\ge6$.
These estimates suffice after division by $k\sigma$. Coordinatewise
multiplication of the first two coordinates preserves the bounds.
This proves the induction, and $T$ uses $A+B\le A+U$.
\end{proof}

\begin{lemma}[Triple certificate]\label{lem:hull3}
A full triple tree with $m\ge5$ satisfies the bound of
Lemma~\ref{lem:treequant} with the number of downward fork branches
at a suitable rooting, including all depths. In particular in the
absence of a fork, $T\le (69/64)2^m$.
\end{lemma}

\begin{proof}
A downward fork is a branch whose two children each carry just one
edge. Normalize by $2^{s-3p}9^p$ with $p$ such occurrences in the
rooted subtree. A root of size zero or one gives $I$ or
$X=(2,1,1)/2$. For sizes at least two we claim domination by a
convex combination of
\[
 Y=(4,1,1)/4,\quad Z=(3,3,2)/4,\quad L=(11,15,6)/16,\quad
 V=(0,1,1),\quad K=(5,9,4)/9 .
\]
If there is no downward fork one can omit $K$. In fact joins use
\eqref{eq:join}, and a new triple uses $R/2$ except at $XX$, where
the entire branch gives $K$. A bare input in a join is the identity,
and $II$ in a branch gives $X$.

Here are all substitutions not involving $K$. The entries are
dominating vectors, with $[aS,bT]=(aS+bT)/(a+b)$; in this table
only, omitted coefficients are one. Read unordered pairs.
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|ccccc}
 R/2&X&Y&Z&L&V\\ \hline
 I&Z&Z&Z&[Y,3Z]&Z\\
 X& * &[2L,V]&L&[3Z,L]&Z\\
 Y& &[2L,V]&L&Z&Z\\
 Z& &&L&Z&Z\\
 L& &&&Z&Z\\
 V& &&&&Z
\end{array}
\qquad
\begin{array}{c|ccccc}
 J&X&Y&Z&L&V\\ \hline
 X&Y&Y&Z&Z&Z\\
 Y& &Y&Y&Y&Y\\
 Z& &&Z&[3Z,V]&V\\
 L& &&&[7L,3V]&V\\
 V& &&&&V
\end{array}
\]
The star denotes the special branch. For example $R(X,L)/2=
(47,51,22)/64$, bounded by $(3Z+L)/4$; $J(L,L)=(121,225,144)/256$.
The checks use only
\[
 R((a,u,b),(a',u',b'))=
 (au'+a'u+bb',\ (a+b)(a'+b'),\ aa')
\]
and \eqref{eq:join}. For $R(K,I)/2$ use $(Y+Z)/2$; for $R(K,x)/2$
with any nonbare generator use $Z$. For $J(K,X)$ use $Z$, and
for $J(K,x)$ with $x=Y,Z,L,V,K$ use $(5x+4V)/9$, since
$K=(5I+4V)/9$ and $J(V,x)\le V$. This proves the induction.

Choose a point at which the branches can be put into two groups of
at least two edges each. At degree at least three one can split off
a nonsingleton branch, or two singletons if all branches are singletons.
If all degrees are at most two, delete leaf points and suppress the
degree-two points. The resulting ordinary tree on $m$ edge nodes
has maximum degree three. It is not a star, so the middle link of a
three-link path gives the split. Root at this point; partitioning
whole branches does not change which downward forks occur. These
forks have disjoint interiors. The normalized objective $A+B$ at a
join on the first four large generators, in order $Y,Z,L,V$, is
\[
 \frac1{256}
 \begin{pmatrix}
 272&240&236&64\\240&272&276&192\\236&276&265&240\\64&192&240&256
 \end{pmatrix}.
\]
Against $K$, the five entries including $K$ itself are
$29/36,37/36,145/144,1,1$. The largest entry is $69/64$.
\end{proof}

\begin{lemma}[Rank-four certificates]\label{lem:hull4}
For $k=3$ the penalized bound used in Lemma~\ref{lem:treequant}
holds. There is also the following unpenalized bound with normalization
by $3^s$. Call a nonempty rooted tree \emph{shallow} if every edge
contains the root, and \emph{deep} otherwise. A deep tree of size two
has vector $Z=(7,4,3)/9$. Every larger deep tree is dominated by a
convex combination of
\[
 Z'=(7/9,2/5,1/3),\quad N=(1/2,4/5,1/3),\quad W=(1/4,2/3,1/2).
\]
\end{lemma}
\begin{proof}
Shallow trees have vector $(1,3^{-s},3^{-s})$, bounded by
$X=(1,1/3,1/3)$, or by $Y=(1,1/9,1/9)$ for $s\ge2$.
For the penalized induction take $\sigma=99/100$, and temporarily
use $Z=Z',N,W$ equal to the following three vectors divided by 100:
\[
 (80,46,34),\quad(50,81,35),\quad(25,67,50).
\]
For the unpenalized induction take $\sigma=1$ and the vectors of the
statement, noting $Z'\le Z$. Here is a complete substitution rule
for both inductions. In each case compare coordinates using
\eqref{eq:join} or \eqref{eq:local}.
\begin{itemize}
\item For joins take unordered pairs from $X,Z,N,W$ except $XX$.
Use $Z'$ unless both inputs belong to $\{N,W\}$, when $W$ suffices.
\item For branches take triples sorted in the order $I,X,Z,N,W$,
except $III$. Divide $R$ by $3\sigma$. Use $Z'$ except as follows:
$IXX,IXZ$ use $(Z'+N)/2$, and the following use $N$:
\[
\begin{array}{c|l}
 \sigma=1 & IZZ,\ XXX,\ XXZ,\ XXN,\ XXW,\ XZZ,\ XZN,\ ZZZ\\
 \sigma=99/100 & XXX,\ XXZ,\ XXN,\ XZZ,\ ZZZ .
\end{array}
\]
In the unpenalized case only, treat $IIX$ separately: a size-one
child gives $Z$ exactly; a larger shallow child uses $IIY$, giving
$(19,10,9)/27\le Z'$.
\end{itemize}
For instance the inputs $IXX$ before division give
$(16/9,16/9,1)$. The rules compare nine joins and 34 nontrivial
branches in each case. They imply the stated bounds by multilinearity;
the penalized generators all satisfy $A+B\le4/3$.
\end{proof}

\subsection{From the completion back to the original system}\label{sec:lift}

We need a loss estimate even on disconnected families. In intermediate
families allow repeated rows. For row size at most $l\ge2$, let $z$
count the rows that are short or meet another row. If there are $s$
rows in all, then
\begin{equation}\label{eq:charged}
 T\le l^s q_l^z,\qquad q_2=\sqrt3/2,\qquad
 q_l=\sqrt{1-1/l}\quad(l\ge3).
\end{equation}
An empty row is immediate. Work component by component. A single short
row costs at least the indicated factor; if two or more copies of one
row form a component, their count is at most $l\le(lq_l)^2$.
Otherwise remove repetitions and let $t\ge2$ be the number of
distinct rows in a nonsingleton component. It suffices to bound
the count by $(lq_l)^t$. Complete to a full tree. For graphs use
$2^{(t+1)/2}\le3^{t/2}$ from the forest bound. For triples and $t\ge5$
use $(69/64)9^{t/3}\le6^{t/2}$; at $t=2,3,4$ the tree maxima
$5,9,19$ follow directly from \eqref{eq:local} (the four types at
$t=4$ are enumerated in Section~\ref{sec:triplemax}). For $l\ge4$
use
\[
 (1+1/(l-1))(l-1)^t\le (l(l-1))^{t/2}.
\]
Thus no sharp bound for large systems is needed.

\begin{proof}[Proof of Theorem~\ref{th:inverse}]
We may assume $m\ge5$, enlarging constants for smaller sizes.
In the full completion from Lemma~\ref{lem:split}, take $b$ from
Lemma~\ref{lem:treequant}. In all cases we have
\begin{equation}\label{eq:completionloss}
 \tau_r(H)\le A e^{-\lambda b}
\end{equation}
for computable $A\ge1,\lambda>0$ depending only on $r$. We shall
combine estimates of this form with estimates
$A'\exp(\mu b-\lambda' d)$, where $\lambda'>0$. Taking powers
$1-\epsilon$ and $\epsilon$ and multiplying, with $\epsilon>0$
small enough that $\epsilon\mu\le(1-\epsilon)\lambda$, gives an
exponential penalty in $d$.

\secname{Ranks at least four}
Anchor the images in $H$ of all nonleaves of the completion.
There are at most $rb+1$ of them: unless the completion is a star,
each nonleaf belongs to a branching edge. Every original row contains
an anchor. Fix a prescription deleting $h$ rows, and let $z$ count
the short or intersecting rows of the residual family of rank at
most $k=r-1$. A surviving isolated $k$-row had one anchor and $k$
other points in the original system. Its anchor was a nonleaf. If
the row was not a petal, one of its other points must occur in a
deleted row. There are at most $rh$ such isolated rows, by disjointness.
It follows that $B\le z+(r+1)h$. By \eqref{eq:charged} each prescription
contributes at most $k^{m-h}q_k^z$, whence
\[
 \tau_r(H)\le 2^{rb+1}q_k^{B/(r+1)}
\]
since $1/k\le q_k$. Combining with \eqref{eq:completionloss} gives
a penalty in $B$.

Now anchor just the actual petal centres. There are at most $rB+1$:
if $B>0$ each must meet a nonpetal, and otherwise they coincide.
Any feasible selected subset hits every all-centre row and so loses
the $k$-fold leaf choice on at least $W$ petals. Conversely take
a minimizing subset for $W$. Every unhit nonpetal has a noncentre,
so choose a minimal solution on their restriction. Selected centres
are witnessed by petals, and each remaining petal takes any one of
its private leaves. No witness is lost. Therefore
\[
 k^{m-B-W}\le T(H)\le 2^{rB+1}r^B k^{m-B-W},
\]
where the upper bound uses \eqref{eq:subproduct} on nonpetals.
Combining its upper estimate with the penalty in $B$ as above
gives a penalty in $B+W$, and the lower estimate already suffices.

\secname{Ranks two and three}
Use the packing of $p=\nu'$ forks in the completion, leaving
$b=m-rp$ edges forming its core. Each centre lies on a core edge
unless the core is empty, when the centres coincide. Take their
images as anchors, at most $rb+1$ in all. Each fork's central row
consists entirely of nonleaves, so projects to a full row of $H$.
Its $r-1$ interior attachment points are distinct from all anchors
and from the corresponding points of the other forks. Each still
belongs to its own arm, the row that was pendant there.

Fix the selected anchors. Write $j$ for the number of forks on
unselected centres. Each of these projected forks alone contributes
at most $\beta$ after restriction. In a graph its interior point is
forced. For triples there is a required pair $\{x,y\}$ and up to two
additional rows, one through each of $x,y$. Solutions containing $x$
have at most three choices, since only the row through $y$ can still
need a representative, and likewise with $x,y$ interchanged. If both
lists can require an extra representative, the two rows survive
and neither contains the opposite point. Then $\{x,y\}$ occurs in
both lists. Otherwise one list has at most one choice. This gives
the bound five.

Of the $(r-1)(p-j)$ arms at selected centres, let $h$ be deleted
and $z$ be short or intersecting among the remaining arms.
The others are full, pairwise disjoint, and avoid the anchors.
At most $r(b+rj+h)$ of these isolated arms meet any original core
row, a fork on an unselected centre, or a deleted arm. Discard those
also. Each fork on a selected centre with all arms left is intact in
$H$: apart from its centre, every point of every other such central
row lies on its own arm. If that arm was deleted it was covered by
the exclusion, and otherwise intersection away from anchors was
already ruled out. This also rules out incidences from the central
rows of partially discarded forks. These intact forks form a packing.
Writing $\dd=\dd_r(H)$ gives
\begin{equation}\label{eq:damaged}
 \dd\le b+rj+r\big(h+z+r(b+rj+h)\big)
       \le10b+30j+12h+3z .
\end{equation}
For the chosen prescription, use \eqref{eq:subproduct} on the core,
the $j$ forks and the remaining arm family, and apply
\eqref{eq:charged} to that family. Since $\alpha=r^{r-1}=\rho_r^r$,
summing gives
\[
 \tau_r(H)\le 2^{rb+1}(r/\rho_r)^b
       \max (\beta/\alpha)^j r^{-h}q_r^z ,
\]
where the maximum is over feasible prescriptions.
With $\zeta=\max(\beta/\alpha,1/r,q_r)<1$ the last factor is at most
$\zeta^{(\dd-10b)/30}$ by \eqref{eq:damaged}.
Apply \eqref{eq:completionloss} once more.

Finally take a maximum packing in $H$ itself. Select all its centres,
at most $r\dd+1$ of them, and solve the unhit core minimally.
At each centre carrying $n$ forks there are $\alpha^n-\beta^n$
choices witnessing that centre, with all other selected points
witnessed as well. The interiors are private, so the choices combine:
\[
 T(H)\ge(1-\beta/\alpha)^{r\dd+1}\rho_r^{m-\dd}.
\]
This completes both bounds.
\end{proof}

\section{From blocks to a well-ordered spectrum}\label{sec:cores}

Use the following parameters. A block means a fork at the two smaller
ranks and a petal otherwise; $\delta$ is its number of edges.
\[
\begin{array}{c|cccc}
 r&\delta&\alpha=\rho_r^\delta&\beta&\theta=\beta/\alpha\\ \hline
 2&2&2&1&1/2\\
 3&3&9&5&5/9\\
 k+1\ge4&1&k&1&1/k
\end{array}
\]
Polynomial covers for bounded defects and the derived sets of their
values have a precedent in integer complexity
\cite{Alt,AltRep,AA}. Here the variables measure actual attachments;
the signs of coefficients alone need not imply monotonicity.

\subsection{The canonical marked core}

For $m\ge5$ all forks at $r=2,3$ automatically form a packing.
Their central edges have at least two nonleaves, whereas an arm has
one. A shared arm would determine the same central edge at its
degree-two point. Two orientations of the same central edge would
force a pendant at every point with all these points of degree two,
an isolated system of $r+1$ edges. Any other overlap at an interior
point forces a shared edge because all its incidences are accounted
for. At higher ranks all petals are likewise intrinsic.

Remove all blocks simultaneously, retaining and marking their centres.
The result $G$ is connected, possibly a single marked point. Write
$e=|E(G)|$, and $n_i\ge1$ for the number of removed blocks at mark
$i$, $1\le i\le t$. Then
\begin{equation}\label{eq:core}
 e\le\dd_r,\qquad t\le re+1,\qquad
 m=e+\delta\sum_i n_i.
\end{equation}
The cycle rank is unchanged because each block is an incidence tree
meeting the rest at just one point.

For a given marked core, whether this removal recovers it depends only
on which points are marked, not on the positive multiplicities, provided
$m\ge5$. Indeed, in a nonempty core every marked point becomes a
nonleaf, and the other degrees do not change. This decides all further
petals. A further fork could not use an attached block by disjointness;
within the core its interior points must be unmarked, and its centre
can be marked. The bare case is immediate. Thus admissibility can be
tested by attaching, for example, five blocks at every mark.
Two decorated systems are isomorphic exactly when there is a marked-core
isomorphism preserving multiplicities: necessity follows from intrinsic
removal and sufficiency by extending the isomorphism on the blocks.

\subsection{The polynomial}

\begin{lemma}\label{lem:poly}
For any base $G$ with distinct marked points, canonical or not,
attach $n_i\ge1$ blocks at each. There is a multi-affine polynomial
$P_G$ nondecreasing in each coordinate on $[0,1]^t$ such that
\[
 \tau_r(H)=\rho_r^{-e}P_G(\theta^{n_1},\ldots,\theta^{n_t}).
\]
Its values at the corners are integers.
\end{lemma}
\begin{proof}
At the two smaller ranks let $u_G(S)$ denote $T$ after deleting all
edges meeting marks in $S$. This does not delete blocks at other
marks. Iterating \eqref{eq:fork} gives
\begin{equation}\label{eq:multi}
 P_G(\vect x)=
 \sum_{S\subseteq[t]}u_G(S)\prod_{i\in S}(1-x_i)
                              \prod_{i\notin S}x_i.
\end{equation}
The injection proving $T\ge u$ in Section~\ref{sec:messages} gives
$u_G(S)\ge u_G(S\cup\{i\})$. Interpolation gives monotonicity.

At higher ranks let $c_G(S)$ count minimal solutions after deleting
edges hit by $S$ and erasing \emph{all} marks from the remaining edges.
Every selected mark is witnessed by a petal. The other petals each
take one of $k$ leaves. Hence
\begin{equation}\label{eq:highpoly}
 P_G(\vect x)=\sum_{S\subseteq[t]}c_G(S)\prod_{i\in S} x_i.
\end{equation}
The coefficients are nonnegative, and $c_G(S)>0$ precisely when $S$
hits every edge entirely among the marks.
\end{proof}

\subsection{Limits of a geometric grid}\label{sec:grid}

Consider all connected systems, or require a cycle, or prescribe
any cycle rank $\ell\ge0$. Optionally require uniformity, a single
residue of $m$ modulo $\delta$, or both. Let $S$ consist of the
corresponding positive values $\tau_r$. Above any $c>0$,
Theorem~\ref{th:inverse} and \eqref{eq:core} leave only finitely
many possible marked cores, effectively bounded for algebraic $c$.
Use the bound for $c/2$. One may use \emph{all} connected bases
within this edge bound, including a single marked point when
allowed, with arbitrary choices of distinct marks. Impose the
chosen cycle, uniformity and residue conditions on the base.
Attach positive numbers of blocks at all marks. Allow no marks
on nonempty bases as one option; add the eligible systems with
$m<5$ as constants. Every such decoration stays in the class.
Hence near $[c,\infty)$ the closure of $S$ is given by the positive
parts of finitely many compact images
\begin{equation}\label{eq:grid}
 F(K^t),\qquad K=\{0\}\cup\{\theta^n:n=1,2,\ldots\},\qquad
 F=\rho_r^{-e}P_G .
\end{equation}
The original images use only positive coordinates. There is no
strictly increasing sequence of values: on a fixed grid one could
pass to a subsequence in which each coordinate is constant or
decreasing, contrary to monotonicity.

For $A\subseteq[t]$ write $F_A$ for $F$ with coordinates outside $A$
set to zero. A jump $A\subsetneq B$ is \emph{strict} when
$F_B-F_A$ is not identically zero. This nonnegative multi-affine
difference is then positive at all interior settings on $B$, by
interpolation at the binary corners. Write $l(A)$ for the maximum
number of strict jumps in a chain starting at $A$.

\begin{lemma}[Releasing marks]\label{lem:grid}
The height of $x\ge c$ in the positive closure is the maximum of
$l(A)$ over its grid preimages with positive support $A$.
For a preimage with exactly $j$ zeros giving height $j\ge1$ by
this rule, some one of those coordinates can be released strictly
while the others remain zero.
\end{lemma}
\begin{proof}
Membership in $D^j S$ is equivalent to some such chain of length
at least $j$. At $j=0$ this is \eqref{eq:grid}. For the upper
induction choose a sequence of distinct points of the preceding
derivative converging to $x$. Locally we can use the same finite
cover, since it includes an open neighbourhood of the cutoff
within the spectrum. Pass to one grid, one positive support $B$
and convergent preimages. In the limit, all positive coordinates
on the resulting support $A$ are eventually constant by isolation
in $K$. Thus $A\subsetneq B$ and the first jump must be strict,
or the values would be eventually constant. The chain from $B$
gives the rest.

Conversely, for the first strict jump $A\subsetneq B$, give all
the coordinates in $B\setminus A$ the same value $\theta^n$.
The new points have the shorter chain and converge from strictly
above, hence include infinitely many distinct values. This proves
the equivalence by induction. A chain cannot use more jumps than
there are zeros. At equality all jumps add a single coordinate.
\end{proof}

\begin{corollary}[Effective ordinal positions]\label{cor:gridindex}
For these classes, membership and zero-based ordinal position are
computable for both $S$ and $D^0S$ at positive real algebraic
arguments. Heights and the inverse position maps are computable.
\end{corollary}
\begin{proof}
Build representatives for \eqref{eq:records} at cutoff $c$ on each
grid. Start at zero. At value $x\ge c$ stop, marking this point
with $l(A)$ for its positive support $A$. Otherwise fix an integer
$N$ so large that changing any number of remaining coordinates from
zero to at most $\theta^{N+1}$ changes the value by less than $c-x$.
For example multiply $\theta^{N+1}$ by the sum of suprema of the
first partials, computable at corners. Branch over setting one
remaining coordinate to $\theta^n$, $1\le n\le N$, trying every such
choice. Stop without output if no coordinates remain.

For a preimage of $y\ge c$ witnessing its height, some branch can
follow that preimage at every nonterminal step, by the choice of $N$.
It stops at $x\in[c,y]$ by setting some coordinates of the preimage
to zero. If $x<y$ we can prepend a strict jump to the original
support. If $x=y$ we can still make the original first jump directly
from the smaller support, by monotonicity, if there was a jump.
This proves \eqref{eq:records}.

To test membership in $S$ at $c$, use the same list: a stopped
preimage giving $c$ must stay at $c$ on filling all remaining zeros
with $\theta$, for at least one such preimage. This is sufficient,
and is necessary by following a positive preimage and using the
strict-jump test. All values are algebraic. Apply
Lemma~\ref{lem:records} and enumerate representations for inversion,
as in Theorem~\ref{th:all}.
\end{proof}

The number of zero coordinates alone would give only an upper bound:
for $1+x_1x_2$ the height at one is one, with a joint first jump.
For comparison, Cantor normal forms are computable for automatic
ordinals \cite[Corollary~17]{KM}. Once the local grids are given,
even comparisons of two such values reduce to Presburger arithmetic.
Sort the powers in a difference $\sum a_i\theta^{L_i}$ on fixed
supports, with $L_i$ linear in the multiplicities. A nonzero leading
term fixes the sign across a sufficiently large gap by the sum of
absolute coefficients. Otherwise branch over the finitely many
smaller gaps and combine the first two terms, dropping zeros.
Our record calculation uses the actual strict directions and
works also in the probability setting.

\subsection{A common lower construction}\label{sec:chain}

Take $t\ge2$ marked points in a chain, joining each consecutive pair
by a full edge with $r-2$ fresh points. At each mark add one private
full pendant, and at the first add $h$ more, $0\le h<\delta$.
Figure~\ref{fig:chain}(b) shows the triple case with three marks,
one fork per mark and $h=\ell=0$.
To prescribe cycle rank $\ell>0$, take $\ell$ loose triangles through
a new common point $y$ (a cycle point of each), otherwise disjoint,
and join $y$ to the first mark by a full edge with fresh remaining
points. A loose triangle has three full edges meeting pairwise at
three distinct points, with all other points private. For $\ell=0$
omit this addition. The base has
\[
 e=2t-1+h+3\ell+\mathbf1_{\ell>0}.
\]
It has cycle rank $\ell$, since each triangle creates exactly one
cycle and the attachments are at single points or by bridges.

Here $P_G(\vect0)>0$ and every first partial derivative at zero is
positive. At high ranks use \eqref{eq:highpoly}: there is no all-mark
edge. At low ranks delete the edges through all marks, then restore
the rows through a single mark $i$ that avoid the others. Choosing
$i$, witnessed by a private pendant, allows every old solution.
There is also a solution omitting $i$, since erasing $i$ creates no
empty row. Apply \eqref{eq:multi}. These arguments need no
canonicity of the chosen base.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}\small
\begin{picture}(400,91)
 \color{quiet}\linethickness{.53pt}
 \seg{21}{47}{77}{47}\seg{77}{47}{133}{47}
 \seg{49}{47}{49}{31}\seg{105}{47}{105}{31}
 \multiput(21,47)(56,0){3}{\seg{0}{0}{-10}{16}\seg{0}{0}{10}{16}
  \seg{-10}{16}{-17}{29}\seg{-10}{16}{-4}{29}
  \seg{10}{16}{4}{29}\seg{10}{16}{17}{29}
  \edgept{-10}{16}\edgept{10}{16}\dotpt{-17}{29}\dotpt{-4}{29}
  \dotpt{4}{29}\dotpt{17}{29}\markpt{0}{0}}
 \edgept{49}{47}\edgept{105}{47}\dotpt{49}{31}\dotpt{105}{31}
 \ptxt{21}{35}{$z_1$}\ptxt{77}{35}{$z_2$}\ptxt{133}{35}{$z_3$}
 \ptxt{77}{9}{\footnotesize (a) Chain of cones}
 \put(180,5){\color{quiet}\line(0,1){77}}
 \seg{225}{39}{292}{39}\seg{292}{39}{359}{39}
 \seg{258}{39}{258}{24}\seg{326}{39}{326}{24}
 \multiput(225,39)(67,0){3}{
  \seg{0}{0}{0}{11}\seg{0}{11}{-14}{21}\seg{0}{11}{14}{21}
  \seg{-14}{21}{-18}{31}\seg{14}{21}{18}{31}
  \seg{-18}{31}{-26}{40}\seg{-18}{31}{-11}{40}
  \seg{18}{31}{11}{40}\seg{18}{31}{26}{40}
  \seg{0}{0}{0}{-12}\seg{0}{-12}{-9}{-20}\seg{0}{-12}{9}{-20}
  \markpt{0}{0}\edgept{0}{11}\dotpt{-14}{21}\dotpt{14}{21}
  \edgept{-18}{31}\edgept{18}{31}\dotpt{-26}{40}\dotpt{-11}{40}
  \dotpt{26}{40}\dotpt{11}{40}\edgept{0}{-12}\dotpt{-9}{-20}\dotpt{9}{-20}}
 \edgept{258}{39}\edgept{326}{39}\dotpt{258}{24}\dotpt{326}{24}
 \ptxt{292}{6}{\footnotesize (b) Chain with forks}
\end{picture}
\caption{Incidence trees for triples. Squares are edges, dots are
points, and rings mark the interfaces. In (a) each apex lies over two
disjoint pairs. In (b) each marked point carries one fork above the
chain and one base pendant below. Repetitions vary independently.}
\label{fig:chain}
\end{figure}

\begin{theorem}[Normalized maximal sets]\label{th:normalized}
For connected systems of rank at most $r\ge2$,
$\ord\{\tau_r(H)\}=\omega^\omega$. This remains true on requiring
a cycle or prescribing any fixed cycle rank $\ell\ge0$, and even on
restricting $m$ to any one residue modulo $\delta$. Full rows
may be required throughout. In any such residue $s$, every positive limit of $\rho_r^s\tau_r$ belongs to
$\mathbb Z[1/\alpha]$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:grid}, above each positive cutoff the heights
are bounded by a finite number. Thus $D^\omega S=\varnothing$.

For a positive limit take a
subsequence on one core, with each multiplicity constant or tending
to infinity. Absorb the constant blocks into the base. The limit is
an integer corner value times $\rho_r^{s-e'}$ for the new base size
$e'\equiv s\bmod\delta$. Fixed small examples have the same property.

For the lower bound use the chain, taking $\ell=0$ in the unrestricted
class and $\ell=1$ if only a cycle is required. Choose $h$ for the
desired residue. Every jump adding one coordinate is strict:
the first partials at zero are positive and the difference on the
face in question is therefore not identically zero.
Lemma~\ref{lem:grid} supplies points of height at least $t$ for
every $t\ge2$, so Lemma~\ref{lem:order} proves the assertion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:compare}]
For $b\ge2$ the last upper bound suffices. At $\ell=0$ the decorated
chain is a full incidence tree, so every pair-codegree is at most one.
Its pathwidth is at most two: off a mark each pendant or block leaves
a star or a path with leaves, of pathwidth one. Add the mark to each
bag of its piece and concatenate there, using the connecting star
bags as in Lemma~\ref{lem:cones}. This proves the lower bound on the
same class.

For $b=1$ the point degrees are bounded, say by $D'$, by the
pathwidth argument or by hypothesis. By \eqref{eq:core} at most
$D'(r\dd_r+1)$ blocks occur, so $m\le\dd_r+\delta D'(r\dd_r+1)$.
Theorem~\ref{th:inverse} makes every positive cutoff finite.
Loose paths supply infinitely many values since their positive
ratios tend to zero. Finally, degree at most one and connectivity
force a single edge.
\end{proof}

\section{Every fixed position at a fixed size}\label{sec:rank}

We drop the width and codegree constraints. In this section a class
means all connected systems of rank at most $r$, those with a cycle,
or those with prescribed cycle rank $\ell\ge0$. For the first two
classes put $\ell=0,1$ respectively in bounds and lower constructions
only. The list at size $m$ contains the \emph{distinct} values of $T$
in decreasing order. The multiplicity at a position is the number
of isomorphism types there, without labels.

\begin{theorem}[Eventual rankings]\label{th:rank}
For each $r\ge2$ there is an effective $L_r$ such that the following
holds for any of these classes and $j\ge1$, once
\[
 m\ge L_r j(\ell+1).
\]
The $j$th position exists. On each residue $m=\delta d+s$,
$0\le s<\delta$, its value equals
\begin{equation}\label{eq:pair}
 A\alpha^d+B\beta^d,
 \qquad A,B\in\mathbb Q,\quad A>0,\quad B\ge0 .
\end{equation}
The coefficients depend on the class, rank cap, residue and position,
not on $d$. For $r\ge4$ the constant term $B$ is a positive integer
and the multiplicity is constant. For $r=2,3$ the multiplicity is a
quasipolynomial in $d$, with degree and period bounded in terms of
$r,\ell$ alone. All the data are effectively computable.
\end{theorem}

Here a quasipolynomial agrees with a polynomial on each residue
modulo a fixed positive period. We will sharpen the multiplicity
conclusion for two of the classes in Section~\ref{sec:sharp}.

\subsection{Transfers and a common cutoff}

With all but two variables fixed, write the polynomial of
Lemma~\ref{lem:poly} as
\[
 a_0+b_i x_i+b_h x_h+c_0 x_i x_h.
\]
Both $b_i,b_h$ are nonnegative by monotonicity with the other variable
zero. Each, as a function of the remaining variables, is multi-affine
and nonnegative on their cube. At an interior point it vanishes only
if it vanishes identically, by interpolation of its corner values.
Call the pair \emph{flat} when both vanish identically. This property
depends only on the marked core.

Fix $n_i+n_h=N$, with both positive. The only varying part is
$b_i\theta^{n_i}+b_h\theta^{N-n_i}$. It is constant for a flat pair
and otherwise strictly convex in $n_i$. The chain construction of
Section~\ref{sec:chain} with $t=2$ has a nonflat pair. Choose $h$ in
that construction to get the right residue; $e\le3\ell+6$. Then
$N=(m-e)/\delta$, and at least $\lceil(N-1)/2\rceil$ distinct
values occur, since a strictly convex function assumes each value
at most twice. Every one has $\tau_r\ge\rho_r^{-e}$ since the constant
corner is positive and integral. Consequently, once
$m\ge C(r)(j+\ell+1)$, all systems at the first $j$ positions have
\begin{equation}\label{eq:cut}
 \tau_r\ge \rho_r^{-(3\ell+6)},\qquad
 \dd_r,\ e,\ t=O_r(\ell+1)
\end{equation}
by Theorem~\ref{th:inverse} and \eqref{eq:core}. In particular the
bounds for the marked cores do not grow with $j$.

Call a mark large if $n_i>j$. In a system at one of the first $j$
positions every pair of large marks is flat. Otherwise strict
convexity gives a strictly improving unit step in at least one
direction and then $j$ successive strictly improving steps in that
direction, by increasing first differences. The multiplicities
remain positive and the cycle rank is unchanged. This would give
$j$ distinct larger values.

\subsection{Finite patterns and order}

Enumerate the admissible marked cores within the size bound
\eqref{eq:cut}, in the given class and residue. Use the effective
upper bound on $e$ there; no test of the decorated count is needed
at this step. A \emph{pattern} assigns a value from $1$ to $j$ to
each small mark and specifies a set $I$ of large marks, pairwise flat.
Take patterns up to isomorphism preserving these data. For
$m$ larger than a sufficiently large constant times $j(\ell+1)$,
$I$ is nonempty for every actual high system by \eqref{eq:core},
and every enumerated pattern with $I\ne\varnothing$ can be realized:
the prescribed small values and $j+1$ at every large mark use only
$O_r(j(\ell+1))$ edges, and surplus blocks can all be put at one mark.

Within a pattern the value depends only on the sum of the large
multiplicities, by transferring blocks between flat pairs. Freeze
all but one large mark at $j+1$, retaining also all small assignments.
The base before decorating the remaining mark has $e'=\delta f+s$
edges. Let $a,u,T$ be its two rooted counts and total as in
Section~\ref{sec:messages}. Equations~\eqref{eq:fork}
and \eqref{eq:petal} give respectively
\[
 u\alpha^{d-f}+(T-u)\beta^{d-f}\quad(r=2,3),\qquad
 a k^{m-e'}+u\quad(r=k+1\ge4).
\]
Here $u\ge1$ and $T\ge u$. At high ranks discard patterns with $a=0$
once they are below the cutoff, as justified next.

Choose an effective integer $L=O_r(j(\ell+1))$ bounding all $e'$,
also at least $3\ell+6$. The three base counts are at most $r^L$,
by \eqref{eq:subproduct} applied also to restricted rows.
Distinct leading coefficients in \eqref{eq:pair} differ by at least
$\alpha^{-L}$, and all secondary coefficients lie in $[0,r^L]$.
Thus $(\alpha/\beta)^d>\alpha^Lr^L$ enforces lexicographic order
on distinct coefficient pairs. At higher ranks
$k^{m-(3\ell+6)}>r^L$ also rules out zero leading coefficients
by \eqref{eq:cut}. Both inequalities hold after enlarging $L_r$ in
the statement. Merge equal coefficient pairs. All high systems
are represented and every pattern in the list gives genuine systems,
so the first $j$ positions are correct.

\subsection{Multiplicity}

At $r\ge4$ a pair $i,h$ can be flat only if both have singleton
core rows. Indeed if $\{h\}$ is not a row, the coefficient for all
marks except $h$ in \eqref{eq:highpoly} is positive, giving $b_i>0$
at positive remaining arguments. Interchange $i,h$. If there were
two large marks, the last chosen mark in the preceding evaluation
would therefore have $a=0$. Thus only one large mark remains on a
surviving high pattern and its multiplicity is fixed by $m$.

For $r=2,3$ take the automorphisms of the marked core preserving
the small assignments and the large set $I$, and let $\Gamma$ be
their induced permutation group on $I$. The free sum after putting
$j+1$ blocks at each large mark is
\[
 N=(m-e)/\delta-\sum_{i\notin I}n_i-(j+1)|I|.
\]
The pattern contributes
\begin{equation}\label{eq:orbits}
 \frac1{|\Gamma|}\sum_{\pi\in\Gamma}[z^N]
 \prod_{O\text{ cycle of }\pi}(1-z^{|O|})^{-1}
\end{equation}
types. Indeed a fixed assignment is constant on permutation cycles.
Counting pairs of an assignment and a group element fixing it gives
$|\Gamma|$ per orbit. Each proper rational function in \eqref{eq:orbits}
has poles only at roots of unity, of orders at most $|I|$.
Partial fractions give a quasipolynomial for $N\ge0$, of degree
at most $|I|-1$ and period dividing $\operatorname{lcm}(1,\ldots,|I|)$.
Since $N$ differs from $d$ by a constant, summing over the tied
patterns proves Theorem~\ref{th:rank}.

For fixed $r$ and class, even the symbolic description through
position $j$ can be found in time polynomial in $j$ after a finite
precomputation depending on the class and rank cap. There are
boundedly many marked cores with bounded $t$, so at most a constant
times $(j+1)^t$ choices per core. Compute the corner counts and
permutations once on the cores. Evaluating the polynomials with
exponents $O(j)$, or taking their affine parts in the last variable,
gives coefficient pairs of $O(j)$ bits using a bounded number of
rational operations and integer powers of fixed bases. The cycle
products in \eqref{eq:orbits} come from a fixed finite list; their
shifts are $O(j)$. Sorting, merging and summing these descriptions
therefore costs polynomial bit time in $j$, not in $\log j$.

\partmark{II}{SHARP COUNTS}
\section{The first levels and the price of a cycle}\label{sec:results}

Theorem~\ref{th:rank} does not specify which cores come first.
We now determine the largest count $M_r(m)$, the second distinct
count $g_r(m)$ and the largest count $h_r(m)$ subject to an incidence
cycle. The class for $M_r,g_r$ consists of all connected systems with
$m$ edges of size at most $r$. We take $r\ge2$ throughout. Short edges are allowed also for $h_r$.
We suppress $r$ when it is fixed.

\begin{theorem}[Exact counts]\label{th:exact}
For one edge $(M,g)=(r,r-1)$. For $r=k+1\ge3$ and two edges,
\[
 (M,g,h)=(k^2+1,\ k(k-1)+1,\ (k-1)^2+2).
\]
For $r=3$ the following table applies from $m=3$ on, with the
overrides immediately below it:
\begin{equation}\label{eq:triple}
\begin{array}{c|lll}
 m&M&g&h\\ \hline
 3d   &9^d &57\cdot9^{d-2}+8\cdot5^{d-2}
            &51\cdot9^{d-2}+2\cdot5^{d-2}\\
 3d+1 &15\cdot9^{d-1}+2\cdot5^{d-1}&15\cdot9^{d-1}
            &93\cdot9^{d-2}+16\cdot5^{d-2}\\
 3d+2 &3\cdot9^d+2\cdot5^d&3\cdot9^d+4\cdot5^{d-1}
            &3\cdot9^d+4\cdot5^{d-1}
\end{array}
\end{equation}
\[
\begin{array}{c|rrrrrrrr}
 m&3&4&5&6&7&8&9&10\\ \hline
 M&9&19&37&81&145&293&729&1265\\
 g&7&17&33&69&135&265&553&1215\\
 h&7&17&31&61&121&263&485&929
\end{array}
\]
For $r=k+1\ge4$ and $m\ge3$ put $Q=(k-1)k^{m-1}$. Then
\begin{equation}\label{eq:high}
 M=k^m+1,\qquad g=Q+k^{m-2}+k+1,\qquad
 h=1+\big((k-1)^2+1\big)k^{m-2},
\end{equation}
except that $h_4(3),h_4(4),h_4(5),h_4(6)$ are $17,46,142,463$.

All equality types for $r\ge3$ are given in the proofs:
Sections~\ref{sec:triplemax}--\ref{sec:runner} for full triple trees,
Section~\ref{sec:high} for the full threshold $T\ge Q$ at higher ranks,
Sections~\ref{sec:cychi}--\ref{sec:cyclow} for cyclic types, and
Section~\ref{sec:mix} for the passage to arbitrary systems.
\end{theorem}

For the numerical graph endpoint, $M_2(2d)=2^d$ and
$M_2(2d+1)=2^d+1$. The second values are
$g_2(2d+1)=2^d$, $g_2(2)=1$, $g_2(4)=3$, and
$g_2(2d)=3\cdot2^{d-2}+1$ for $d\ge3$.
Cycles first occur at $m=3$; for $m\ge3$,
$h_2(2d+1)=2^d+1$ and $h_2(2d)=3\cdot2^{d-2}$.
We give the reduction to known graph bounds below.

\secname{What the cycle costs}
In triples the limiting ratios $(g/M,h/M)$ on the three successive
residues are
\[
 (19/27,17/27),\qquad(1,31/45),\qquad(1,1).
\]
Thus on residue two an incidence cycle is compatible with the second
position, even with a vanishing relative loss from the maximum. At
higher ranks the limits are $(1-1/k+1/k^2,1-2/k+2/k^2)$.
These statements follow by division of the displayed formulas.

\secname{Relation to earlier bounds}
Counting minimal transversals of a given $\beta$-acyclic hypergraph
\cite[Theorem~12 of the preprint]{BCK} is different from optimizing
over connected systems. Yolov's bound for clutters
\cite[Theorem~1.5]{Yolov} involves both edge count and rank, but
also a matching minor: contracting a triple star at its centre gives
$m$ disjoint pairs. With that matching parameter the binomial bound
gives $4^m$. Removing subsumed edges could change $m$ and connectivity.
A full triple incidence tree is tripartite by colouring outwards,
giving the two new points in each edge the two colours missing at
the old point. The vertex bound $1.5012^n$ in
\cite[Theorem~2]{BBKK} at $n=2m+1$ gives a per-edge base
$1.5012^2>\sqrt[3]{9}$. For comparison,
\cite[Theorem~1.2]{BGH} concerns \emph{strong} independence:
at most one point of any edge may be selected there.

The same extremal values count terms in a shortest DNF for a monotone
CNF with the given input clauses; compare \cite[Fact~33]{MST}.
Indeed satisfying sets of true variables are transversals.
The minimal ones give a DNF by taking their positive conjunctions.
Conversely the positive literals of any consistent implicant must
by themselves form a satisfying set, by setting the other variables
false. A term true on a minimal set must therefore have exactly
that set of positive literals. This requires a separate term for
each such set. Here $m$ counts input clauses, not the size of a
minimized CNF.

\subsection{One or two edges; the graph endpoint}\label{sec:graph}

The one-edge claims are immediate. Two distinct edges of sizes
$a,b$ with intersection size $t\ge1$ give $t+(a-t)(b-t)$ choices.
At fixed $t\le r-1$ the full-size value $t+(r-t)^2$ is strictly
largest, and it drops by $2(r-t-1)$ on passing to $t+1$ for
$t\le r-2$. Thus for $r\ge3$ the unique winner is the full star;
the second count comes from overlap one with one edge shortened by
one leaf, also from the full overlap-two type if $r=3$.
The latter full type alone attains $h$. At one edge the respective
types have sizes $r$ and $r-1$.

For graphs, completion gives a tree on $m+1$ vertices. The tree theorem
of Wilf and Sagan \cite{Wilf,Sagan} gives the stated $M_2$; at even
$m$ its sole maximizing tree is a bouquet. For the cyclic bound complete
instead to a connected simple unicyclic graph on $m$ vertices. Apply
\cite[Theorem~3.1(II) in the preprint]{GKSV} with cycle parameter one
and $m\ge3$ vertices. The bounds are attained, at odd size by a
triangle with $d-1$ arms at one point, at even size by a bridge from
a triangle to the centre of a $(d-2)$-arm bouquet (possibly bare).

Second values for trees were studied by Jou and Lin \cite{JL};
see also \cite[Theorems~2.4 and 3.1]{JLforest} for the tree result
and rankings on forests. Here are details for the edge parameter,
including singletons. At odd size use $d$ arms and a singleton at
their centre to get $2^d$, one below the maximum. At $m=2$ direct
counting suffices. For $m=2d\ge4$ a full tree without an arm has
two leaves at a common neighbour: take a penultimate point of a
longest path. Deleting one such leaf preserves the count since a
maximal independent set contains both leaves or neither. Thus
$T\le2^{d-1}+1$.

Otherwise remove an arm, leaving a tree $S$ of $2h=2d-2$ edges.
The original count is $T(S)+u(S)$ at the attachment. Each branch
at that root has a child of size $j$ and consumes $j+1$ edges.
For even $j$ the child contributes at most $2^{j/2}$ to $u$;
there are evenly many such children and each pair costs a factor
$1/2$ relative to $2^h$. For odd $j$ the normalized factor is at
most $1/2+2^{-(j+1)/2}$, at most $3/4$ unless $j=1$.
Hence $u(S)\le(3/4)2^h$ unless the root centres a bouquet, giving
a winner. For nonoptimal $S$ this proves the claimed second upper
bound by induction. In an optimal $S$ the noncentral rootings at a
leaf or an arm's middle point give $u=2^{h-1}+1$ or $2^{h-1}$
respectively, by deleting the incident edges. For $h=1$ the other
leaf is also a centre; this gives the base $g_2(4)=3$. At $h\ge2$
the leaf attains the stated second value. A short system padded to a
bouquet has at most $2^{d-1}$ solutions, since shortening one arm
forces its middle point; cyclic systems are covered by $h_2$.
This proves the graph assertions.

\section{Full triple trees: the maximum}\label{sec:triplemax}

In Sections~\ref{sec:triplemax} and \ref{sec:runner} all edges are
triples and the incidence graph is a tree. Use $f(m)$ for the proposed
$M_3(m)$ and put $f(0)=1$. Our raw rooted notation for the rest of
the sharp triple analysis is
\[
 I=(1,1,0),\quad L=(2,1,1),\quad H_0=(4,1,1),\quad K=(3,3,2).
\]
These are a bare point, a pendant, and a two-edge tree rooted at
its meeting point or a leaf, respectively. We use $J,R$ for both
rooted operations and their vectors. In particular $R(L,L)$ is a
fork. Two useful branches are
\begin{equation}\label{eq:two-branches}
 P_1=R(L,K)=(11,15,6),\qquad P_0=R(L,H_0)=(7,15,8).
\end{equation}

\begin{proposition}\label{prop:tripletree}
The full tree maximum is $f(m)$. The following are all the types.
\begin{itemize}
\item At $m=1$ take a triple; at $m=4$ a central triple with a
pendant at each point.
\item At $m=3d$, $d\ge1$, take a bouquet of $d$ forks. At $m=3$
also take the common-centre star.
\item At $m=3d+1$, $d\ge2$, take $P_1$ and $d-1$ forks at its root.
\item At $m=3d+2$, $d\ge0$, take a central triple $\{v,w,p\}$
with a pendant at $p$. Split $d$ forks between $v,w$ in all unordered
ways, including zero on one side.
\end{itemize}
\end{proposition}

For a split $i,d-i$, removing the same fixed multiset from the degree
multiset leaves $i+1,d-i+1$. Thus the unordered splits give distinct
types, including the zero case. The same argument will apply to the
two-ended second types below.

\subsection{Bounding the present-root count}

We prove the proposition by strong induction. Assuming the maximum
for smaller sizes, consider a rooted tree $S$ of $s=3q+j<m$ edges.
Its present-root count satisfies
\begin{equation}\label{eq:u}
 u(S)\le9^q\gamma_j,\qquad (\gamma_0,\gamma_1,\gamma_2)=(1,5/3,3).
\end{equation}
Indeed a branch with child sizes $a,b$ has present count equal to
the product of the two child totals. In residue $i$ each child total,
divided by $9^{\lfloor a/3\rfloor}$ or $9^{\lfloor b/3\rfloor}$,
is at most $1,3,5$ respectively, by the formulas for $f$.
In residues one and two these bounds require sizes one and two,
respectively. Charging one edge for the branch and a factor $1/9$
for each carry gives
\begin{equation}\label{eq:res}
\begin{array}{c|rrrrrr}
 \text{child residues}&00&01&02&11&12&22\\ \hline
 \text{branch residue}&1&2&0&0&1&2\\
 \text{normalized bound}&1&3&5/9&1&5/3&25/9 .
\end{array}
\end{equation}
At a join the present counts multiply. Combining two nonzero residues
strictly loses against the target, since $(5/3)^2<3$,
$(5/3)3/9<1$ and $3^2/9<5/3$. This proves \eqref{eq:u}.
Equality permits ordinary forks and only the following additions:
\begin{itemize}
\item residue zero: none;
\item residue one: one branch $P_0$ or $P_1$;
\item residue two: one branch $R(L,x)$ where $x$ roots a winning
$3h$-edge child, $0\le h\le q$, including the bare case.
\end{itemize}
These are exact equality conditions whenever the sizes fit.

\subsection{Deleting a fork}

The first two tree sizes are unique. At three edges a star and a
loose path both give nine. At four edges the positive excess degrees
$\deg(v)-1$ sum to three. A single three gives a star; a two and a one
give adjacent hubs. Three ones give, after suppressing the degree-two
points, an ordinary tree on four edge nodes, a path or a star.
The respective counts are $17,15,17,19$, by \eqref{eq:local}.
The last count is $3^3-2^3$; for the path evaluate $J(K,K)$.
Every rooting of the four-edge winner has $u=9$: at a pendant
attachment the other two pendants survive, and at a leaf the remaining
tree has three edges.

For $m\ge5$ the proposed $f(m)$ exceeds $(69/64)2^m$.
In the three residues the minimum ratios $f(m)/2^m$ over this range
are $81/64,145/128,293/256$. Indeed a three-edge step in the last
two residues has difference of sign
$15\cdot9^{d-1}-6\cdot5^{d-1}$ or $3\cdot9^d-6\cdot5^d$,
respectively. Lemma~\ref{lem:hull3} thus excludes fork-free trees
from equality or improvement. Delete a fork, leaving $S$ of size
$s=m-3$ rooted at the attachment. For $m\ne7$,
\[
 T=5T(S)+4u(S)\le
 5f(s)+4\cdot9^{\lfloor s/3\rfloor}\gamma_{s\bmod3}=f(m).
\]
This is substitution of the formulas. At seven edges the four-edge
winner as remainder gives only $5\cdot19+4\cdot9=131$. Otherwise
$T\le5\cdot17+4\cdot15=145$.

In every case equality requires equality in \eqref{eq:u}. On restoring
the fork, residue zero gives the bouquet. In residue one, \eqref{eq:two-branches}
and \eqref{eq:fork} give $15\cdot9^{d-1}$ for $P_0$, and an additional
$2\cdot5^{d-1}$ for $P_1$, as required. In residue two we will also
use the identity, for any rooted input $x$,
\begin{equation}\label{eq:rootX}
 u(R(L,x))=3T(x),\qquad T(R(L,x))-u(R(L,x))=2c(x).
\end{equation}
Thus a winning $3h$-edge child at $x$ gives the total
\begin{equation}\label{eq:split}
 3\cdot9^d+2\cdot5^{d-h}c(x),\qquad 0\le h\le d-1 .
\end{equation}
For the bouquet, $c$ equals $5^h$ at the centre, zero at a pendant
attachment and $2\cdot5^{h-1}$ at a pendant leaf. For the latter,
an unwitnessed leaf needs its attachment selected and witnessed after
removing that pendant; its sibling leaf cannot be selected. The last
coordinate of $R$ on one pendant and the remaining $(h-1)$-fork
bouquet is $2\cdot5^{h-1}$. At $h=1$ the centre is the leaf of
the middle edge of the three-edge path. The three-edge star has
$c=0$ at its hub and $c=1$ at a leaf. Finally $c(I)=1$.
Hence the maximum in \eqref{eq:split} occurs exactly at a centred
bouquet or a bare point, giving the stated splits. Every split is
realized by deleting and restoring a fork on a nonempty side.
This proves Proposition~\ref{prop:tripletree}.

\section{Full triple trees: the second count}\label{sec:runner}

\begin{proposition}\label{prop:g3}
For $m\le3$ there is only one full tree value. For $m\ge4$ the
second full tree value is the proposed $g_3(m)$. The complete list is:
\begin{itemize}
\item $m=4$: the star and the loose path; $m=5$: the star;
$m=6$: $J(K,P_1)$; $m=8$: $J(P_1,P_1)$.
\item $m=3d$, $d\ge3$: take a bouquet of $d-1$ forks and put one
more fork at a leaf of one of its pendants.
\item $m=3d+1$, $d\ge2$: take $P_0$ and $d-1$ forks at its root.
\item $m=3d+2$, $d\ge3$: take
$\{v,p,y\},\{y,z,t\},\{z,q,w\}$ with pendants at $p,q$.
Split $d-1$ forks between $v,w$ in all unordered ways.
\end{itemize}
\end{proposition}

\subsection{Fork-free cases}

From $m=9$ onwards $(69/64)2^m<g_3(m)$. At $9,10,11$ compare
$552,1104,2208$ with $553,1215,2287$; thereafter the ratios to $2^m$
increase in each residue, since
$57\cdot9^{d-2}>24\cdot5^{d-2}$ and $3\cdot9^d>12\cdot5^{d-1}$
in the relevant ranges. For $5\le m\le8$ use the split of
Lemma~\ref{lem:hull3}. Here are the \emph{raw} coordinatewise
maximal vectors of rooted trees avoiding downward forks. Starting
with $I$, at size $s$ form $R$ on sizes summing to $s-1$ except
$(1,1)$, and $J$ on positive sizes summing to $s$. Delete dominated
vectors; by monotonicity these are not needed for an upper bound.
This gives the following short integer calculation:
{\small
\[
\begin{array}{c|l}
s & (a,u,b)\\ \hline
1 &(2,1,1)\\
2 &(4,1,1),\ (3,3,2)\\
3 &(8,1,1),\ (6,5,3),\ (5,5,4)\\
4 &(16,1,1),\ (12,5,5),\ (11,15,6),\ (9,9,8),\ (7,15,8)\\
5 &(32,1,1),\ (26,17,11),\ (22,25,9),\ (22,15,15),\\
  & (19,27,12),\ (17,17,16),\ (11,27,16)\\
6 &(64,1,1),\ (52,17,17),\ (47,51,22),\ (44,25,25),\ (43,37,26),\\
  &(38,27,27),\ (33,45,36),\ (27,51,24),\ (21,45,38),\ (19,51,32)
\end{array}
\]
}
The maxima of $a+b$ after joining at smaller group size
$i=2,\ldots,\lfloor m/2\rfloor$ are
\[
 5:33;\qquad 6:69,65;\qquad 7:129,129;\qquad 8:265,257,265 .
\]
At five only the two stars joined at their hubs give 33: the first
coordinate must be maximal on both sides, which at sizes two and
three forces joins of pendants. At six the unique maximizing pair
is $K,P_1$; at eight it is $K,(47,51,22)$ or $P_1,P_1$. In these
pairs both members have positive $a,b,c$, so $a+b$ at a join is
strictly increasing in each coordinate of either input when the
other is fixed to its listed vector. Thus replacing a dominated input
cannot hide equality: first fix the dominating partner, then the
other. The only frontier origins of $P_1$ and $(47,51,22)$ are
$R(L,K)$ and $R(L,P_1)$. The child's $u$ appears with positive
coefficient in the first coordinate, its $a$ in the third and its
$b$ in the second, so no discarded input gives those same vectors.
The two eight-edge descriptions agree: on moving the root from
the $K$ side across the edge of $R(L,P_1)$ to the root of its $P_1$
child, the opposite side is $R(L,K)$.

\subsection{Multiples of three}

For a rooted tree of size $3q$, $q\ge1$, other than a bouquet at its centre,
\begin{equation}\label{eq:u0gap}
 u\le(19/27)9^q .
\end{equation}
In \eqref{eq:res}, nonzero branch residues summing to zero modulo
three can be grouped into opposite pairs and equal triples. The
respective normalized factors are at most $5/9,125/729,1/3$.
A nonfork zero branch either gives $5/9$ or has a child of size
$3a+1\ge4$ in case $11$. The latter retains at most $19/27$ of
the bound, since $f(3a+1)/(3\cdot9^a)$ for $a\ge1$ is largest
at $a=1$. Equality in \eqref{eq:u0gap} requires one branch $R(L,x)$
on a four-edge winner $x$ and otherwise forks.

Delete a fork as before. At six edges the three-edge remainder has
$T=9$ and $u=9$ or $u\le5$, giving $81$ or at most $65$.
Now let $m=3d\ge9$. A winning remainder $S$ is a bouquet of $d-1$
forks. Its centre gives a winner. Off centre, $u$ is largest at a
pendant leaf and equals $3\cdot9^{d-2}+2\cdot5^{d-2}$: deleting
its edge leaves a one-sided split winner, whereas deleting both
edges through a pendant attachment leaves one pendant and $d-2$
forks. Thus $5T(S)+4u(S)$ reaches the proposed second count
precisely at a pendant leaf.

If $S$ is not optimal and $d\ge4$, induction gives
\[
 5g_3(m-3)+4(19/27)9^{d-1}=g_3(m).
\]
At $d=3$, $T(S)\le69$ and $u(S)<57$ implies $u(S)\le51$:
the exceptional branch of child sizes one and four then has a
four-edge child of count at most 17; other nonunit cases give at
most 45. This gives at most $549<553$. Hence in every remaining
candidate we need equality in \eqref{eq:u0gap}. Restoring the fork
gives $d-2$ forks and $R(L,x)$ on the four-edge winner.
There $c(x)$ is zero at an attachment and four at a pendant leaf:
the latter needs the attachment witnessed in the remaining fork,
whose last coordinate is four. By \eqref{eq:rootX} the required
value occurs just at that leaf. This is the same type already
found: viewed from the main centre, the changed fork has one
ordinary pendant on one side, and on the other a pendant whose
leaf carries the extra fork. That pendant together with the extra
fork is exactly the four-edge winner entered at a leaf.

\subsection{One modulo three}

At seven edges the four-edge winner as remainder gives $131$.
Otherwise $u=15$ forces $P_0$ or $P_1$, giving $135$ or $145$.
If this fails then $u\le9$ by \eqref{eq:res} at size four,
giving at most $131$. At $m=3d+1\ge10$ the same branches, together
with ordinary forks, are forced when $u(S)=15\cdot9^{d-2}$.
Otherwise
\[
 u(S)\le (37/45)15\cdot9^{d-2}.
\]
Indeed a $12$ branch not of child sizes one and two retains at most
$\max(19/27,37/45)$ of its bound, by $f(4),f(5)$ and the subsequent
decrease in normalized values. A $00$ branch gives at most one in
normalized units. Multiple nonzero residues giving total residue one
also give at most one: remove opposite pairs and equal triples as
above, leaving either two twos or a one with a penalty. For a
suboptimal zero factor use \eqref{eq:u0gap}. The loss in $4u$ is
at least $4(8/45)15\cdot9^{d-2}>2\cdot5^{d-1}$ for $d\ge3$.
Even a winning $S$ cannot then reach $g_3(m)$.

\subsection{Two modulo three}

At five edges a deleted fork leaves two edges with $u=1$ or 3,
giving 29 or 37. Suppose $d\ge2$. If $u(S)=3\cdot9^{d-1}$, use
\eqref{eq:split}. After the optimal case, the next ratio $c(x)/5^h$
is $2/5$, exactly at a pendant leaf of a bouquet of $h\ge1$ forks.
This gives $3\cdot9^d+4\cdot5^{d-1}$. The pendant containing the
entry leaf becomes the middle edge of the stated path, with
$d-h,h-1$ ordinary forks at the two ends. All unordered splits occur.

If $S$ wins but $u(S)$ misses its maximum, set $e=d-1\ge1$.
At either of the two ends of a split winner $u$ is maximal, by
deleting the incident rows. At the special pendant attachment
$u=9^e$; at a leaf other than an end, $u\le f(3e+1)$; at a fork
attachment $u\le3 f(3(e-1)+2)$. Thus $u\le(19/9)9^e$, and the
loss $4(3-19/9)9^e$ exceeds $6\cdot5^e$ for $e\ge1$.

At eight edges a nonwinning $S$ has $T(S)\le33$. If $u(S)$ misses
27 it is at most 25 by \eqref{eq:res}. Equality in
$5\cdot33+4\cdot25=265$ would require a five-edge star, whose $u$
is 1 or 17. The case $u=27$ gives $293$ or at most $263$ as above.
At eleven edges a nonwinning $S$ missing the $u$ bound has $u\le225$.
Indeed a $22$ branch or two residue-one factors give at most $25/9$
in normalized units. A $01$ branch missing equality loses through
a larger residue-one child (factor $19/27$) or a nonoptimal
multiple-of-three child (factor at most $69/81$ at size six);
a nonfork zero factor uses \eqref{eq:u0gap}. This gives
$5\cdot265+4\cdot225=2225<2287$. Finally for $d\ge4$ the recurrence
$g_3(m)=5g_3(m-3)+4\cdot3\cdot9^{d-1}$ makes a missed $u$ bound
strict in the nonwinning case. This proves Proposition~\ref{prop:g3}.

\section{Above the threshold in higher ranks}\label{sec:high}

Let $r=k+1\ge4$, $m\ge3$, $Q=(k-1)k^{m-1}$. Write $S_m$ for the
full common-centre star, $S_m^-$ for that star with one leaf removed,
and $D(a,b)$ for a full edge with $a,b$ pendants at two different
points, $1\le a\le b$, $a+b=m-1$.

\begin{theorem}[Threshold]\label{th:threshold}
The complete list with $T\ge Q$ starts with
\[
\begin{array}{ll}
 S_m & k^m+1\\
 D(a,b)& Q+k^a+k^b+1\\
 S_m^-& Q+1.
\end{array}
\]
For $k\ge4$ the only addition is a loose four-edge path at $k=m=4$,
also with $Q+1$. At $k=3$ the following are all additions:
\begin{enumerate}
\item For $m\ge4$, two edges meeting at $v$, with one pendant on the
first and $m-3$ pendants on the second, each group at a single point
other than $v$: $Q+10$.
\item At $m=4,5$, one central edge with $m-1$ pendants at distinct
points: $Q+10,Q+13$, respectively.
\item At $m=5$, the two meeting edges of item 1 with the two pendants
on the second at distinct points: $Q+7$. Also a loose five-edge
path and a loose four-edge path with one extra pendant at its middle
intersection: $Q+1$ each.
\item At $m=3$, a loose three-edge path shortened by one leaf on an
end edge: $Q$.
\end{enumerate}
In particular all but $S_m^-$ and item 4 are full trees.
\end{theorem}

The star counts follow by separating the centre. For a double star
select both centres, just one, or neither, contributing respectively
$1$, $k^a+k^b$ and $Q$. The excess $k^a+k^b+1$ decreases strictly
with $a$ in the specified range. All additions lie below every double
star of the same size: at $k=3$ the smallest double-star excess is
$7,13,19$ at $m=3,4,5$ respectively, and at least 37 thereafter.
Hence this list gives the first two counts of \eqref{eq:high}.
We prove the full-tree assertion here. The cycle and short-edge
steps are completed in Section~\ref{sec:mix}.

\subsection{Full trees with \texorpdfstring{$k\ge4$}{k at least 4}}

Use normalization by $k^s$, with no penalty. From the proof of
Lemma~\ref{lem:treequant}, for nonempty rooted trees,
\[
 A,U\le1,\quad A+U\le q=1+1/k,\qquad
 A\le\lambda=1-1/k+1/k^2\quad\text{if deep}.
\]
Indeed a deep root has at least one outward edge with nonempty child,
so $F\le k-1+1/k$ for its list. At $k=4$ we also have
\begin{equation}\label{eq:sum4}
 A+U\le9/8\quad(s\ge2).
\end{equation}
For a shallow tree use $1+4^{-s}$. Otherwise take a branch with
$t\ge1$ nonempty children. For $t=1,2,3$,
$F+E\le3-t+2q^t\le9/2$. If $t=4$ and all children have size one,
retain $-P=-1$ in \eqref{eq:estimate}, giving $2q^4-1<9/2$.
Otherwise induction on a larger child gives $2(9/8)q^3<9/2$.
Divide by four and use the coordinatewise bounds on all other branches.

A nonstar has a branching edge. Root at such an edge with $t\ge2$
nonleaf points, so $T/k^{m-1}=F$ on a list of length $k+1$.
If $3\le t\le k$, \eqref{eq:estimate} gives
$F\le k-t+q^t\le k-3+q^3<k-1$.
At $t=k+1$ and $k\ge5$ we have $F\le q^{k+1}<15/4<k-1$.
At $k=4,t=5$ use $q^5-1$ if all sizes are one, and
$(9/8)q^4$ otherwise. Both are below three.

Suppose $t=2$. Two shallow components give a double star. If the
first is deep, \eqref{eq:estimate} gives
\begin{equation}\label{eq:double}
 F\le(k-2)A_1 A_2+(A_1+U_1)(A_2+U_2).
\end{equation}
For $k\ge5$ this is at most $(k-2)\lambda+q^2
=k-2+5/k-1/k^2<k-1$.
At $k=4$ if both sizes are at least two the bound is
$2(13/16)+(9/8)^2<3$. Thus take the second size one.
If the first size is two, depth forces a chain, the four-edge
loose path. Its two nonbare vectors are $(13,5,4)/16$ and
$(4,1,1)/4$. Substitution gives $F=193/64$ and $T=193$.

For first size at least three, take an outward edge there with
$t'\ge1$ nonempty children. If $t'\ge2$, its $F$ is bounded by
$\max(1+q^2,q^3,q^4)=41/16$; if $t'=1$ and that child has size
at least two, use $2+9/8=25/8$. Either way $A_1\le25/32$, so
\eqref{eq:double} gives at most $2(25/32)+(9/8)(5/4)=95/32<3$.
If $t'=1$ with a size-one child, the first root must have another
branch. Their $U$ factors are at most $q/4$ and $q^4/4$, so
$F\le2(13/16)+(13/16+q^5/16)q<3$.

\subsection{Full trees with \texorpdfstring{$k=3$}{k equal to 3}}

Use the unpenalized vectors $I,X,Y,Z,Z',N,W$ of
Lemma~\ref{lem:hull4} and its proof. At a branching edge with at
least two deep components we need $F\ge2$. Here is the maximum
over the bounding inputs according to the number of bare entries
among the other two:
\[
\begin{array}{c|ccc}
 &2&1&0\\ \hline
 \text{two deep}&163/81&442/243&1285/729\\
 \text{one of these of size at least three}&89/45&2168/1215&6299/3645 .
\end{array}
\]
To reproduce the first row take each deep entry from $\{Z,N,W\}$,
and each other nonbare entry from $\{X,Z,N,W\}$; maximize
\eqref{eq:local}. For the second row replace $Z$ by $Z'$ for
the first deep entry only. For example with two bare entries
$F=2A_1A_2+U_1A_2+U_2A_1+B_1B_2$. Thus only two bare entries
and two size-two deep components qualify, giving the five-edge path.

Otherwise any two branching edges meet. If two were disjoint, an
intermediate edge of their incidence path would have two deep
components: toward each of the two branching edges there is a
further nonleaf point, then an edge missing the point at the
intermediate edge. Pairwise meeting edges in an incidence tree
share a point, since a third meeting two elsewhere would give
a cycle. All other edges are pendants. With no branching edge we
get a star. With just one, it supports $t=2,3,4$ positive shallow
components of sizes $a_i$. Then $F=3-t+\prod_i(1+3^{-a_i})$.
For $t=2$ this gives a double star. For $t=3,4$ increasing even
one size from one to two gives at most $(4/3)^2(10/9)$ or
$-1+(4/3)^3(10/9)$, both below two. All sizes one give item 2.

Now let $b\ge2$ branching edges share $v$, with $l\ge0$ ordinary
pendants there. Other nonempty components along each such edge
are shallow; according as there are $1,2,3$ of them the branch
at $v$ is bounded, by taking all their sizes one, by
\[
 Z=(7,4,3)/9,\qquad L'=(16,16,9)/27,\qquad H'=(37,64,27)/81 .
\]
For $b\ge3$ bound $T/3^m$ by the product of the first three
$A$ coordinates plus the product of the first three $U$ coordinates.
Each generator has $A^3+U^3<2/3$, so the arithmetic-geometric
mean inequality in each product suffices.

For $b=2,l=0$ the values of $A+B$ after joining the pairs
$ZZ,ZL',ZH',L'L',L'H',H'H'$ are
\[
 64/81,\quad169/243,\quad478/729,\quad463/729,\quad1357/2187,
 \quad4096/6561 .
\]
Only the first two can reach $2/3$. For $ZL'$ increasing one
shallow size gives at most $\max(427,457)/729$ by replacing one
$X$ by $Y$. For $ZZ$ with actual shallow sizes $i,j$ put
$x=3^{-i},y=3^{-j}$. The exact normalized count is
$(5+3(x+y)+xy)/9$, reaching $2/3$ precisely when
$\min(i,j)=1$, then giving $Q+10$ in raw units.

If $l>0$ the normalized count is
$A_1A_2+3^{-l}U_1U_2$ since a pendant witnesses the selected root.
The maximum over pairs other than $ZZ$ at $l=1$ is $400/729$.
For $ZZ$ increasing $l$ to two or one shallow size to two gives
at most $457/729$ or $439/729$, respectively. Thus only $ZZ$
with all three sizes one occurs, giving 163. This completes the
full-tree list.

\section{Cycles at ranks at least five}\label{sec:cychi}

We prove \eqref{eq:high} for $h$ at $k\ge4$, $m\ge3$. The unique
maximizer is a full star in which two edges share one additional
point. Choosing the centre alone or avoiding it gives
$1+((k-1)^2+1)k^{m-2}$. By Lemma~\ref{lem:split} first consider a
full unicyclic system.

\subsection{The relaxed cycle sum}

Let the unique cycle comprise $g\ge2$ edge nodes alternating with
$g$ point nodes, called hubs. Removing its links leaves one tree
at each cycle node. Use the normalized vectors of
Section~\ref{sec:high} in the attached trees. For each cycle edge
take the list at the $d=k-1$ points off the cycle, its \emph{side
points}, and compute $(F,E,P)$ by \eqref{eq:local}. If neither hub
on the edge is chosen the list contributes $F$; otherwise it
contributes $E$. Temporarily ignore the need to witness chosen hubs.
With $D_i=\operatorname{diag}(A_i,U_i)$ for each hub and
$M_i=\left(\begin{smallmatrix} F_i&E_i\\E_i&E_i\end{smallmatrix}\right)$
for the following edge, summing over cyclic binary choices gives
\begin{equation}\label{eq:relax}
 \frac{T}{k^{m-g}}\le \tr(D_1M_1\cdots D_gM_g)
 \le\prod_i\|D_iM_i\|_F .
\end{equation}
The power counts the off-cycle edges. The last inequality uses
Cauchy--Schwarz on the first factor and the transpose of the remaining
product, and submultiplicativity of the Frobenius norm.

\subsection{List bounds}

Let $t$ denote the number of nonempty side components. We claim
\begin{equation}\label{eq:scalar}
\begin{split}
 F^2+3E^2&\le R_k,\qquad R_4=25/2,\quad R_k=d^2+3\quad(k\ge5),\\
 dF+2E&<d^2+1,\quad F^2+2E^2<d^2+1\qquad(t\ge1).
\end{split}
\end{equation}
For $k\ge5$, \eqref{eq:estimate} gives the majorant
$(d-t-1+q^t,q^t)$ up to $t=d-1$, and $(q^d,q^d)$ at $d$,
where $q=1+1/k$. Substitution in each expression is convex on
$[0,d-1]$ since the nonnegative coordinates are convex and the
outer functions increasing and convex there. For the first line
start at $(d,1)$; for the second start at $(L,q)$,
$L=d-1+1/k$. Then $dL+2q=d^2-d+3+1/k<d^2+1$ and
$L^2+2q^2\le dL+2q$ since $L(d-L)\ge3(4/5)>2q(q-1)$.
The far endpoint is dominated by the majorant at $d$, where
\[
 4q^{2d}\le d^2+3,\qquad (d+2)q^d<d^2+1,\qquad
 3q^{2d}<d^2+1.
\]
Substitute $(6/5)^4,(7/6)^5$ for $q^d$ at $k=5,6$ and use
$q^d<3$ for $d\ge6$.

For $k=4$, the five majorants, with $w_0=225/128$, are
\[
\begin{array}{c|ccccc}
 t&0&1&2&3\text{ (all sizes one)}&3\text{ (some larger)}\\ \hline
 (F,E)&(3,1)&(9/4,5/4)&(25/16,25/16)&(61/64,125/64)&(w_0,w_0).
\end{array}
\]
Retain $-P=-1$ in the fourth column and use $(9/8)q^2$ from
\eqref{eq:sum4} in the last. Substitution proves \eqref{eq:scalar}.

\subsection{Long and short cycles}

For $k\ge5$ we have $R_k<k^2$ and $R_k^3<k^2(d^2+1)^2$:
the latter difference is
$2d^2(d^2(d-3)+2d-12)+2d-26>0$ for $d\ge4$.
As $D_i$ does not increase the norm, \eqref{eq:relax} is therefore
strictly below $(d^2+1)k^{g-2}$ for $g\ge3$.
At $k=4$, $R_4<16$ and $R_4^2<160$ suffice from $g=4$.

Let $k=4,g=3$. If a hub carries any attached edges,
\[
 \|D_iM_i\|_F^2=A_i^2(F_i^2+E_i^2)+2U_i^2E_i^2\le81/8
\]
by testing $(A_i,U_i)=(1,1/4),(1/4,1)$ on the five columns
(monotonicity, convexity and $A_i+U_i\le5/4$).
The trace is at most $(25/2)\sqrt{81/8}<40$.
Otherwise the three hubs cannot all be selected, for none would
be witnessed. Dropping just this term leaves at most
\[
 F_1F_2F_3+\sum_{\rm cyc} F_1 E_2 E_3+3E_1E_2E_3 .
\]
Each column is dominated by a convex combination of
$X=(3,1),Y=(w_0,w_0),Z=(1,2)$; for the second take $(X+Y)/2$.
By multilinearity it suffices to take the ten unordered triples
in lexicographic order $X,Y,Z$. The values are
\[
 39,\ 19w_0,\ 28,\ 11w_0^2,\ 18w_0,\ 31,\
 7w_0^3,\ 12w_0^2,\ 21w_0,\ 37,
\]
all at most $39<40$.

Finally let $g=2$ with hubs $x,y$. Choosing both makes both
cycle edges unavailable as witnesses, so the upper bound becomes
\[
 A_xA_y F_1F_2+(U_xA_y+A_xU_y+B_xB_y)E_1E_2.
\]
The last coefficient is at most two: with neither hub carrying
attachments it is two, with one it is at most $q$, and with both
at most $q^2-A_xA_y$. If either list has $t>0$, then
$F_1F_2+2E_1E_2<d^2+1$ by \eqref{eq:scalar}, using Cauchy--Schwarz
when both do. For two trivial lists at least one hub has attachments,
since $m\ge3$. With both, the bound is at most
$(d^2-1)A_xA_y+q^2<d^2+1$. With only one, if its tree is deep,
the bound is at most $d^2\lambda+q<d^2+1$ since $(k-1)^3>k$.
The remaining case is the stated star with one extra intersection.

\secname{Strictness in the last step}
Every edge of this maximizer has at least two leaves. In a last
padding or split step take one leaf per edge, including the new leaf
$x$ and avoiding the retained point $z$ in case of splitting.
This is a new solution for padding. On identifying $x$ with $z$,
the chosen leaf in another edge through $z$ loses its only witness.
Thus this transversal is not in the image of the split injection.
This proves uniqueness on the entire cyclic class.

\section{Cycles at ranks three and four}\label{sec:cyclow}

Keep the terminology of hubs and side points from
Section~\ref{sec:cychi}. A loose triangle has three cycle edges,
each pair meeting in a different point, with all other points private.
Write $(i,j)$ for two edges meeting in two points with pendants on
$i,j$ of their respective side points. We count an attachment at a
hub separately. A fork \emph{off the cycle} has all its edges outside
the cycle and may be based at a cycle point. In fact every fork
is off the cycle: its pendants cannot be cycle rows, and the
central row connects to the rest only at the centre.

\begin{lemma}[Short list]\label{lem:short}
In a full unicyclic system the following lists are exhaustive.
\begin{enumerate}
\item For triples, in the absence of a fork off the cycle,
$T/2^m>29/32$ occurs only for $(1,1)$ and for the loose triangle
with pendants at one, two or all three side points. Their counts
are respectively $17,15,31,61$.
\item At rank four, $T/3^m\ge5/9$ occurs only for the following:
\begin{itemize}
\item $(0,0),(1,0),(2,0),(1,1),(2,1),(2,2)$, with counts
$6,16,46,46,142,463$;
\item a pair meeting in two points with one or more pendants at
a single common point, of count $1+5\cdot3^{m-2}$;
\item the loose triangle, with zero or one side pendant, of
count $17$ or $46$.
\end{itemize}
\end{enumerate}
\end{lemma}

Appendix~\ref{app:cycle} gives the finite proof. In particular the
relaxation \eqref{eq:relax} is not assumed sharp here. For rank four
this proves all the unicyclic maxima after direct comparison: at
$m=3$ the loose triangle; at four, $(2,0),(1,1)$, the common-point
example and the triangle with one side pendant; at five and six,
$(2,1)$ and $(2,2)$ respectively; thereafter just the common-point
example. We return to possible preimages under completion below.

\subsection{The triple maximizers}

Write $\mathcal B$ for $(1,1)$, and $\mathcal D,\mathcal E$ for
the loose triangles carrying respectively two and three side pendants.
In $\mathcal D$ let $v$ be the common point of the two cycle edges
with side pendants, and $t$ the leaf on the opposite edge
(see Figure~\ref{fig:cycle}).

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}\small
\begin{picture}(387,92)
 \color{quiet}\linethickness{.53pt}
 \seg{45}{50}{62}{68}\seg{62}{68}{79}{50}
 \seg{45}{50}{62}{32}\seg{62}{32}{79}{50}
 \seg{45}{50}{17}{50}\seg{79}{50}{107}{50}
 \seg{17}{50}{8}{60}\seg{17}{50}{8}{40}
 \seg{107}{50}{116}{60}\seg{107}{50}{116}{40}
 \edgept{45}{50}\edgept{79}{50}\edgept{17}{50}\edgept{107}{50}
 \dotpt{62}{68}\dotpt{62}{32}\dotpt{31}{50}\dotpt{93}{50}
 \dotpt{8}{60}\dotpt{8}{40}\dotpt{116}{60}\dotpt{116}{40}
 \multiput(194,50)(131,0){2}{
  \seg{0}{21}{-18}{11}\seg{-18}{11}{-18}{-10}
  \seg{-18}{-10}{0}{-20}\seg{0}{-20}{18}{-10}
  \seg{18}{-10}{18}{11}\seg{18}{11}{0}{21}
  \seg{-18}{11}{-46}{21}\seg{18}{11}{46}{21}
  \seg{-46}{21}{-48}{34}\seg{-46}{21}{-59}{16}
  \seg{46}{21}{48}{34}\seg{46}{21}{59}{16}
  \seg{0}{-20}{0}{-30}
  \edgept{-18}{11}\edgept{18}{11}\edgept{0}{-20}
  \edgept{-46}{21}\edgept{46}{21}
  \dotpt{-18}{-10}\dotpt{18}{-10}\dotpt{0}{21}
  \dotpt{-32}{16}\dotpt{32}{16}\dotpt{0}{-30}
  \dotpt{-48}{34}\dotpt{-59}{16}\dotpt{48}{34}\dotpt{59}{16}}
 \seg{325}{20}{325}{12}\seg{325}{12}{314}{6}\seg{325}{12}{336}{6}
 \edgept{325}{12}\dotpt{314}{6}\dotpt{336}{6}
 \markpt{194}{71}\ptxt{194}{83}{$v$}\ptxt{203}{20}{$t$}
 \ptxt{62}{14}{$\mathcal B$}\ptxt{194}{6}{$\mathcal D$}
 \ptxt{363}{14}{$\mathcal E$}
\end{picture}
\caption{Three unicyclic triple systems in incidence notation.
The point $v$ receives forks in residue two, whereas $t$ is used
to join a branch to $\mathcal D$ in residue one.}
\label{fig:cycle}
\end{figure}

Here is the full unicyclic equality list for $h_3$.
\begin{itemize}
\item At $m=2$ take $(0,0)$; at three take $(1,0)$ or the loose
triangle.
\item At $m=3d+2$, $d\ge1$, use $\mathcal D$ with $d-1$ forks at $v$.
\item At $m=3d$, $d=2,3$, use $\mathcal E$ with $d-2$ forks at a hub.
For $d\ge4$ take $d-2$ forks and $R(L,\mathcal B)$ at a common root,
entering $\mathcal B$ at a hub or a pendant leaf. These cases differ
in the degrees of the cycle points.
\item At $m=3d+1$, $1\le d\le3$, distribute $d-1$ forks between the
hubs of $\mathcal B$ in any unordered split. For $d\ge4$ take $d-2$
forks and $R(L,\mathcal D)$ at a common root, entering $\mathcal D$
at $t$.
\end{itemize}

At sizes two and three direct counting suffices: adding the third
edge at a hub of $(0,0)$ gives just five. From four on, the proposed
maxima strictly exceed $(29/32)2^m$. Check through $m=13$ (at ten
the difference is one); on the eventual formulas three-edge steps
increase the ratios to $2^m$, since
\[
 51\cdot9^{d-2}>6\cdot5^{d-2},\quad
 93\cdot9^{d-2}>48\cdot5^{d-2},\quad
 3\cdot9^d>12\cdot5^{d-1}
\]
in the ranges needed. Lemma~\ref{lem:short} thus handles the case
without a fork, including size four with nonwinners at most 15.
Otherwise deleting one fork leaves a rooted full unicyclic system $S$
with $m-3$ edges and we must bound $5T(S)+4u(S)$. At five edges
this is at most 27 since $u(S)\le T(S)\le3$. Thus $\mathcal D$
wins and all other counts at five are at most 29.

\subsection{A rooted bound with a gap}

Inductively assume the list and maxima for all smaller sizes, with
$m\ge6$. For $s=3q+j<m$ the following are upper bounds on
$u(S)/9^q$ for unicyclic $S$ of size $s$:
\begin{equation}\label{eq:cycu}
\begin{array}{c|ccc}
 j&0&1&2\\ \hline
 \text{upper}&17/27&31/27&3\\
 \text{if upper missed}&5/9&263/243&\text{--}
\end{array}
\end{equation}
Equality in the first two columns requires one branch $R(L,\mathcal B)$
or $R(L,\mathcal D)$, respectively, with arbitrary entry point, and
otherwise only forks. If that size does not fit the second line applies.

To prove this, separate from the root all ordinary branches away
from the cycle. Their union at the root is an ordinary rooted tree.
For the remaining part use $u=T$ on the rows missing the root.
Normalize each factor by $9$ to the quotient of its size by three,
charging $1/9$ for each carry, including the removed rows.

At a hub, removing the two incident cycle rows leaves three ordinary
trees, possibly bare: one at each side point and one on the remaining
path (at the other hub for a two-row cycle). In order of sorted
residues $000,001,002,011,012,022,111,112,122,222$ the bounds from
$1,3,5$ in Section~\ref{sec:triplemax}, charging two removed rows,
are
\[
 1,\quad1/3,\quad5/9,\quad1,\quad5/3,\quad25/81,\quad3,\quad
 5/9,\quad25/27,\quad125/81.
\]
These are at most $(5/9,1,3)$ by total residue. At a side point,
removing the cycle row leaves just one tree in this part, with the
same three bounds after charging one row.

Otherwise the first edge towards the cycle has an ordinary child
and a cyclic child. The latter has normalized total at most
$(7/9,17/9,31/9)$ by induction. In residue one only $\mathcal B$
can exceed $15/9$, by the four-edge check and the bound $121/81$
thereafter. In residue two only $\mathcal D$ can exceed $263/81$,
by the five-edge check, the value three at two and the decreasing
normalized values from eight. The product bounds, with the cyclic
residue indexing rows and ordinary residue indexing columns in
order $0,1,2$, after charging the first row are
\[
 \begin{pmatrix}
 7/9&7/3&35/81\\
 17/9&17/27&85/81\\
 31/81&31/27&155/81
 \end{pmatrix}.
\]
Only the middle entry and the entry below it can beat the second
line of \eqref{eq:cycu} in their respective residues. Each needs a
single ordinary edge, since a larger child of residue one retains
at most $19/27$ of the bound. The refined cyclic bounds then give
the asserted alternatives.

The ordinary branches set aside have normalized $u$ bounded by
$(1,5/3,3)$ from \eqref{eq:u}. Multiplying these bounds with the
first line of \eqref{eq:cycu}, including the carry, gives at most
the second line in residues zero and one, and strictly less than
three in residue two, whenever the ordinary residue is nonzero.
In residue zero a nonbouquet retains at most $19/27$ by
\eqref{eq:u0gap}. This proves the table. In particular, in
$\mathcal D$ with any number of forks at $v$, only $v$ attains the
residue-two bound: in the hub case equality needs three size-one
trees ($111$); the side case would require the remaining path
to have just one edge, and the last matrix has no entry three.

\subsection{Transitions and entry points}

For clarity here are the rooted data $(u,c)$ for the three small
systems. They follow by deleting incident rows for $u$ and erasing
the point for $a$, then using $c=a+u-T$; an explicit counting rule
is given in Section~\ref{sec:preimage}.
\[
\begin{array}{c|ccc}
 &\mathcal B&\mathcal D&\mathcal E\\ \hline
 \text{hub}&(9,1)&(27,7)\text{ at }v;\ (15,2)\text{ otherwise}&(45,13)\\
 \text{side with pendant}&(5,0)&(9,0)&(17,0)\\
 \text{pendant leaf}&(7,1)&(15,4)&(31,9)\\
 t&-& (17,8)&-
\end{array}
\]
At six edges a fork gives at most $5\cdot7+4\cdot5=55$; hence
$\mathcal E$ wins. At seven edges $u(S)\le9$ by integrality in
\eqref{eq:cycu}, so $5\cdot17+4\cdot9=121$ requires a hub of
$\mathcal B$. At eight, $5\cdot31+4\cdot27=263$ requires $v$ in
$\mathcal D$. At every subsequent step in residue two the same
recurrence with $u(S)=3\cdot9^{d-1}$ gives the claimed result and
forces this same root of the preceding winner.

In residues zero and one, if $u$ reaches the upper line of
\eqref{eq:cycu}, the result after restoring the fork consists of
$d-2$ forks and $R(L,Y)$ with $Y=\mathcal B,\mathcal D$ respectively.
By \eqref{eq:rootX} and the rooted data, the best counts in this
case are precisely
\[
 51\cdot9^{d-2}+2\cdot5^{d-2},\qquad
 93\cdot9^{d-2}+16\cdot5^{d-2},
\]
with exactly the indicated entry points. At nine and ten edges
these give only 469 and 917.

At nine the second line $u\le45$ gives $5\cdot61+4\cdot45=485$
only at a hub of $\mathcal E$. At ten that line gives $u\le87$.
A nonwinner of size seven has $T\le116$: without a fork use
$(29/32)2^7$; otherwise use $5\cdot15+4\cdot9$ or $5\cdot17+4\cdot7$
from the four-edge cases. This gives at most $5\cdot116+4\cdot87=928$.
In the seven-edge winner $u=81$ at either hub. At a leaf it is
at most $h_3(6)=61$, at a side point at most $f(5)=37$, and at a
fork attachment other than the hub it is $3\cdot17=51$ by deletion.
Thus $5\cdot121+4\cdot81=929$ selects exactly the two splits.

At twelve and thirteen the second line yields at most
$5\cdot485+4\cdot405=4045$ and $5\cdot929+4\cdot789=7801$,
below $4181$ and $7933$. Subsequently $5h_3(m-3)+4u$ at the upper
line gives the proposed formula in each residue, so a missed
upper bound is strict. This finishes the unicyclic induction.

\subsection{Equality before completion}\label{sec:preimage}

There are exactly two additions to the unicyclic lists:
\begin{itemize}
\item For triples at $m=3$, two triples meet twice and the third
consists of their two private points and one new point.
\item At rank four and $m=4$, two full edges meet in three points,
with one pendant at each of their two private points.
\end{itemize}

Here are details for checking the finite cases. Invert one operation:
for every leaf $x$ on $e$ either delete $x$ or replace it in $e$
by each point outside $e$, skipping duplicate rows. Count ordered
trials, not isomorphism classes. To compute $T$ let $N$ be the
nonleaves and $l_e=|e\setminus N|$. Sum over $S\subseteq N$; discard
$S$ if some $x\in S$ has no row meeting $S$ in $\{x\}$. Add
\begin{equation}\label{eq:leafcount}
 \prod_{e:\ e\cap S=\varnothing} l_e
\end{equation}
for each remaining $S$, since exactly one leaf is then needed on each
missed row and no other leaf can have a witness. This also gives a
short evaluation of the rooted data above. The following are the
entire finite checks; $+$ denotes the additional type in that rank
and $\triangle_1$ the loose triangle with one side pendant.
\[
\begin{array}{c|ccc|rrrrrr}
 r&3&3&3&4&4&4&4&4&4\\
 \text{input}&\triangle&(1,0)&+&(2,0)&(1,1)&\triangle_1&(2,1)&(2,2)&+\\ \hline
 \text{trials}&12&11&3&72&72&72&120&180&48\\
 \max T&7&7&5&40&46&40&127&342&34\\
 \text{ties}&6&4&0&0&2&0&0&0&0
\end{array}
\]
In the triple triangle the ties identify two leaves; in $(1,0)$
they identify the unused side point with a pendant leaf. In rank
four identify the remaining leaf on each core row of $(1,1)$ with
the other. These are exactly the additions described above, and
neither has a further equality preimage. The other rank-four cases
have at least two leaves per row, so the strictness argument of
Section~\ref{sec:cychi} applies.

For the remaining triples ($m\ge4$), a last padding is strict: choose
the new leaf and all points outside its row, then minimize. Every
other distinct full row meets the outside, so the new leaf is forced.
For a split with new leaf $x$ on row $D_0$ and retained point $z$
outside it, it suffices to find a minimal transversal whose projection
is not minimal. When $D_0$ has a second leaf $y$, take $y,z$ and
all points outside $D_0\cup G$, for a row $G$ through $z$, and minimize.
The two chosen points are forced by their rows. With linear
intersections every other triple has a point outside the union.
Then $y$ loses its only witness on identification.

If two rows meet twice they are the unique such pair, and in these
types each has a side point with further incidences. Take $G$ off
the cycle if possible. Otherwise $z$ is a bare hub; use whichever
cycle row meets $D_0$ if one does. The other still has its side point
outside the union. This proves the same claim. The construction also
works in reverse if $z$ lies on a pendant with a leaf different from
$z$: select that leaf and $x$, using the two rows for the prescription
when all other rows meet their exterior.

It remains to consider single leaves on their rows.
In $\mathcal D$ with forks at $v$, all points outside the row of
$t$ other than $v$ lie on pendants, so the reverse construction
works there. For $x=t,z=v$, select $v$, one other hub and one leaf
per pendant. The other hub loses its only witness on merging,
while $v$ originally has a witness on the other incident cycle row.
In $R(L,\mathcal B)$ entered at a pendant leaf $j$, its old pendant
now has just one leaf $x$. All points outside its row except the
two hubs and the common fork root lie on pendants, so the reverse
construction applies (both prescribing rows are off the cycle).
For any of the three exceptional $z$, select the common root, $j$,
one hub (use $z$ if a hub) and one leaf on every remaining pendant.
A fork witnesses the root and the cycle witnesses the hub. Only the
modified pendant witnesses $j$, and identification destroys this
witness. These are all the single leaves: in $R(L,\mathcal D)$ the
leaf $t$ has been used up. This proves all cyclic equality claims.

\section{Passing to arbitrary systems}\label{sec:mix}

We finish Theorems~\ref{th:exact} and~\ref{th:threshold}. Suppose
$m\ge3$. All cyclic bounds have now been proved for arbitrary
systems. In triples $h<M$, and $h\le g$ with equality precisely at
$m=3,4$ and $m=3d+2$ for $d\ge3$. This follows from the small
table and subtraction in \eqref{eq:triple}. At higher ranks $h<Q$:
check the four exceptions in \eqref{eq:high} and otherwise use
$Q-h=(k-2)k^{m-2}-1>0$. It remains to treat short edges on incidence
trees. Pad to a full tree. The last padding is strict, by the new-leaf
argument in Section~\ref{sec:preimage}.

\subsection{Short triples}

To reach the second count, the completed tree must win. In a star
with $l_i$ leaves on edge $i$ the count is $1+\prod_i l_i$, even
when one edge is a singleton. Thus shortening a three-edge star
gives at most five. Shortening the middle or an end of a three-edge
loose path gives five or six. Shortening the four-edge winner gives
$2\cdot3^2-2^2=14$. Hence there is no additional short type here:
at $m=3$ all second types are cyclic.

For larger sizes it suffices to delete one leaf of a full winner.
A shortened fork, missing a pendant leaf, has $(a,u)=(4,6)$ instead
of $(5,9)$, still with $a=c$. Both coordinates multiply at a join.
Thus shortening a bouquet gives $6\cdot9^{d-1}<g_3(3d)$ for $d\ge2$.
In residue one ($d\ge2$), shortening a fork gives
$90\cdot9^{d-2}+8\cdot5^{d-2}$. Shortening $P_1$ gives
$(T,u)=(11,10)$ on shortening its single pendant and $(11,9)$ on
shortening its two-edge child, by \eqref{eq:local}. The combined
count is then at most $11\cdot9^{d-1}$. Both bounds are below $g$.

In residue two let the special pendant have $l$ leaves and let the
two end bouquets have coordinates $(a_i,u_i)$ with $a_i=c_i$.
The central row gives $(l+1)u_1u_2+l a_1a_2$ by \eqref{eq:local}.
For $d\ge1$, shortening the pendant gives $2\cdot9^d+5^d$, and
shortening a fork gives $2\cdot9^d+8\cdot5^{d-1}$, both below
$3\cdot9^d$. Deleting the unused end of the central row when one
bouquet is empty gives exactly $3\cdot9^d$, again below $g$.
This completes the triple claims.

\subsection{Short edges at higher ranks}

Only a tree listed in Theorem~\ref{th:threshold} can be the completed
tree. In a star the product formula allows only $S_m,S_m^-$:
a second deletion loses at least $ (k-1)k^{m-2}>1$ from $Q+1$.
In a double star the selections of one leaf per edge, including the
last new leaf, give at least $(k-1)k^{m-2}$ new transversals. This
exceeds the largest excess $k^{m-2}+k+1$ for $k\ge4$ or for
$k=3,m\ge4$. For $k=m=3$ deleting a middle leaf loses nine,
and deleting an end leaf loses seven, giving exactly $Q$ in the
latter case. A further deletion would lose at least one more
all-leaf choice. The path at $k=m=4$ loses more than its excess
of one by the same selection rule.

For the other rank-four trees it remains to check items 1--3 of
Theorem~\ref{th:threshold}. In item 1 the two branching edges have
two leaves each, so any leaf lies in at least $4\cdot3^{m-3}>10$
all-leaf selections. In item 2 a pendant leaf occurs in $4^2$
solutions for three pendants, and $4^3-3^3$ for four: the latter
requires some other attachment chosen to cover the central edge.
The single central leaf in the first case occurs in $3^3$ solutions.
These exceed the respective excesses $10,13$. For the tree of count
169 a prescribed leaf belongs to at least $1\cdot2\cdot3^2=18$
all-leaf selections; for both trees of count 163 there are at least
two. No further short examples reach $Q$. This proves both theorems.

\section{Which positions have growing multiplicity?}\label{sec:sharp}

We finally sharpen the quasipolynomial assertion in
Theorem~\ref{th:rank} for the unrestricted and acyclic classes.
In both, short rows are allowed. The position counts distinct values,
not individual systems.

\begin{theorem}[Multiplicity exceptions]\label{th:exceptions}
In each of these two classes, the number of isomorphism types at a
fixed position $j$ is eventually constant on each residue modulo
$\delta$, with exactly these exceptions:
\begin{itemize}
\item $r=2$, $m=2d+1$: $j=1,2$;
\item $r=3$, $m=3d+2$: $j=1,2,4$.
\end{itemize}
In the exceptions the multiplicity tends to infinity.
For triples with $m=3d+2$, $d\ge4$, the following is the complete
table at or above $M_0=3\cdot9^d$:
\begin{equation}\label{eq:four}
\begin{array}{c|r|cc}
 j&T-M_0&\text{acyclic types}&\text{additional cyclic types}\\ \hline
 1&2\cdot5^d&\lfloor d/2\rfloor+1&0\\
 2&4\cdot5^{d-1}&\lfloor(d-1)/2\rfloor+1&1\\
 3&2\cdot5^{d-1}&1&0\\
 4&0&\lfloor(d-1)/2\rfloor+3&2
\end{array}
\end{equation}
\end{theorem}

\subsection{Arbitrary systems at the triple threshold}

At any root remove the $t$ rows through it. There are at most $2t$
components with edges left, since each must meet a removed row away
from the root. Place these components in $t$ pairs of slots, in
\emph{any} order, using size zero and count one for a vacancy. Then
$u$ is the product of their totals. Charge one removed row to each
pair. The bounds in \eqref{eq:res} still apply by Theorem~\ref{th:exact}
on the components, without any acyclicity assumption.

In particular at size $s=3q+2$ we have
\begin{equation}\label{eq:slot}
 u=3\cdot9^q\qquad\text{or}\qquad u\le(25/9)9^q .
\end{equation}
Indeed a $22$ pair or two residue-one factors give at most $25/9$
in normalized units; opposite pairs and triples of equal nonzero
residues incur the losses in the proof of \eqref{eq:u0gap}.
Otherwise a $01$ pair is required with all other factors of residue
zero. Within it a residue-one component other than a single full
triple retains at most $\max(19/27,2/3)$ of its bound. A nonwinning
residue-zero component retains at most $69/81$ by $g_3$ (at three
the fraction is $7/9$, and from six on the fractions decrease).
A residue-zero pair other than two full single triples retains at
most $19/27$. All these fractions are less than $25/27$.
Consequently equality on the left of \eqref{eq:slot} requires pairs
of single full triples except for one full triple paired with a
winning component of size $3h$, possibly a vacancy.

Suppose a system with $m=3d+2$, $d\ge4$ and $T\ge M_0$
contains a fork. Delete it,
leaving $S$ with $q=d-1\ge3$. If $S$ is not optimal and the second
alternative of \eqref{eq:slot} applies, the restored count is at most
\[
 5(3\cdot9^q+4\cdot5^{q-1})+4(25/9)9^q<3\cdot9^{q+1},
\]
since $20\cdot5^{q-1}<(8/9)9^q$ from $q=3$.
If $S$ wins but misses the first alternative, the rooting bounds in
Section~\ref{sec:runner} give $u(S)\le(19/9)9^q$ and
$10\cdot5^q<(32/9)9^q$, again too small. Thus the original system
has $u=M_0$ at the attachment point, by multiplying by nine.

\secname{No vacant slot}
Classify any system with $u=M_0$. If all slots are occupied,
each removed row has two points besides the root, meeting two
different components, each used just once. Hence the true incidence
pairing gives forks at the root and one branch $R(L,x)$ with $x$
a winning $3h$-edge system, $1\le h\le d$. Its contribution gives
\[
 T=M_0+2\cdot5^{d-h}c(x).
\]
By the rooting data following \eqref{eq:split} there are just the
following possibilities:
\begin{enumerate}
\item A bouquet entered at its centre gives the winning splits.
Entry at a pendant leaf gives the second splits of
Proposition~\ref{prop:g3}.
\item A bouquet entered at a pendant attachment gives the analogous
split with the two contacts on the middle row \emph{equal}.
Explicitly use $\{v,p,y\},\{y,z,t\},\{y,q,w\}$ with pendants at
$p,q$ and $d-1$ forks split between $v,w$. Here $c(x)=0$.
\item At $h=1$ the three-edge star entered at a leaf gives $c(x)=1$,
and at the hub $c(x)=0$. These are one type each, with $d-1$ forks
at the outer root.
\end{enumerate}

\secname{One vacant slot}
All residual components are now $2d+1$ disjoint single triples.
There is just one slot beyond the incidences needed to meet them.
It can be absent (a short row), used by a fresh point (a one-sided
winner), or used to meet one residual triple a second time.
In the short case the exceptional row has the root and the attachment
of one pendant, giving the value $M_0$ with $d$ forks. A point
appearing only among removed rows cannot be repeated there, since
that would use at least two spare slots.

In the double meeting, all remaining branches are ordinary forks.
The part at the root $v$ not belonging to these branches is one of
the following:
\begin{enumerate}
\item Both contacts in one row: two triples sharing two points, with
$v$ a \emph{private} point of one of them. Here $T=u=3$.
\item Different rows at the same point: $\{v,p,a\},\{v,p,b\}$
with pendants at $a,b,p$. Here $T=u=27$: among the 27 pendant choices,
$9+2$ hit both rows and the others require $v$.
\item Different rows at different points: $\mathcal D$ at $v$,
with $T=31,u=27$.
\end{enumerate}
By \eqref{eq:fork} the first two give position four, the last
position two. The former differ in whether the repeated pair has
a pendant at one of its points.

Unordered splits are recovered from the degree multiset by deleting
the constant entries, leaving the two end degrees. In the equal-contact
type there is no point carrying three pendants: the contact has just
one, and a terminal row with a free end still has two nonleaves.
This separates it from the type entering the star at its hub. The
short type is distinguished by its edge sizes. These observations
give exactly the multiplicities in \eqref{eq:four}.

\secname{Removing the fork assumption}
A full tree at this threshold has a fork by Lemma~\ref{lem:hull3},
since $(3/4)(9/8)^d>69/64$ for $d\ge4$. Every type just classified
contains at least $d-1\ge3$ forks with disjoint interiors. Reversing
one padding or split can affect the interiors of at most two, those
containing the deleted or identified points. An extra incidence at
a centre alone does not damage a fork. Complete any qualifying
system to a tree by Lemma~\ref{lem:split} and induct backwards:
each predecessor still has a fork and still meets the threshold,
so it too is on the list. This proves the full table.

\subsection{Eliminating other positions}

Use the finite patterns in Theorem~\ref{th:rank}. For a pattern with
at least two large marks, freeze the small assignments in the base
$G$, leaving the large set $I$. The coefficient $A$ of
\eqref{eq:pair} is
\begin{equation}\label{eq:leading}
 A=u_G(I)/\alpha^{\lfloor |E(G)|/\delta\rfloor}.
\end{equation}
Indeed we can distribute the surplus so every large multiplicity
tends to infinity, without affecting the value. Use the zero corner
of \eqref{eq:multi}. After deleting the $t$ rows meeting $I$,
at most $(r-1)t+1-|I|$ components with edges remain. Contract these
components, keeping the marked points of $I$ separate. Restoring
a row can reduce the component count by at most $r-1$; ignoring
other isolates only weakens the claim. Thus there is at least one
vacancy in the $(r-1)t$ slots.

For triples the leading coefficient of \emph{every} fixed position
strictly exceeds the corresponding entry of
\[
 (5/9,\ 1,\ 19/9).
\]
Indeed use $R(L,x)$ with $x$ as below, and let the number of additional
forks at the root grow. By \eqref{eq:rootX} these trees give
\[
\begin{array}{c|l|c}
 s&x&A\\ \hline
 0&\text{winner at }3h+1,\ h\ge2&5/9+(2/27)(5/9)^{h-1}\\
 1&\text{winner at }3h+2,\ h\ge1&1+(2/3)(5/9)^h\\
 2&\text{second tree at }3h,\ h\ge3&19/9+(8/27)(5/9)^{h-2}
\end{array}
\]
Choose $j$ different $h$; their distinct leading coefficients yield
$j$ distinct counts at every sufficiently large size in that residue.

A pair with a vacancy has normalized bounds $(5/9,1,3)$ according
to total residue, by \eqref{eq:res}. Combining with the remaining
pairs, bounded by $(1,5/3,3)$, preserves these bounds after carries.
This excludes two large marks in residues zero and one. In residue
two, pair the vacancy with any other slot. A second vacancy or a
component of residue zero or two gives at most $5/3$ overall.
A residue-one component other than a full single triple gives at
most $19/9$ overall. So exactly one slot is vacant and all others
are single full triples. This forces $A=3$. Since $B\ge0$, every
such value is covered by \eqref{eq:four}. The third position there
has just one type. Elsewhere only patterns with one large mark
survive, each contributing a single type.

For graphs the same argument uses one slot per removed row. The
corresponding strict lower bounds on $A$ are $1/2,3/4$ in even
and odd sizes. To see this, add arms at a root with one edge to
a $(2h-1)$-edge winning tree or a $2h$-edge second tree, $h\ge3$,
respectively. Their coefficients are $1/2+2^{-h}$ and
$3/4+2^{-h}$ by Section~\ref{sec:graph}. The vacant slot has size
zero. In even total size at least two slots have even size, so
$A\le1/2$ by the same factors used in Section~\ref{sec:graph}.
In odd total size beating $3/4$ requires exactly one vacancy and
only size-one full edges elsewhere. Hence $A=1$, and $B$ is a
nonnegative integer by the one-mark formula in Section~\ref{sec:rank}.
Only $2^d+1,2^d$ are possible.

Both odd multiplicities grow. A single edge with $d$ arms split
between its ends gives $2^d+1$. A two-edge path with an extra leaf
at its middle point and $d-1$ arms split between its ends gives
$2^d$: the three-edge star and its restrictions after deleting the
rows through either or both ends all have count two. In both families
the degree multiset recovers the unordered split. This proves
Theorem~\ref{th:exceptions}, since the higher ranks were settled in
Theorem~\ref{th:rank}.

\partmark{III}{EXTREMA OF THE LIMIT SETS}
\section{The largest iterated limits of maximal-set counts}\label{sec:maxlay}

We return to all sizes together. A constant sequence of normalized
maxima need not contribute a limit point. For example, at rank three
a bouquet has normalized count one, but the largest first limit
will be strictly smaller.

\begin{theorem}\label{th:maxlay}
Let $S=\{\tau_r(H)\}$ on all connected systems of rank at most $r$.
For each integer $t\ge1$,
\begin{equation}\label{eq:mmax}
 \max D^t S =
 \begin{cases}
 (3/4)(1/\sqrt2)^{t-1},&r=2,\\
 (15/\rho_3^4)(\rho_3/3)^{t-1},&r=3,\\
 W_4(t),&r=4,\\
 ((r-2)/(r-1))^{t-1},&r\ge5 .
 \end{cases}
\end{equation}
The same maxima hold for full incidence trees. With
$f(s)=3^{-\lfloor s/3\rfloor}(2/3)^{s\bmod3}$ the exceptional sequence is
\[
 W_4(t)=
 \begin{cases}
 (2/3)^{t-1},&1\le t\le6,\\
 22/243,&t=7,\\
 (15/243)(2/3)^{t-8},&8\le t\le11,\\
 244/19683,\ 166/19683,\ 113/19683,&t=12,13,14\text{ respectively},\\
 f(t),&t\ge15 .
 \end{cases}
\]
\end{theorem}

The first tree layer at $r=2$ follows already from the top two
tree counts \cite[Theorems~2.2 and 2.4]{JLforest}. At higher layers
we have to quantify the cost of keeping several marks available
for strict jumps.

Fix $x\in D^t S$. Use a grid of Lemma~\ref{lem:grid} realizing a
chain of length $t$ at $x$. Incorporate all blocks with fixed
positive coordinates into the base $G$. This just substitutes those
coordinates in the grid formula: the identity holds for every
finite decoration of the remaining marks, hence also at their
limits. With $e$ the new base size and $t'\ge t$ marks remaining,
\[
 x=\rho_r^{-e}P_G(\vect0).
\]
If $t'=t$, at least one mark must give a strict increase on release
by itself. Conversely a chain of $t$ strict jumps from zero in
any eligible construction suffices for the lower bound.

\subsection{Graphs and triples}

Put $\rho=\rho_r$, $C=\rho/r$, $z_2=3/4$ and $z_3=15/\rho_3^4$.
By \eqref{eq:multi}, to evaluate $P_G(\vect0)$ delete all rows
meeting the marks. Let $l$ be their number and let $h$ remaining
components with edges have sizes $n_i$ and counts $T_i$.
Contract those components, keeping the $t'$ marks and any other
isolated points separate. Restoring the $l$ edges must connect
these nodes, so $w=(r-1)l-h\ge t'-1$. Since $\rho^r=r^{r-1}$,
\begin{equation}\label{eq:csmall}
 x=C^w\prod_{i=1}^h\frac{T_i}{\rho^{n_i}(r/\rho)}.
\end{equation}
A full single row contributes one to the product. Every other
factor is at most $z_r>C$. Indeed a short single row gives at most
$(r-1)/r$. For graphs even sizes give at most $C$, and odd sizes
$n\ge3$ at most $1/2+2^{-(n+1)/2}$. For triples the largest
$T_i/\rho^{n_i}$ at size two is $5/\rho^2$; from size three on
the three residue maxima are $1,19/\rho^4,37/\rho^5$, all smaller,
by \eqref{eq:triple}.

Thus $x\le z_rC^{t-1}$ unless $t'=t$, $w=t-1$ and all components
are single full rows. In that case equality in the connectivity
count leaves no additional isolated points, all restored rows have
size $r$, and the incidence graph after contraction is a tree:
the number of links is the number of nodes minus one. Release one
mark by restoring the rows through it avoiding all other marks.
Each such row meets $r-1$ distinct single-row components, with no
component used twice during the release, by acyclicity after
contraction. This makes a bouquet of forks at the released mark,
replacing $r-1$ disjoint rows per fork. Their count $r^{r-1}$ per
fork is unchanged; restoring no rows also makes no change.
By \eqref{eq:multi} no first jump can be strict, a contradiction.

For attainment start with the following four-edge rooted trees,
marking the root. Create each further mark by the indicated
operation, keeping the earlier marks. Here $c=u-b$ as before.
\[
\begin{array}{c|c|c|ccc}
 r&\text{initial tree }X&(u,T,c)&\text{next }X'&T'&c'\\ \hline
 2&\text{path rooted at an end}&(3,4,1)&R(X)&T+c&b\\
 3&P_1\ \text{of }\eqref{eq:two-branches}&(15,17,9)&R(L,X)&3T+2c&3T-2a
\end{array}
\]
The new parent is the new mark. The formulas follow from
\eqref{eq:local}; $c$ remains positive since at rank two $b'=a>0$
and at rank three $3T-2a>0$. At the zero corner the counts are $3$
and $15\cdot3^{t-1}$, on $4+(t-1)$ and $4+2(t-1)$ edges respectively.
Release in order of construction. At each binary corner, future
steps contribute just the independent pendants at rank three
and nothing at rank two. The first comparison is $T>u$ on the
initial tree; the rest are $T'>T$ or $T'>3T$ as required.
The jumps are strict and the normalized values are those claimed.

\subsection{Erasing marks in higher rank}\label{sec:erase}

Let $r=k+1\ge4$. By \eqref{eq:highpoly}, erase the marks from all
rows, keeping the rows. None is empty since $x>0$. Exclude for now
the bare one-mark base, which gives $t=1$ and $x=1$. Let $J_i$
be the residual components, with repetitions of rows allowed. Put
\[
 m_i=|E(J_i)|,\qquad s_i=\sum_{E\in J_i}(r-|E|).
\]
Count repeated rows separately. Then
\begin{equation}\label{eq:charge}
 x=\prod_i T(J_i)/k^{m_i},\qquad
 s_i\ge1,\qquad \sum_i(s_i-1)\ge t'-1 .
\end{equation}
Indeed form a connected bipartite multigraph on the marks and
components with a link for each erased occurrence. The sum of the
$s_i$ counts these links and possibly some unused capacity.
For an upper estimate one may split each $J_i$ into an incidence
tree without changing any row sizes, by the injection in
Lemma~\ref{lem:split} without padding. It applies also to repeated
rows, since witnesses refer to individual incidences.

\begin{lemma}\label{lem:highercharge}
For a connected residual family $J$ with $m$ rows, charge
$s=\sum_{E\in J}(r-|E|)$ and $k\ge4$,
\[
 T(J)\le k^m b^{s-1},\qquad b=(k-1)/k .
\]
\end{lemma}
\begin{proof}
On an incidence tree put $d_l=kb^{k+1-l}$ and
$D_*=\prod_{E\in J}d_{|E|}$. Prove $a,u\le D_*$ at every root
and $T\le D_*/b$ simultaneously by induction on the total number
of nodes. The bare case is immediate. For $a$ erase the root.
An empty row gives zero; otherwise each resulting component
shortens one row by one, paying for its factor $1/b$ in the
inductive total bound. For $u$ delete all incident rows. Each
deleted row of size $l$ leaves $l-1$ rooted pieces, possibly bare,
and $b^{-(l-1)}\le d_l$. Indeed $kb^k\ge1$ since
$(1+1/(k-1))^k<3k/(k-1)\le k$.

For $T$ remove a farthest row from a chosen point, with its
$l-1$ leaf children. At the attaching point of the smaller tree
use counts $a_0,u_0$. The total is $(l-1)a_0+u_0$.
It suffices that $l\le d_l/b=kb^{k-l}$, by Bernoulli's inequality
for $l\le k$ and directly for $l=k+1$. This proves the lemma,
including singleton rows.
\end{proof}

Multiplication in \eqref{eq:charge} proves \eqref{eq:mmax} for
$k\ge4$ as an upper bound. For $t=1$ use a bare marked point;
for $t>1$ join the $t$ marks in a path by full rows each having
$k-1$ other points, all private. Each such row contributes
$(k-1)/k$ after erasure. Every jump adding one mark is strict
since \eqref{eq:highpoly} has all coefficients positive in the
absence of all-mark rows. The decorated systems are full incidence
trees.

\subsection{The transitions at rank four}

For $k=3$, the inequality $kb^k\ge1$ fails. The replacement,
proved by a rational calculation in Appendix~\ref{app:res}, is
\begin{equation}\label{eq:fourcost}
 T(J_i)/3^{m_i}\le W_4(s_i),\qquad
 W_4(i) W_4(j)\le W_4(i+j-1)\quad(i,j\ge1).
\end{equation}
Since $W_4$ is decreasing, \eqref{eq:charge} proves the upper bound.

Here are constructions for all the transitions. Unless noted, fill
each missing place of a residual row by a different marked point.
Every base thereby obtained is a full incidence tree; no row consists
only of marks, so all single additions are strict. A new mark can
always be joined to an existing one by a full row with two fresh
leaves, multiplying the normalized zero corner by $2/3$.
\begin{itemize}
\item Start with a bare mark and use such links up to $t=6$.
\item For $t=7,8$ take a central four-point row with one pendant
row at each point of sizes $(3,2,2,2)$ and $(2,2,2,2)$, respectively.
Choose one point per pendant, hitting the centre. The counts are
$24-2=22$ and $16-1=15$ on five rows. Extend the second case by
links up to $t=11$.
\item For $t=12,13,14$ take two four-point rows meeting at $v$.
Give each of the seven points one pendant row of size two, except
that one nonshared point on each side, on just one side, or on
neither side, respectively, gets size three instead.
Choosing $v$ gives $144,96,64$ solutions. Avoiding $v$ gives
$10^2,10\cdot7,7^2$ more, on nine rows in all.
\item For $t\ge15$ start with $\lfloor t/3\rfloor$ copies of
the singleton $\{v\}$ and fill as prescribed. The residual count
is one and the filled rows are distinct. Add $t\bmod3$ links.
\end{itemize}
This completes the proof of Theorem~\ref{th:maxlay}, subject only
to \eqref{eq:fourcost}.

\section{Further questions}\label{sec:end}

The order, pointwise height and finite uniform realization problems
are distinct. Can the initial segment in Theorem~\ref{th:realize}
be extended to the entire positive spectrum at $p=1/2$, as asked
in \cite[Question~14, arXiv v2]{BBG}?
The finite searches here also leave open how efficiently one can
compute a position or its inverse. On the maximal side, can one
obtain the exact multiplicity exceptions at prescribed positive
cycle rank, or determine the layer maxima under simultaneous bounds
as in Theorem~\ref{th:compare}?

\appendix
\section{A finite certificate for the short list}\label{app:cycle}

We prove Lemma~\ref{lem:short}. We give the transfer rule, the
finite bounds including a path shortening test, and the small
cases. All calculations below use only integer triples and $3$ by
$3$ matrices after clearing denominators.

\subsection{Enforcing witnesses around a cycle}

Use $k=r-1=2,3$. Normalize each off-cycle tree by $k^s$ for its
size $s$. At $k=2$ the forbidden forks off the cycle exclude
all downward forks in these trees. For each side list of length
$k-1$ use $(F,E,P)$ from \eqref{eq:local}. At a hub use $v=(A,U,B)$
for its off-cycle tree and $C=U-B$. Form
\[
 H=H(F,E,P)=
 \begin{pmatrix} F&E&P\\ E&E&0\\ P&0&0\end{pmatrix},
 \qquad
 D(v)=\begin{pmatrix} A&0&0\\0&B&C\\0&C&-C\end{pmatrix}.
\]
Use the hub \emph{after} each cycle edge. Then
\begin{equation}\label{eq:closed}
 T/k^m=k^{-g}\tr(H_1D(v_1)\cdots H_gD(v_g)).
\end{equation}

Indeed the endpoint conditions for an open path are: absent,
selected with no witness required from the path, selected requiring
a witness from the path. A single row gives $H$: with one endpoint
selected the required-witness weight is $P$, with both it is zero.
Joining paths uses $D$: a common point may be absent, selected
and witnessed in its tree, or selected and requiring a witness from
at least one path. The last case uses inclusion-exclusion, hence
the entry $-C$. The same rule at closure gives the trace, including
for two distinct rows meeting in two points.

The negative entry does not prevent monotone replacements.
All vectors used below satisfy $A\ge0,\ U\ge B\ge0$ and
$F\ge0,\ E\ge P\ge0$. In particular even a bounding matrix $H$
has a nonnegative interpretation: when just one endpoint is selected
the weights with or without a witness are $P,E-P$; with both selected
there is weight $E$ but no witness. Fixing all other choices, a
selected hub uses $U$ if witnessed on the cycle and $B$ otherwise.
Thus the sum is multilinear and nondecreasing in each hub vector.
Moreover the complement of a proper nonempty subpath gives a
nonnegative linear functional of its nine entries: fix the outside
choices, including the states at both endpoints, to determine which
endpoints still need a witness. This applies also to a single edge.
For side inputs use \eqref{eq:local}. Consequently convex upper
bounds may be substituted one input at a time. For the path recursion
itself $D(v)H$ is nonnegative, its last row being
$C(E-P,E,0)$, and so is its transpose.

\subsection{Path shortening}

For triples use the six vectors $\cV=\{I,X,Y,Z,L,V\}$ from
Lemma~\ref{lem:hull3}, without $K$. For rank four take the five
$\cV=\{I,X,Z,N,W\}$ from the unpenalized part of
Lemma~\ref{lem:hull4}, since $Y\le X,\ Z'\le Z$.
For clarity, these alphabets multiplied throughout by a common
denominator $d$ are
\[
\begin{array}{c|r|l}
 k&d&d\cV\ \text{in the given order}\\ \hline
 2&16&(16,16,0),(16,8,8),(16,4,4),(12,12,8),(11,15,6),(0,16,16)\\
 3&180&(180,180,0),(180,60,60),(140,80,60),(90,144,60),(45,120,90).
\end{array}
\]
Use unscaled vectors in the formulas. Let $\up$ keep all distinct
coordinatewise maximal matrices. Make $\cL$ from $H$ on all
multisets of $k-1$ entries of $\cV$, including repetitions.
Use exactly these recursions:
\begin{align*}
 \cP_1&=\up\cL,\\
 \cP_{j+1}&=\up\{M D(v) L:M\in\cP_j,\ v\in\cV,\ L\in\cP_1\},\\
 b_{j+1}&=k^{-(j+1)}
 \max_{\substack{M\in\cP_j,\ L\in\cP_1\\ v,w\in\cV}}
 \tr(M D(v) L D(w)).
\end{align*}
Thus $b_g$ bounds \eqref{eq:closed}. In computing $\up$, sort
distinct matrices in descending lexicographic order, reading rows
from left to right and then top to bottom. Keep an entry precisely
when for each earlier retained matrix it is strictly greater in at
least one coordinate. No later matrix can dominate an earlier one.
With $d\cV$ instead of $\cV$, the path matrices have the common
factor $d^{kj-1}$ at length $j$, so divide the integer maximum for
$b_g$ by $(kd^k)^g$.

Here are intermediate checks. At length one the triples $(F,E,P)$
for the retained matrices, after multiplication by $d^{k-1}$, are
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|llll}
 2&(16,16,16)&(15,17,11)&(12,20,12)&(8,24,16)\\
 3&(64800,32400,32400)&(43200,43200,32400)&
 (26400,48000,25200)&(25200,57600,32400).
\end{array}
\]
For the longer paths the full calculation is as follows; a dash
does not require a maximum.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{k=2}&\multicolumn{2}{c}{k=3}\\
 j&|\cP_j|&b_{j+1}&|\cP_j|&b_{j+1}\\ \hline
 1&4&17/16&4&2/3\\
 2&42&31/32&33&17/27\\
 3&61&209/256&23&14/27\\
 4&73&901/1024&28&107/243\\
 5&56&3305/4096&22&-\\
 6&75&13021/16384&&\\
 7&70&50273/65536&&\\
 8&56&-&&
\end{array}
\]
For $(b,a)=(8,5)$ at $k=2$ and $(5,3)$ at $k=3$ the final check is
\begin{equation}\label{eq:compress}
 \forall M\in\cP_b\quad\exists N\in\cP_a:\qquad M\le k^{b-a}N
 \quad\text{entrywise}.
\end{equation}
To verify this directly, in the order used for $\up$, starting at
index one, take as $N$ for successive $M$ the following indices:
{\small
\[
\begin{array}{c|l}
 2&1,1,1,1,4,5,4,5,10,11,4,5,10,11,17,4,5,4,5,17,17,24,25,17,24,25,27,29,\\
  &30,17,17,29,24,25,30,29,30,17,37,38,43,44,43,44,24,25,43,44,45,46,43,44,49,43,44,54\\
 3&1,4,5,4,5,4,5,11,12,14,14,14,19,20,19,20,19,20,23,23,23,23 .
\end{array}
\]
}
For integer matrices compare with $(kd^k)^{b-a}N$ instead.

If $g>b$, replace $b$ consecutive rows by $a$, preserving the
endpoint hub vectors. The multiplier in \eqref{eq:compress} cancels
exactly against the length normalization. The complement acts
nonnegatively, and the replacement path still comes from the
alphabet. Induction on word length, down to $4\le g\le b$, gives
strictly less than $29/32$ for triples and $5/9$ at rank four
for all $g\ge4$. The new word need not represent a system of the
original edge count.

\subsection{Two or three cycle rows}

Call a tree of size at least two large. For large inputs take
$\mathcal A=\{Y,Z,L,V\}$ at $k=2$, and
$\mathcal A=\{Y,Z,N,W\}$ at $k=3$, with $Y=(1,1/9,1/9)$ now
included to distinguish larger shallow trees. The small inputs are
$I,X$.

First force one large side point. In the formula for $b_g$, restrict
$L$ to $\up$ of the lists with at least one member of $\mathcal A$
and remaining members in $\cV\cup\mathcal A$. The sizes of these
restricted frontiers are four and five. Alternatively force one
large hub (at $k=3$, one \emph{deep} hub) by restricting $v$ to
$\mathcal A$ or to $\{Z,N,W\}$ respectively, with $L$ unrestricted.
Cyclic rotation puts the specified input in the required position.
The other inputs may use their original bounds. These two loops
give the following maxima; the numbers of traces are included.
\[
\begin{array}{cc|rr|rr}
 &&\multicolumn{2}{c|}{\text{specified side}}&
 \multicolumn{2}{c}{\text{specified hub}}\\
 k&g&\#&\max&\#&\max\\ \hline
 2&2&576&29/32&384&225/256\\
 2&3&6048&55/64&4032&463/512\\
 3&2&500&1189/2187&240&13/27\\
 3&3&4125&119/243&1980&107/243
\end{array}
\]
None qualifies. At $k=3$ a large shallow hub remains possible.
Take each side pair from $II,IX,XX$ and each hub from $I,X,Y$.
Over the $9^g$ ordered words evaluate \eqref{eq:closed}, retaining
words with some $Y$. Here are counts and maxima, split according
to whether this is the only nonbare input.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{only}}&\multicolumn{2}{c}{\text{another}}\\
 g&\#&\max&\#&\max\\ \hline
 2&2&46/81&43&121/243\\
 3&3&121/243&510&334/729
\end{array}
\]
Only $g=2$ with no other attachment can qualify; using the actual
shallow size gives $1+5\cdot3^{m-2}$.

Finally use only $I,X$. For each row choose its number of side
pendants from $0,\ldots,k-1$ and its following hub input from $I,X$.
For all $(2k)^g$ words compute \eqref{eq:closed}, testing $>29/32$
or $\ge5/9$, respectively. With $m=g$ plus the total number of $X$
inputs, the survivors, recording sorted side multiplicities, number
of hub pendants and raw $T$, are
\[
\begin{array}{cc|l}
 k&g&(\text{sides};\ \text{hubs};\ T)\\ \hline
 2&2&(11;0;17)\\
 2&3&(001;0;15),\ (011;0;31),\ (111;0;61)\\
 3&2&(00;0;6),\ (01;0;16),\ (02;0;46),\ (11;0;46),\\
  &&(12;0;142),\ (22;0;463),\ (00;1;16)\\
 3&3&(000;0;17),\ (001;0;46).
\end{array}
\]
For the displayed survivors those data determine the system up to
isomorphism. This proves Lemma~\ref{lem:short}.

\section{A finite charge certificate at rank four}\label{app:res}

We prove \eqref{eq:fourcost}. The details specify finite loops over
rational triples so that the calculation can be checked without any
external files. An important point is that we bound arbitrary trees
at a given charge, not just trees of some tested size.

Use the rooted vector $(a,u,b)$ divided by $3^m f(s)$ on a tree
of $m$ rows of sizes one to four and charge $s=\sum(4-|E|)$.
Write $I=(1,1,0)$ and include the auxiliary vector $Z=(0,1,1)$.
For a finite set $Y$ of distinct triples let $H(Y)$ consist of the
members $v\in Y$ for which some nonnegative linear functional is strictly
larger at $v$ than at every other member. All of $Y$ is dominated
coordinatewise by convex combinations of $H(Y)$. Indeed for any
nonnegative functional its maximum is attained on $H(Y)$, by a
small generic positive perturbation and finiteness. A point outside
the downward closure of the convex hull would be strictly separated
from that closed convex set by a nonnegative functional (take the
vector from a nearest point). The operators $J,R$ preserve this
domination: they are multilinear and monotone on
$a\ge0,\ u\ge b\ge0$ by \eqref{eq:join} and \eqref{eq:local}.
For $F$ use the expansion with one selected child contributing $U_i$
times the other $A$'s, and two or more using $B$'s.

Here is one exact rule for $H$. First remove any points dominated
by individual others, which leaves the same downward hull.
For each remaining $v$ take the three unit vectors and all
$v-y$ for other remaining $y$ as normals. Form both signs of the
cross product of each pair of normals. Sum all nonzero results
whose scalar products with every normal are nonnegative.
Retain $v$ exactly when the sum has strictly positive scalar product
with every $v-y$. Indeed the feasible functionals normalized to
coordinate sum one form a closed polygon in the unit simplex,
possibly degenerate or empty. Every vertex is the normalized ray of
one such intersection. Strict preference is feasible exactly when
each required strict inequality holds at some vertex, since their
sum then works. A singleton is retained.

\subhead{Loop bounds}
For $s=0,\ldots,21$ in increasing order initialize $H_s=\{Z\}$,
adding $I$ at zero. Repeat the following update \emph{twice},
or \emph{three times} if $s\in\{1,3,14,17,20\}$. In each update
use the previous $H_s$ throughout and the final earlier lists.
\begin{enumerate}
\item Start $Y=H_s$. For each $i+j=s$, $i,j\ge0$, and
$x\in H_i$, $y\in H_j$, insert
\[
 (8/9)^{\lfloor((i\bmod3)+(j\bmod3))/3\rfloor}J(x,y).
\]
\item For $h=0,1,2,3$ and each tuple of $3-h$ nonnegative
integers $i_j$ summing to $s-h$, take all $x_j\in H_{i_j}$.
Insert
\[
 \frac{(8/9)^{\lfloor((h\bmod3)+\sum_j(i_j\bmod3))/3\rfloor}}
 {3 f(h)}\, R(x_1,\ldots,x_{3-h}).
\]
Use $R()=(0,1,1)$. This step adds a row of size $4-h$.
The scaling factor is $\prod_j f(i_j)/(3f(s))$; in the first
step it is $f(i)f(j)/f(s)$.
\item Replace $H_s$ by $H(Y)$. Check that the last update
leaves the set unchanged.
\end{enumerate}
The following are the size of $Y$ before pruning on the last
update (duplicates removed), the final size of $H_s$, and the
maximum $b_s$ of the sum of first and third coordinates on $H_s$.
\[
\begin{array}{r|rrr@{\qquad}r|rrr}
\toprule
 s&|Y|&|H_s|& b_s&s&|Y|&|H_s|& b_s\\ \midrule
 0&11&3&4/3&11&1114&10&89/81\\
 1&22&3&3/2&12&1464&11&244/243\\
 2&44&4&3/2&13&1862&10&83/81\\
 3&76&6&28/27&14&2312&6&113/108\\
 4&121&5&65/54&15&2795&4&1\\
 5&176&5&23/18&16&3335&4&1\\
 6&249&6&32/27&17&3917&5&1\\
 7&336&6&11/9&18&4572&4&1\\
 8&464&9&5/4&19&5293&5&1\\
 9&634&11&752/729&20&6095&5&1\\
 10&844&11&260/243&21&6940&4&1\\ \bottomrule
\end{array}
\]
The remaining set test, with the same rule for $H$, is
\begin{equation}\label{eq:drop3}
 H(H_s\cup H_{s-3})=H_{s-3}\qquad(8\le s\le21).
\end{equation}

\subhead{Why the calculation terminates at 21}
Use the lists through $17$, and for any $s\ge18$ use
$H_{15+(s\bmod3)}$. We check closure under the two updates for
these assigned lists. First reduce any input charge at least $18$
by threes until it is at most $17$. Neither its assigned list nor
the target list changes at any such reduction. The factors depend
only on residues and $h$. If the remaining total exceeds $21$,
some input charge is at least eight, since $h+7(3-h)\le21$.
Reduce such a charge by three, using \eqref{eq:drop3}: the old
list is dominated by the new one. The target is still the same.
Repeat until the total is at most $21$. The actual update at that
total bounds the result, and for totals $18$ through $21$ use
\eqref{eq:drop3} repeatedly for the output. Thus induction on the
tree, starting at $I$, bounds every normalized vector, since a rooted
tree is formed from branches and joins. This is the same convexity
principle used for tree counts in \cite{Rote,Rosenfeld}.

Finally $b_s f(s)\le W_4(s)$ for $1\le s\le17$ by the table and
the assigned bound is $f(s)$ thereafter. To check the product bound
in \eqref{eq:fourcost}, for integers $i,j=1,\ldots,17$ substitute
in $W_4(i) W_4(j)\le W_4(i+j-1)$, clearing denominators.
The $289$ comparisons suffice: if either input is at least $18$,
reducing it by three multiplies both sides by three.
Similarly $W_4(t)>W_4(t+1)$ for $1\le t\le18$ and hence throughout.

\section{Finite uniform representatives}\label{app:uniform}

Here we prove Theorem~\ref{th:realize}. All bits are fair and independent.
A hit means that all points of some edge were selected.
For brevity write $i=i_{1/2}$ and use terminating decimals as
\emph{exact} dyadic rationals. We use juxtaposition for adjoining
points to sets, or forming edges, when no confusion can arise.

\subsection{Realization tools}

For a family $F$ of $r$-sets put $\lambda(F)=2^r(1-i(F))$,
and use the corresponding normalization at other uniformities.
The case $\xi=0$ of Theorem~\ref{th:strip} gives, for $F\ne\varnothing$,
\begin{equation}\label{eq:tight}
 \lambda(F)<2\quad\Longrightarrow\quad
 \lambda(F)=2-2^{1-j}\quad(j\ge1).
\end{equation}
If there are at least three rows they share an $(r-1)$-set:
all but the last have this form by the proof of that theorem;
omitting a common point in the last would give overlapping
differences. In this case there are $j$ rows. A single row gives
$j=1$, and two rows $e,f$ give $j=1+|e\setminus f|$.
Thus the support has size at most $r+j-1$.

Call $0<z\le1$ \emph{sparse} here if its finite binary expansion has
at most $1-\lfloor\log_2 z\rfloor$ ones. Halving preserves sparsity.
Every such dyadic $z=M/2^n$ is the independence probability of a
graph. Indeed, apply the binary construction in the proof of
\cite[Proposition~3.3]{RT} to comparability graphs (order ideals
correspond to antichains). Compare also \cite[p.~242]{EE}.
Start with the empty graph, skip the leading one of $M$, and for
each subsequent bit add an isolate to double the count, followed
for a one by a universal point to increment it. This uses at most
$n$ points by sparsity. For each unused place multiply the probability
by $1/2$ using a disjoint triangle, as in \cite[Proposition~11]{BBG}.

By Theorem~\ref{th:all} we need consider only finite clutters.
Write
\[
 \lambda=2^r(1-x),\qquad \delta=4-\lambda,\qquad z=\delta/4 .
\]
If $z$ is sparse, add the same $r-2$ points to each edge of its
graph. This realizes $x=1-2^{2-r}(1-z)$. We will often use the test
\begin{equation}\label{eq:bit}
 0<z\le2^{-j},\quad 2^{2j+2}z\ \text{integral}
 \quad\Longrightarrow\quad z\ \text{sparse}.
\end{equation}
In the strict case all ones are in places $j+1,\ldots,2j+2$.
In particular, if $\delta\le2^{-l}$ is positive, a denominator
exponent of at most $2l+4$ for $\delta$ suffices. By denominator
exponent we mean the least $n\ge0$ giving an integer after
multiplication by $2^n$.

\begin{lemma}\label{lem:graphgap}
If $y=i(G)$ for a graph and $d\ge2$ is integral, then
$y-.5+2^{-d}$ is sparse whenever positive.
\end{lemma}
\begin{proof}
Ignore isolated vertices. First suppose $y>3/8$. At a point of
maximum degree $k$, write $h$ for the probability after deleting
the point, and $b$ for that after deleting its closed neighbourhood:
\[
 y=h/2+2^{-k-1}b,\qquad b\ge h .
\]
For $k\ge3$, $h>.75-2^{-k}\ge.625$, so there is at most one
remaining edge by \eqref{eq:tight}. For $k\le3$ there are at most
six nonisolated points: this follows at $k=3$ from the preceding
bound, at $k=1$ from the matching size, and at $k=2$ from $h>.5$.
Indeed in the last case the remainder has at most two edges;
seven points would require a disjoint union of a two-edge star
and a two-edge matching, giving too small a value. Also no graph
has $15/32<y<1/2$. For $k\ge3$ the one remaining edge gives
$y\le7/16$, while no edge gives a star. For $k=2$ the lower
inequality requires $h>9/16$, hence the remainder has at most one
edge or is a two-edge star. That star gives $y\le7/16$; with one
edge $b$ is $1$ or $.75$. Matchings are immediate.

For $y\ge.5$ the assertion follows from \eqref{eq:tight}.
If $y<.5$ and $d\ge3$, positivity gives $y>3/8$ and $d\le4$.
Six points suffice for \eqref{eq:bit} at $j=3$. Otherwise $k\ge4$
and $y=.375+2^{-k-1}b$ with $b=.75$ or $1$, so only $d=3$
is possible and the claim follows.

It remains to consider $d=2$, $.25<y<.5$. For $k\ge3$ we have
$h>.5-2^{-k}$. If $h\ge.5$ then $(h-.5)/2+2^{-k-1}b$
has at most three ones by \eqref{eq:tight}. Otherwise $k\le4$,
and the graph for $h$ has at most six nonisolated points by the
first paragraph: for $k=4$ use $h>7/16$, excluding degree four
there. Thus the original support has size at most $k+7$.
For $k=3,4$ respectively, $y-.25$ is at most $3/64,1/64$.
Apply \eqref{eq:bit} with $j=4,6$.
For $k\le2$, paths and cycles on $m$ points without isolates
give $y\le(.75)^{m/2}$: use a matching and, in each odd component,
a three-point path in place of the last three points.
So $m\le9$. At $m=9$ we have $y-.25<1/16$; at $m\le8$
use $y-.25\le1/8$ or, for $y>3/8$, the six-point bound.
Again \eqref{eq:bit} suffices.
\end{proof}

\subsection{Short rows and costs}

Suppose $\lambda\le4$. At equality lift a single $(r-2)$-set
by the majority construction of Theorem~\ref{th:strip}. Henceforth
$\lambda<4$. Every row has size $r$ or $r-1$; call the latter short.
If every short row has a private point, give that point weight two
and lift. We can also remove points common to all rows, decreasing
$r$ accordingly without changing $\lambda$, and restore them in
every edge of a uniform realization.

For a set $C$ and full rows $f$ not containing $C$, write
$D_f=C\setminus f$ and call this its missing set relative to $C$.
A family's cost relative to $C$ is $2^r$ times the probability of
a hit while $C$ is not all selected. A first row costs
$1-2^{-|D_f|}$. Each additional row after $j$ rows costs at least
$2^{-j}(1-2^{-|D_f|})$: conditional on the row, block the $j$
others by omitting one outside point each. This can only help to
miss $C$. If a missing point is outside an earlier missing set,
omitting it blocks that earlier row as well as $C$.
For two rows $f,h$ the overlap of their costs is
\begin{equation}\label{eq:overlap}
 2^{-|f\setminus h|}(1-2^{-|D_f\cap D_h|}).
\end{equation}
In particular a nonempty family of cost $<1$ consists either
of one row or of rows all missing the same one point of $C$:
a row missing at least two costs at least $.75$ and another adds
at least $.25$, while distinct singleton missing sets cost one.
In the common singleton case cost is half the ordinary normalized
loss, so in either case the cost is $1-2^{-j}$ for some $j\ge1$.

\subhead{At least two short rows}
Two such rows $E,F$ at distance $d=|E\setminus F|$ cost
$4-2^{1-d}$ in full units. Any further row costs at least $.25$
by two blockers, or $.5$ if short. Thus for $d\ge3$ the private
point construction applies. At $d=2$ no other short row is possible
and every full row contains $E\cap F$: otherwise it adds at least
$.5$ by missing a common point. Remove the intersection. There
remain two disjoint pairs and triples. A triple meeting neither
pair costs $9/16$ beyond them, impossible. One meeting exactly
one pair adds $3/8$, leaving no room for another triple, since
it would add at least $1/8$. Triples meeting both cost $1/4$
each for distinct choices of the two endpoints, by disjointness
on avoidance of the pairs. Thus each pair has a private point.

If all distances are one, the short rows have a common $(r-2)$-set
$C$: otherwise three of them consist of a common $(r-3)$-set
and the pairs of a triangle, already costing four. Indeed start
with $Ca,Cb$; a row omitting a point of $C$ must contain both
$a,b$ and all of $C$ but that point. For $t$ short rows the slack
is $2^{2-t}$. A full row missing some of $C$ costs at least $.5$,
so either all leaves are private or $t=2$. In the latter case the
family missing some of $C$ has relative cost $1-2^{-j}<1$.

If a single such row misses $j\ge2$ points of $C$, it must use a
leaf to cause difficulty. Then on selection of all of $C$ it cannot
hit while both leaves are absent. Full rows through $C$ would cost
at least $.25$ there (their extra pair avoids both leaves), so
none occur and $\delta=2^{-j}$. Otherwise remove all but the
common missing point from $C$, reducing to triples. Write $J$
for the triples off the centre and $U$ for the graph of pairs
extending the centre. Some row of $J$ uses a leaf; let $J_0$
avoid both leaves, i.e., keep just those triples of $J$ that do.
Then
\[
 x=i(J)/2+i(U\cup J_0)/8>.5,\qquad
 i(J)=.75+2^{-j-2}.
\]
Here and below $x$ after common points are removed denotes the
reduced probability. Thus $i(U\cup J_0)>1-2^{-j}$.
For $j\ge3$ this forces the empty family, for $j=2$ at most
one triple, and for $j=1$ we have $J_0=\varnothing$, $i(U)>.5$.
In all cases $x-.5$ is a power of two by \eqref{eq:tight}.

\subhead{One short row}
Call it $E$. We can assume it has no private point and that
there is at least one full row. Use $D_f=E\setminus f$ and
$B_f=f\setminus E$. Then $\bigcap_f D_f=\varnothing$.
The full rows have cost $R<2$ relative to $E$, so $\delta=2-R$.
The denominator exponent of $\delta$ is at most
\begin{equation}\label{eq:budget}
 |\textstyle\bigcup_f B_f|-1
\end{equation}
by counting the $r-1$ points of $E$ as well.
We prove that $z$ is sparse, beginning with triples.

\subsection{One pair and triples}\label{app:onepair}

Let $E=ab$. Write $J$ for the triples avoiding $a,b$ and
$U,V$ for the links of $a,b$ respectively, that is, the pairs
extending them to triples. Both graphs are nonempty. Put
\[
 u=i(J),\quad v=i(J\cup U)\ge w=i(J\cup V),\qquad
 4x=u+v+w>2,\quad z=2x-1 .
\]
In particular $v>1-u/2$. If $J$ is empty, $v=.5+2^{-d}$ with
$d\ge2$, so use Lemma~\ref{lem:graphgap} at $w$ and halve.
If all triples have a common point off $ab$, let $G$ be their
link graph there together with $ab$. Then $x=.375+i(G)/2$
and the same lemma applies at $d=2$.

\subhead{The case $u\le.75$}
We have $v>.625$. Thus $U$ is a single pair $P$.
Discard from $J$, only for computing $v$, the $m$ triples
containing $P$. At least one triple remains, since $u\le.75$.
Hence $v\le.6875$, by the first increment of at least $1/16$
beyond the pair. This gives $w>.5625$, so $V$ is one edge
or two incident edges by \eqref{eq:tight}.
If a remaining triple is disjoint from $P$, it is alone:
it costs $3/32$
and another would cost at least $1/32$. Then
$v=.65625$ and $u=v+2^{-m-2}b'$ with $b'=.875$ or $1$,
by conditioning on selection of $P$ and omission of the $m$
other endpoints. Since $u\le.75$ and $u+2v>2$, we have $m=2$.
It follows that
\[
 0<2z=(w-.625)-(1-b')/16 .
\]
By Theorem~\ref{th:strip} at $\xi=1$, $w-.625$ is a power of two
at most $1/32$: the pair in $V$ guarantees height at least one
after deleting redundant triples. We subtract zero or $1/128$;
the positive difference has at most two ones.

Otherwise the remaining triples all meet $P$ in the same point $p$:
two meeting opposite ends would each cost at least $1/16$
if taken first after $P$, by blocking at the missed end.
Hence $J$ has common point $p$, with link graph $L$.
Some edge of $V$ misses $p$, by the common-point case above. Thus
\[
 u=.5+.5i(L),\qquad w\le.375+.5i(L),\qquad i(L)\le.5 .
\]
Using $v\le.6875$ gives $i(L)>7/16$.
The proof of Lemma~\ref{lem:graphgap} gives at most six points
of $L$. The values $u,v,w$ separately use at most eleven points
($J$ uses at most seven, and $U$ or $V$ at most four more).
Consequently $z\le1/32$ has denominator exponent at most twelve,
sufficient by \eqref{eq:bit}.

\subhead{The case of one triple in $J$}
Here $u=.875$, $v>.5625$, so $U$ consists of one edge or
a two-edge star. The possible $v$ are
\[
 .75,\quad .6875,\quad .65625,\quad .625,\quad .59375 .
\]
Indeed for a single edge use its intersection with the triple.
For a two-edge star a nonredundant triple meeting the centre
costs $1/32$; one missing the centre costs at least $1/16$.
Set $b'=2-u-v$, so $.375\le b'\le.53125$ and $2z=w-b'>0$.

If $V$ has maximum degree at most three it uses at most six points,
since $i(V)>.375$. For $w\le.5$ apply \eqref{eq:bit} with $j=4$
and denominator exponent at most ten. For $w>.5$ the graph has
at most four points by \eqref{eq:tight}, giving exponent at most
eight. Use $j=3$ if $w-b'\le.25$; otherwise $w>.625$ so there
is just one edge and exponent at most six suffices with $j=2$.
If the maximum degree is $k\ge4$, deleting a centre leaves at most
one edge. Condition on that centre to get
\[
 w=A/2+2^{-k-1}B .
\]
Here $A>.75-2^{-k}\ge.6875$ is the avoidance probability of
at most one edge and one triple, so $A\in\{1,.875,.75\}$.
Likewise $B$ involves at most one edge and one row of length
two or three after forbidding the neighbours. It has at most
three ones (two disjoint edges give $.5625$, an edge disjoint
from a triple gives $.65625$, and intersection only shortens
the list of possibilities). Since $A/2$ and $b'$ are multiples
of $1/32$, $A/2-b'$ is nonnegative and is zero or a power of two
by the list for $v$. Hence $z<1/8$ has at most four ones.

\subhead{The remaining $u>.75$}
By \eqref{eq:tight}, $J$ consists of triples on a fixed pair with
distinct third points, or of two triples meeting in at most one point.
In the latter case $u=.78125$ or $.765625$, and $v\le.6875$
since no pair belongs to both triples. Hence $w>.53125$.
Each of $U,V$ uses at most four points by \eqref{eq:tight}.
This bounds the exponent of $z$ by eleven, sufficient for
$z\le1/32$. For $z>1/32$ we get $w>.59375$ from $2z=u+v+w-2$,
so at most three points per graph and exponent at most ten suffice
up to $z=1/16$. Above that, $v,w>.625$ and each is $.625$
plus one power by Theorem~\ref{th:strip}, so $2z$ is a sum of
three powers and $z<1/8$.

Finally let $J$ have common pair $P$ and $m\ge2$ leaves, and put
$t=2^{-m-2}$. Set $v_0=i(U\cup\{P\})$, $w_0=i(V\cup\{P\})$.
Conditioning on selection of $P$ and omission of all leaves gives
conditional graph probabilities $\alpha,\beta$ for $U,V$ and
\begin{equation}\label{eq:tail}
 2z=v_0+w_0-1.25+t(1+\alpha+\beta).
\end{equation}
Here $u=.75+t$, $v=v_0+t\alpha$, $w=w_0+t\beta$.
We may interchange the graphs. For a base probability $>.5$
the graph including $P$ is a star or a matching of size two.
Its conditional term is zero, a power of two (including one),
or $.75$, by inspecting the remaining edges.

If $v_0=.75$, then $U=\{P\}$, $\alpha=0$ and $w_0>.5-2t$.
For $w_0>.5$ the expression has at most four ones and $z\le1/8$
unless $w_0=.75$, when $\beta=0$ and there are just two ones.
For $w_0=.5$ the graph including $P$ has at most six points
by the graph lemma's proof, so $\beta$ has denominator exponent
at most four, and $z=t(1+\beta)/2$ is sparse.
For $w_0<.5$ we have $m\le3$ by the gap below $.5$.
Six points again suffice by \eqref{eq:bit} since $z<t\le1/16$
and the exponent is at most $m+7$. Otherwise the graph including
$P$ is a star of degree $k\ge4$ with one extra edge, and
$w_0=.375+2^{-k-1}b''$ with $b''=.75$ or $1$.
Thus $m=2$ and $2z=2^{-k-1}b''-(1-\beta)/16$. Either $\beta=1$
or $\beta\le.75$, the latter forcing $k\le4$, at most seven
points and exponent at most ten.

If neither base is $.75$, both are at most $.625$ and, by
\eqref{eq:tail}, greater than $7/16$. If both exceed $.5$,
write $2z$ as the sum of $v_0-.5,w_0-.5,t,t\alpha,t\beta$
minus $.25$. Before subtraction this is at most seven powers,
each at most $1/8$. At least two are used up to make $.25$:
combine equal terms until the binary expansion is reached,
noting that the sum is less than $.5$.
Thus $z<1/8$ has at most five ones.
If instead $w_0\le.5$, \eqref{eq:tail} forces $m=2$ and
$v_0>.5625$. The latter base is $.625$, on three points;
the former uses at most six. Consequently $z\le1/32$ has exponent
at most nine. This completes the pair case.

\subsection{No singleton missing set}

Return to $E$ of size $r-1$. Let $s$ count the \emph{distinct}
singleton missing sets $D_f$ relative to $E$. Each costs at least
$.5$ on its own, on disjoint events, so $s\le3$.
Here suppose $s=0$.

\subhead{Two disjoint missing sets}
Take $X=D_f,Y=D_h$ disjoint, of sizes $d,e\ge2$. After these rows
the slack is $\sigma=2^{-d}+2^{-e}\le.5$; with no further rows
we are done. Any further missing set $D$ lies in $X\cup Y$,
as a point outside would cost $.5$. A row $g$ with $D\subseteq X$
adds at least $.375$, by \eqref{eq:overlap}, as it contributes
$(1-2^{-|D|})(1-2^{-|f\setminus g|})$.
The same holds for $Y$. If $D$ meets both, put
$i=|D\cap X|$, $j=|D\cap Y|$. The row adds at least
$(1-2^{-i})(1-2^{-j})$ by missing a point on each side.
Thus a cost below $.375$ requires $i=j=1$. Its exact value then is
\[
 .75-2^{-1-|f\setminus g|}-2^{-1-|h\setminus g|},
\]
so both distances must be one. Hence $d=e=2$ and all three
outside triples coincide; the added cost is $.25$ on missing
exactly the two indicated points.

There cannot be two extra rows: either one taken first must add
less than $.375$, since the next costs at least $.125$.
Distinct rows of the indicated kind add on disjoint events.
Thus if there is one extra row and its cost is low we get
$\delta=.25$. Otherwise $d=e=2$ is necessary and $\delta\le.125$.
Its denominator exponent is at most seven by \eqref{eq:overlap},
since $|f\setminus g|+|D_f\cap D_g|\le |D_g|+|B_f|\le7$
and likewise for $h$. This suffices.

\subhead{A minimal empty intersection of size $k\ge3$}
Choose $k$ rows with empty intersection of missing sets, with
$k$ least possible. There are distinct markers $a_1,\ldots,a_k$
in $E$ such that row $i$ contains only $a_i$ among them:
take a point missed by all the other chosen rows. Write these
rows $a_iG_i$. On each nonempty proper selection $S$ of the
markers, the cost contributed is at least $2^{1-k}$, and at least
$2^{-k}$ more if two $G_i$ for $i\in S$ differ. The minimum
contributions leave just $2^{2-k}$ slack. Any additional row
costs at least $2^{-k}$ beyond the chosen rows, by omitting one
point of its missing set (blocking a chosen row too) and at most
$k-1$ further points.

For $k\ge4$ all $G_i$ must be equal: otherwise there are at least
$k-1$ mixed pairs and also a mixed triple. First handle equality
for all $k\ge3$. Every point of $E$ outside the markers belongs
to the common $G$, and every other row must include these points
as missing even one costs $.5$ beyond the chosen family.
Remove them. Every additional row contains at most one marker:
if its missing set has size $t$, adjoining the $t$ chosen rows
indexed by that set gives empty intersection, so $t+1\ge k$.
An extra row with one marker and a different remainder allows
us to rechoose the $k$ rows with unequal remainders. This is
impossible for $k\ge4$ and treated below for $k=3$.
An extra row with no marker must contain $G$. Otherwise it adds
at least $2^{-k-1}$ at each nonempty proper selection, as well
as $2^{-k}$ at the empty selection, exhausting the slack.
Therefore the extra rows are $G$ extended by distinct points;
they add only at the empty selection, giving
$\delta=2^{1-k}(1+2^{-m})$ for $m$ such rows.

It remains to treat $k=3$ with unequal remainders. Three different
remainders leave at most $1/8$ slack after the mixed pairs.
There is no extra row. Every point of $E$ outside the markers
belongs to all three remainders, since otherwise the selection of
all markers adds at least $1/8$. A distance at least two increases a pair's
contribution beyond $1/4$ by at least $3/16$, compared with
$1/8$ for distance one. Thus two distances exceeding one would
exhaust the slack, and a single such distance is at most two by
the triangle inequality. The resulting
$\delta$ is $1/8$ or $1/16$.

Finally suppose the remainders are $G,G,G'$ with distance $p$
between $G$ and $G'$. The slack after the proper selections is
$2^{-p-1}$, proving the claim if $p\ge2$. For $p=1$, if some
nonmarker in $E$ is not common to the three, the corresponding
remainder misses just one such point because the union covers
$E$. The all-marker selection then costs $1/8$ per deficient
remainder type, on disjoint events if both are deficient.
Thus just one can be deficient, there are no extra rows, and
$\delta=1/8$.

In the remaining case remove the common nonmarkers of $E$ as
above. The remainders are triples; extra rows have at most one
marker. An extra row at either of the repeated indices costs at
least $1/8$ each on its singleton selection and on the pair of
repeated indices, impossible. At the exceptional index it costs
at least $1/8$ on its singleton, and must have remainder $G$:
otherwise at each of the two mixed pairs it adds at least $1/16$
by blocking $G,G'$. This gives $\delta=1/8$ and leaves no room
for more. A marker-free extra row costs $1/8$ at the empty selection
and must contain $G$, or it pays at least $1/16$ also at each
repeated singleton. It then costs either zero or $1/16$ at the
exceptional singleton, according as it contains $G'$ or not.
Two marker-free rows would cost at least $3/16$ at the empty
selection, and at most one can contain both $G,G'$. This finishes
the case $s=0$.

\subsection{Two or three singleton missing sets}

For each singleton missing set $\{a\}$ the corresponding outside
pairs form a graph $U$. When exactly $a$ is missing from $E$
its rows cost $\alpha(U)=2(1-i(U))$. If this is below one,
it is $1-2^{-k}$ by \eqref{eq:tight}; $U$ uses at most $k+1$
points. At $k\ge4$ it is a star with $k$ edges. We will use the
following elementary observation also for triples on a fixed
pair: for a family with a common core and $k$ distinct single-point
extensions, conditional on selection of specified points the
avoidance probability, if below $.5$, is either zero or $2^{-k}$.
Indeed the whole core must then have been specified.

\subhead{Three singletons}
Their cost is at least $1.5$, so no row can miss a point outside
the three indicated markers. A row missing all three adds at least
$.5$: among the eight marker selections take the four missing
at least two. Rows missing a given pair add at least $.25$ on
missing exactly that pair. Thus at most one pair type is present.
Without one, at most one singleton group can cost more than $.5$
and \eqref{eq:tight} suffices. With a pair type all singleton
groups have one row each. The outside triples of the pair type
cost $(2-2^{1-j})/4$ on missing that pair, for some $j\ge1$,
again by \eqref{eq:tight}. Any further contribution at a missing
singleton is at least $.125$, by blocking its original row.
Only $j=1$ allows it, and then just once, of size $.125$ or
$3/16$ according to the intersection with the outside pair.
All remaining slacks give sparse $z$.

\subhead{Two singletons $a,b$}
Write $C=E\setminus\{a,b\}$ and $U,V$ for their graphs.
If all rows contain $C$, remove it and apply
Section~\ref{app:onepair}. Otherwise the rows missing part of $C$
have cost $\beta<1$ relative to $C$, since $U,V$ already cost at
least one on selection of all of $C$. Thus $\beta=1-2^{-j}$.
It remains to charge hits when $C$ is all selected, on each of
the three nonempty missing sets in $\{a,b\}$. On each such event
the cost of an outside condition is twice its probability.

For $j\ge2$ both graphs are single edges and no row misses exactly
$ab$, since any of these additions costs at least $.25$.
If a sole exterior row misses $j$ points of $C$ and $l\le2$
of the markers, its outside set has size $j+l+1$.
Any extra cost at a missing singleton is $2^{-j-l}$ times
$0,.5$ or $.75$ by conditioning on that outside set; at the
missing pair it is zero or $2^{-j-l}$. Thus the exponent of
$\delta\le2^{-j}$ is at most $j+4$, enough by \eqref{eq:bit}.
Otherwise all exterior rows miss the same one point of $C$.
For $j=2$ there are two such rows differing by one, using at most
five outside points in total, so \eqref{eq:budget} is at most
eight. For $j\ge3$ any extra cost would be at least $.125$:
a row missing both markers already costs that much there, and a
row missing just one of them has an outside triple and costs
at least $.125$ if it adds anything. Hence $\delta=2^{-j}$.

For $j=1$ there is just one exterior row $H$. It misses one
point of $C$ and a nonempty set $T\subseteq\{a,b\}$, since there
are just two singleton types. Put $B=B_H$, of size $2+|T|$.

First suppose no row misses exactly $ab$. At most one of $U,V$
has more than one edge. If both are single edges then $\delta\le.5$
and \eqref{eq:budget} is at most seven. To reach seven requires
$|T|=2$ and all outside sets disjoint, when $H$ adds
$(1+.75+.75)/8$ and $\delta<.25$.
Otherwise one graph costs $1-2^{-k}$ with $k\ge2$, leaving $2^{-k}$
before the remaining charge for $H$. Already for $k\ge3$ we need
$|T|=1$ since otherwise $H$ adds at least $.125$.
For $k=2,3$ the exponent bound is at most eight
($|B|\le4,3$ respectively) and $\delta\le.25$.
For $k\ge4$ its charge is $w/4$, with $w$ the relevant graph avoidance
probability given selection of $B$. We need $w<.5$. Thus $w=0$
or $2^{-k}$ by the star observation (the other graph is one edge).

Now suppose some rows miss exactly $ab$. Both graphs must be single
edges. The outside triples $Q$ of these rows have cost
$\lambda(Q)/4<.5$ when both markers are missing, leaving
$2^{-k-1}$ by \eqref{eq:tight}, with $|V(Q)|\le k+2$.
If $k=1,2$, \eqref{eq:budget} is at most $k+9$.
Whenever $\delta\le2^{-k-2}$ this suffices.
Otherwise the remaining charge for $H$ is less than $2^{-k-2}$.
In at least one missing-singleton state indexed by $T$ it adds
nothing: when $|T|=1$ a positive contribution is at least $.125$,
and when $|T|=2$ two positive contributions total at least $.125$.
Thus $B$ contains one of the graph edges, saving two points in
\eqref{eq:budget}, as required.

For $k\ge3$ there is no remaining singleton charge since even
$.0625$ exhausts the slack. At $k=3$ the exponent bound twelve
suffices. For $k\ge4$ a remaining contribution can only be
$w/8$ at $T=\{a,b\}$, with $w$ the avoidance probability of $Q$
given selection of $B$. It must satisfy $w<2^{2-k}$.
Either $Q$ consists of the $k$ extensions of a pair,
giving $w=0$ or $2^{-k}$, or $k=4$ and $Q$ is two disjoint
triples. In the latter case a positive conditional probability
is at least $1/4$, so $w=0$. This proves sparsity for $s=2$.

\subsection{One singleton missing set}

Let this set be $\{a\}$, put $C=E\setminus\{a\}$, and let $U$
be the graph of its outside pairs. The remaining full rows $J$
all miss some point of $C$; at least one contains $a$, since
$a$ is not private. Call the latter rows through rows.
Write
\[
 R=\alpha(U)+\beta+\epsilon,
\]
where $\beta$ is the cost of $J$ relative to $C$, and $\epsilon$
is twice the probability, over outside bits, of a hit by some
nonthrough row of $J$ while avoiding $U$, with $C$ selected
and $a$ absent. A through row misses at least two points of $C$.
If $J$ consists of just one such row, missing $d$ points of $C$,
then $z=(i(U)-.5+2^{-d-1})/2$ and the graph lemma applies.
Otherwise $\beta\ge1$ by the cost bound, so
$\alpha(U)=1-2^{-k}$ with $k\ge1$.

\subhead{A row missing at least three points of $C$}
Choose $f$ in $J$ missing a largest set $X$ of $d$ points of $C$,
where $d\ge3$. Write $Y$ for the missing set in $C$ of another
row $h$, $e=|Y|$ and $p=|f\setminus h|$. If $Y\not\subseteq X$
then $h$ adds at least $.5$ to the cost relative to $C$.
Otherwise it adds
\[
 (1-2^{-e})(1-2^{-p})\ge .5-2^{-d},
 \qquad p\ge\max(1,d-e).
\]
Indeed if $e,p\ge2$ the product exceeds $.5$; if either is
one use $p+e\ge d$. Hence $\beta\ge1.5-2^{1-d}\ge1.25$,
$k=1$ and $\delta\le2^{1-d}$.

With just two rows in $J$ the exponent bound \eqref{eq:budget}
is at most $2d+4$, since a through row uses at most $d+1$ outside
points, the other at most $d+2$, and $U$ uses two.
This suffices for $\delta\le2^{-d}$. Otherwise $e=1$ or $p=1$,
giving a bound of $2d+2$: in the former case $h$ is nonthrough
and uses three outside points, in the latter the two rows differ
by one point.

With at least three rows in $J$, a third adds at least $.125$,
so $d=3$, $\delta\le.125$, and every $h$ taken second has
$Y\subseteq X$ and either $p=1$ or $e=1$. If $e=1$ its outside
triple must contain the edge of $U$ or $\epsilon\ge.125$,
impossible. Thus with three rows in $J$ their outside points
together with $U$ number at most $5+2+2$, as each $h$ adds at
most one point to $B_f\cup V(U)$. With at least four rows,
the third and fourth add at least $.125+.0625$, so every $h$
taken second contributes strictly less than $7/16$.
The only possibilities are $(e,p)=(1,2),(2,1)$.
All $p$ new points are then in $C$, so $B_h\subseteq B_f$.
This proves the required bound.

\subhead{At most two points of $C$ missed per row}
Through rows now miss exactly two. Suppose first there are at
least two through rows. If their missing sets differ, such a pair
costs $1.5-2^{-1-p}$ by \eqref{eq:overlap} when the intersection
has size one and the distance is $p$; disjointness is impossible.
A third through row adds at least $.25$ by missing a point outside
one of the two missing sets and blocking the other. A nonthrough
row adds at least $.25$ on the event that $a$ is absent. Thus
there are just these two, $k=1$, and the slack is a power of two.

When all through rows miss the same pair, their cost is
$.75(2-2^{1-j})$ with $j\ge2$ by \eqref{eq:tight}, since their
cost is $.75$ times their ordinary normalized loss. Without other
rows of $J$ this gives $k=1$ or $(k,j)=(2,2)$, and sparsity.
If there are nonthrough rows, their cost on absence of $a$ alone
is at least $.25$, so $j=2$ and $k=1$. They must cost less
than $.375$ there. Thus there is only one, missing one point of
$C$: a row missing two already costs $.375$, and two rows cost
at least $(.5+.25)/2$. The two through rows differ by one point.
The outside support is at most $4+3+2$, enough for $\delta\le.125$.

There remains one through row $g$, missing $X=\{b,c\}$ in $C$.
If a further row $h$ has missing set $Y$ in $C$ not contained
in $X$, it adds at least $.5$. Thus $k=1$ and $\delta\le.25$.
Any third row would have to miss only points in $X\cap Y$, or it
would add at least $.25$. So a third requires $|Y|=2$ and
$|X\cap Y|=1$. But then $|g\setminus h|\ge2$ since $h$ misses
$a$ as well. The first two cost at least $1.375$ by
\eqref{eq:overlap}, leaving no room for a third. The outside
support is at most $3+4+2$, as required.

\subhead{The four-point reduction}
All missing sets in $C$ are now contained in $bc$. Remove
$C\setminus\{b,c\}$ to reach $r=4$, $E=abc$. The through row is
$aP$ for an outside triple $P$. Besides $bc$ extended by the
edges of $U$, the remaining rows are
\[
 cQ\ (Q\in\mathcal Q_b),\qquad bQ\ (Q\in\mathcal Q_c),\qquad
 F\in\mathcal F ,
\]
where the $\mathcal Q$'s consist of outside triples and
$\mathcal F$ of outside four-sets.
For an outside family $L$, let $H_L$ denote a hit, and put
\[
 A(L)=4\Pr(H_L)-2\Pr(H_L\text{ and }P\text{ selected}).
\]
This is the additional cost beyond $g$ on a prescribed state of
$b,c$ with at least one absent: a hit of $P$ needs $a$ selected
to be covered by $g$. Hence, summing over the three states,
\[
 \begin{split}
 T&=A(\mathcal F)+A(\mathcal F\cup\mathcal Q_b)
                   +A(\mathcal F\cup\mathcal Q_c),\\
 \delta&=.25+2^{-k}-T-\epsilon>0 .
 \end{split}
\]
Here $\epsilon$ concerns the fourth state, as defined above.

For a nonempty triple family $\mathcal Q$, we have
\[
 A(\mathcal Q)\ge\lambda(\mathcal Q)/2-.25,\qquad
 A(\{Q\})=.5-.25\,2^{-|P\setminus Q|}.
\]
In particular two triples cost at least $.5$. For four-sets
$A(\mathcal F)\ge\lambda(\mathcal F)/8$, with an additional
$1/16$ if some four-set does not contain $P$, by counting a hit
of that set without $P$.

For $k\ge3$ we have $T<.375$. This leaves a single triple $P$
in one group and no four-sets. For $k=3$ the exponent bound
\eqref{eq:budget} suffices. Otherwise $\epsilon$ is a quarter of
the conditional avoidance of a $k$-edge star given selection of
$P$. The observation about stars gives $\epsilon=0$ or $2^{-k-2}$
since $\epsilon<2^{-k}$. For $k=2$ we have $T<.5$.
There is either one triple in total, or just one four-set
containing $P$: two four-sets or one not containing $P$ give
$A(\mathcal F)\ge3/16$, and the presence of both kinds of rows
gives $T\ge.25+2(.125)$. In either case there are at most nine
outside points and $\delta\le.25$.

Finally $k=1$, so $T+\epsilon<.75$ and $U$ is a single edge.
First let $\mathcal F$ be empty. If both triple groups occur,
each has one triple, and one equals $P$. There are at most eight
outside points and $\delta\le.25$. With just one group $\mathcal Q$,
we have $\lambda(\mathcal Q)<2$. Using \eqref{eq:tight},
\[
 \delta=2^{-j}-.25\Pr(\overline{H_{\mathcal Q}}\mid P
               \text{ selected})-\epsilon .
\]
For $j=1,2$ there are at most $3+(j+2)+2$ outside points.
For $j=2$ this suffices, and for $j=1$ the only concern is eight
points. Then disjointness gives $\epsilon=3/16$ and
$A(\mathcal Q)\ge.375$, so $\delta<.25$. For $j\ge3$ every
triple must contain the edge of $U$ or $\epsilon\ge.125$.
Thus $\epsilon=0$ and the $j$ triples extend this pair.
Their conditional avoidance above must be below $.5$, so is zero
or $2^{-j}$.

Now let $\mathcal F$ be nonempty. Each triple group has at most
one member, since a cell costs at least $.125$. If a triple
different from $P$ occurs, its cell costs at least $.375$,
forcing $A(\mathcal F)<.1875$. Thus there is just one four-set
containing $P$, and the other triple group is empty.
There are at most nine outside points and $\delta\le.125$.

Suppose some triple group occurs but the only triple used is $P$.
All four-sets must contain $P$: otherwise their contribution in
a cell with $P$ is at least $.125$ on top of $.25$, and each
other cell costs at least $.1875$. So the four-sets are $P$
extended by $j\ge1$ points. With $t$ nonempty triple groups,
$\delta=(3-t)2^{-j-2}-\epsilon$, where $\epsilon$ is $0,.125$
or $.1875$ by the intersection with the edge of $U$.
The positive possibilities are sparse after division by four.

With no triples, $A(\mathcal F)<.25$. If not all four-sets
contain $P$, $\lambda(\mathcal F)<1.5$, so there is one,
$\delta\le.1875$ and there are at most nine outside points.
If all contain $P$, again let $j$ count the extensions. Now
$\delta=3\cdot2^{-j-2}-\epsilon$. Either $\epsilon=0$ or some
four-set misses at least one point of the edge of $U$, whence
$\epsilon\ge1/16$ and $j\le3$. The outside support has size at
most $3+j+2$, sufficient by \eqref{eq:budget} and \eqref{eq:bit}.
This completes the proof of Theorem~\ref{th:realize}.

\section*{Use of artificial intelligence}
OpenAI ChatGPT in Codex was used extensively to formulate the questions,
develop the constructions and proofs, search and compare the literature,
write and run the exact arithmetic and counterexample searches, and
draft and revise the text. Additional AI reviews used the same model
family. These checks are neither independent human review nor formal
proof verification. This is a research draft.
\small\raggedright

\end{document}